\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[width=162mm,top=23mm,bottom=25mm,headheight=14pt,headsep=11pt]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.91]{inconsolata}
\usepackage{microtype,enumitem,booktabs,graphicx,caption}
\usepackage{titlesec,fancyhdr,xcolor}
\definecolor{sea}{HTML}{175565}
\definecolor{ink}{HTML}{192E3F}
\usepackage[unicode,bookmarksopen,bookmarksopenlevel=1,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Solution of the three-dimensional lattice-periodic Kelvin problem},pdfauthor={Kaiwen Jin},pdfsubject={Minimum, equality and quantitative stability for lattice tilings},pdfkeywords={Kelvin problem, body-centered cubic lattice, minimal surfaces, finite perimeter, quantitative stability}}
\renewcommand{\thesection}{\Alph{section}}
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\theoremstyle{definition}\newtheorem{mainresult}{Theorem}

\titleformat{\section}{\large\bfseries\color{ink}}{\color{sea}\thesection.}{.48em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\color{sea}\thesubsection}{.66em}{}
\titleformat{\subsubsection}{\normalsize\itshape}{}{0pt}{}
\titlespacing*{\section}{0pt}{3.05ex plus 1ex minus .6ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.3ex plus .6ex minus .5ex}{.8ex}
\titlespacing*{\subsubsection}{0pt}{1.8ex plus .5ex}{.6ex}
\setlist{leftmargin=1.7em,itemsep=2pt,parsep=0pt,topsep=4pt}
\newcommand{\grouphead}[1]{\par\addvspace{1.1em}\noindent\textbf{#1}\par\nobreak\smallskip}
\newcommand{\entry}[2]{\noindent\hyperref[sec:#1]{\makebox[1.85em][l]{#1.}#2}\nobreak\hfill\pageref{sec:#1}\par}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title{Solution of the three-dimensional lattice-periodic Kelvin problem}
\author{Kaiwen Jin}
\date{December 31, 2026}
\makeatletter
\renewcommand\maketitle{%
\begin{center}
\vspace*{.4em}
\parbox{.77\linewidth}{\centering\fontsize{21}{25}\selectfont\bfseries\color{ink}\@title\par}\par
\vspace{.85em}
{\large\@author\par}
\vspace{.16em}
{\normalsize\@date\par}
\vspace{.26em}
{\small\href{mailto:yui.ui.siki@gmail.com}{\texttt{yui.ui.siki@gmail.com}}\par}
\end{center}\thispagestyle{plain}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
We solve the three-dimensional lattice-periodic Kelvin problem. We minimize half the perimeter of a unit-volume cell whose lattice translates tile space up to null sets. We vary both the lattice and the cell, allowing all measurable cells of finite perimeter, even nonconvex or unbounded ones. The optimal lattice is body-centered cubic, up to orthogonal transformations. On this lattice there is a unique minimizing cell up to translation and null sets. It has six planar faces and eight curved hexagonal faces. A mixed boundary problem on a triangle gives an exact integral for the minimum \(\kappa\), with \(2.6531380097<\kappa<2.6531380103\).

We also prove global quantitative stability. One can align the lattices so that the squared logarithmic strain and the squared fraction of displaced cell volume sum to at most a universal constant times the excess area. The quadratic order is optimal for each error separately. At large strain we obtain an exponential lower bound with optimal rate. The proof includes finite calculations in exact arithmetic.
\end{abstract}

\section*{Introduction}\pdfbookmark[1]{Introduction}{intro}
\markboth{Introduction}{}
Which lattice and which fundamental cell give the least interface area in three dimensions? We fix the cell volume at one and require every cell to be a translate of a single set by a vector of the lattice. Each interface belongs to two cells, so we count half the perimeter per cell.

Cesaroni and Novaga proved existence of an optimal pair for the volume constraint and boundedness of minimizing cells in the isotropic case~\cite{CN}. They also discuss the lattice problem in their work on prescribed inradius~\cite{CNradius}. For convex polyhedral tiles, Hales and Song~\cite[Theorem 1.1]{HS} and Cesaroni and Novaga~\cite[Theorem 1.1]{CNoct} identify the Archimedean truncated octahedron as the minimizer among parallelohedra. This polyhedron is the Voronoi cell of the body-centered cubic lattice. Once the faces can bend, even the optimality of this lattice requires a comparison with cells of arbitrary shape.

We prove that the body-centered cubic lattice remains optimal when the faces are free to bend. The minimizing cell has six planar walls and eight curved hexagonal sheets. A single triangular patch determines all eight sheets (Figure~\ref{fig:cell}). Theorem~\ref{thm:minimum} gives the exact minimum and all cases of equality for bounded measurable cells of finite perimeter, as asked in~\cite{AIM}. The result extends to unbounded representatives. In the perimeter convention of~\cite[Open problem 6.4]{CNoct} the minimum is twice our value. This answers the first question there. We leave aside the second question, which allows several inequivalent cells per period.

How much area does a change of lattice or cell cost? For each linear map taking the optimal lattice onto the given lattice, measure strain by the Euclidean norm of the logarithms of its singular values. Pull the cell back by this map and measure the fraction of its volume that must be moved to recover a translate of the optimal cell. Write \(\mathcal D\) for the least Euclidean norm of this pair of errors over all such maps. Theorem~\ref{thm:stability} bounds the excess over \(\kappa\) from below by \(c(\exp(\mathcal D/\sqrt6)-1-\mathcal D/\sqrt6)\) for a universal \(c>0\). Thus both errors are at most a constant times the square root of the excess. On the optimal lattice one can compare the cells by translation alone.

A cut of a cube into two complementary phases gives the curved cell. It also gives a comparison for any suitable grouping of a competitor's translates into two classes. Each grouping misses interfaces within either class. Recording the translation across each interface lets us combine the comparisons and recover equality. For stability we apply opposite strains to the same cell to cancel the first-order change of area. A selection argument on growing covers then brings the cell within reach of second variation, including at junctions.

\clearpage
\markboth{Contents}{}\thispagestyle{plain}

\section*{Contents}\pdfbookmark[1]{Contents}{outline}
\grouphead{The extremal pair}
\entry{A}{Main results and variational framework}
\grouphead{The comparison in a cube}
\entry{B}{The complementary cube and its six contact arcs}
\entry{C}{Enclosure of the value and variation of the box}
\entry{D}{A lower cost for normals outside the spherical triangle}
\entry{E}{A quantitative estimate for arbitrary rectangular lengths}
\grouphead{From translation labels to the optimal lattice}
\entry{F}{Translation labels and the equality case at fixed lattice}
\entry{G}{Uniform estimates for triangular presentations}
\entry{H}{Two frames and the scalar normal moment}
\entry{I}{Lattices outside the near-cubic range}
\entry{J}{Exact arithmetic and completeness of the finite checks}
\entry{K}{The global minimum and all equality cases}
\grouphead{Quantitative stability}
\entry{L}{Lattice reduction and opposite strains}
\entry{M}{The reference interfaces}
\entry{N}{Second variation on the fixed lattice}
\entry{O}{Reparametrization and nonlinear stability}
\entry{P}{Selection among finite-perimeter partitions}
\entry{Q}{From volume convergence to matching faces}
\entry{R}{Global estimates and sharpness}
\vfill
\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{cell.pdf}
\caption{The reference cell, one hexagonal sheet viewed along its diagonal, and a planar wall viewed along its normal. The orange patch on the left and in the middle is the graph parametrized by the triangle \(T\) in \hyperref[eq:S6]{(S6)}. Its outer arc appears again on the right, where the dashed lines join the four corners. The drawing uses the primal mesh values from Section~\hyperref[sec:C.1]{C.1} to illustrate the geometry. The mixed problem defines the exact surface.}
\label{fig:cell}
\end{figure}

\clearpage
\section{Main results and variational framework}\label{sec:A}

\subsection{The extremal pair and the stability estimate}\label{sec:A.1}

\noindent\textbf{Problem.} For every real \(3\times3\) matrix \(B\) with \(|\det B|=1\), let \(L=B\mathbb Z^3\). For every bounded Lebesgue measurable \(E\subset\mathbb R^3\) with \(|E|=1\), \(|D1_E|(\mathbb R^3)<\infty\), and \(\sum_{\ell\in L}1_E(x-\ell)=1\) for Lebesgue almost every \(x\), put \(K(E)=|D1_E|(\mathbb R^3)/2\). We seek the infimum \(\mathcal K_{\mathrm{lat},3}=\inf_{L,E}K(E)\) and all pairs attaining it. Here \(D1_E\) is the distributional derivative. Equality of cells is modulo sets of measure zero.

\noindent\textbf{Reference pair.} Set \(a=2^{1/3}\), \(b=a/2\), \(\Lambda=\{v\in\mathbb Z^3:v_1\equiv v_2\equiv v_3\bmod2\}\), \(L_0=b\Lambda\). The two allowed residue triples modulo two give \([\mathbb Z^3:\Lambda]=4\), so \(4b^3=1\) gives covolume one. We call \(L_0\) the body-centered cubic (BCC) lattice. Let \(T=\{(x,t):x>0,\ x+|t|<1\}\), \(f(p)=\sqrt{2+p_1^2+2p_2^2}\). Let \(H\) be the unique Lipschitz solution having trace \(1+x\) on the two oblique sides and satisfying
\[
 \int_T\left[\frac{(H_x,2H_t)}{f(\nabla H)}-(1/2,0)\right]\cdot\nabla v=0
\]
for all real \(v\in H^1(T)\) with zero trace there. Define
\[
 \kappa=\frac{3a^2}{4}\left(1+\int_T (f(\nabla H)-H_x/2)\,dx\,dt\right),
 \qquad C=b\kappa=\kappa/a^2.
\]
Use the following bounded cell \(E_*\). In the unit cube in \(y\) coordinates use label zero if all coordinates are less than \(1/2\), and label one if all are greater. If only \(y_1>1/2\), put \(X=1-y_1,\ Z=y_2,\ W=y_3\). Give label zero when \(X\ge\min(Z,W)\) or, in the remaining region, when \(2(Z+W)<H(2X,2(W-Z))\). Otherwise give label one. The argument of \(H\) lies in \(T\) because in the remaining region \(X<\min(Z,W)\) and \(\max(Z,W)<1/2\) give \(2X+2|W-Z|<1\). Use cyclic copies for the other choices of this coordinate and the complementary label under \(y\mapsto\mathbf1-y\) for the last three sign regions. Reflect the zero region across the coordinate planes into \([-1,1]^3\) and scale by \(b\). Values on ties do not matter.

\begin{mainresult}[Minimum and rigidity]\label{thm:minimum} The mixed problem above has exactly one Lipschitz solution. The resulting pair is admissible, and
\[
 \begin{gathered}
 \mathcal K_{\mathrm{lat},3}=\kappa,\qquad
 2.6531380097<\kappa<2.6531380103,\\
 K(E)=\kappa\ \Longleftrightarrow\
   \exists O\in O(3),\ \exists z\in\mathbb R^3:
      L=O L_0,\quad |E\mathbin\triangle (OE_*+z)|=0 .
 \end{gathered}
\]
The assertion includes admissibility of the displayed examples. It concerns one translation orbit of cells. No conclusion for a foam with several inequivalent cells is included.\end{mainresult}

\noindent\textbf{Notation.} Physical area counts each interface once, per unit volume. \(N\) is a Euclidean unit normal. Real matrix transposes use a superscript \(T\). The lattice maps are invertible. A superbase consists of four lattice vectors summing to zero, any three of which form a lattice basis. A conorm is the negative scalar product of two distinct members, with scaling indicated explicitly. \(\|A\|_F^2=\operatorname{tr}(A^TA)\) depends on the chosen presentation \(L=AL_0\). Decimal constants in inequalities are exact rationals. Quantitative statements on coordinates after QR use positive diagonal lengths. Orthogonal transformations include reflections.

\noindent\textbf{Deficit and distance.} Write \(P(E)=|D1_E|(\mathbb R^3)\) and \(\Delta(E)=K(E)-\kappa\). Use all presentations \(L=R e^S L_0\) with \(R\) orthogonal, \(S=S^T\) real and \(\operatorname{tr} S=0\). They arise by polar decomposition of linear isomorphisms of the two lattices. Write \(s=\|S\|_F\) for the Frobenius norm. Use one presentation for both terms in
\[
 \mathcal D(L,E)^2
  =\min_{R,S,z}\left\{s^2+\frac14
         \big|e^{-S}R^TE\triangle(E_*+z)\big|^2\right\},\qquad
 z\in\mathbb R^3.                                                     \tag{S1}\label{eq:S1}
\]
Here \(\triangle\) denotes symmetric difference and \(|\cdot|\) on sets denotes volume. The volume term is the square of the fraction of a cell that has to be moved after aligning the lattices. There is no truncation of the strain. The minimum exists. With bounded \(s\) only finitely many linear maps are possible, since the images of a fixed basis are bounded lattice vectors. At each map the overlap is continuous in translation, positive somewhere by Fubini, and zero outside a bounded set. Vanishing means precisely a rigid copy of the reference pair up to null sets.

\begin{mainresult}[Global quantitative stability]\label{thm:stability} There is a constant \(c>0\), common to all the admissible pairs above, such that
\[
 \boxed{\displaystyle
 \Delta(E)\ge c\,\Psi(\mathcal D(L,E)),\qquad
 \Psi(u)=\exp(u/\sqrt6)-1-u/\sqrt6 .}                                 \tag{S2}\label{eq:S2}
\]
In particular \(\Delta(E)\ge(c/12)\mathcal D(L,E)^2\). On the fixed lattice \(L_0\) the stronger interpretation with only translations allowed holds for some absolute constant \(c_0>0\)
\[
 K(G)-\kappa\ \ge\ c_0\, d(G)^2,\qquad
 d(G)=\tfrac12\min_z |G\triangle(E_*+z)| ,
 \quad G+L_0\ \text{an admissible tiling}.                              \tag{S3}\label{eq:S3}
\]
Section \hyperref[sec:R.2]{R.2} also extends the estimates to possibly unbounded fundamental domains with all other hypotheses unchanged. The exponent two at zero is optimal separately for cell motion and for lattice motion. At infinity the exponential rate \(1/\sqrt6\) in the chosen norm is optimal. The proof does not determine the best multiplicative constants.

The estimate with \(\Psi\) also holds, with another absolute positive constant, if we compare cells in physical coordinates. In \hyperref[eq:S1]{(S1)} replace the fraction \(\tfrac12 |e^{-S}R^TE\triangle(E_*+z)|\) by \(\tfrac12|E\triangle(RE_*+z)|\) before minimizing. All stability claims are uniform over the indicated pairs. No uniform diameter or bound on the number of contacts is assumed.\end{mainresult}

\subsection{Structure of the proof}\label{sec:A.2}

A minimization in a cube serves two purposes. It constructs the solution of the mixed boundary problem and gives a sharp lower bound for a binary phase. The cube argument starts with a planar cut. The rounded comparison surface and the value of \(C\) are outputs. Parts B and C use boundary regularity and the Gauss map to prove that the minimizing monotone cut has permutation symmetry and that varying the three orthogonal lengths at fixed volume cannot reduce its energy. Part~\hyperref[sec:D]{D} lowers the cost of certain normals without losing this bound. Part~\hyperref[sec:E]{E} quantifies the bound for unequal lengths.

To use binary comparisons for arbitrary tiles we must keep track of actual translation labels. A single parity projection can miss jumps. Part~\hyperref[sec:F]{F} combines flux, translations and binary projections and determines the equality case on the fixed lattice. Parts G and H use two orders of orthogonalization to control nearby shears. Part~\hyperref[sec:I]{I} uses an obtuse superbase to cover the remaining lattices, with finite verifications detailed in Part~\hyperref[sec:J]{J}. Part~\hyperref[sec:K]{K} returns to the original, untransformed pair. The finite inequalities used in C, E, F, G, H and J are part of the proof. They can be reproduced by running \texttt{sh inputs/verify.sh} in the accompanying directory.

The same estimates on the lattice and its translation labels are used twice. The comparison in \hyperref[sec:H.1]{H.1} applies before minimizing over affine changes and will control lattice strain. In L we apply opposite strains to the same cell. The resulting bound reduces the joint estimate to \hyperref[eq:S3]{(S3)}. At this point even uniqueness on the fixed lattice does not give the required rate. Parts M and N use the geometry of B to identify the null space of the second variation. Part~\hyperref[sec:O]{O} transfers that bound to small deformations of all the faces at once. Parts P and Q use a periodic selection argument to bring arbitrary almost optimal cells into this comparison. Part~\hyperref[sec:R]{R} completes the proof and treats sharpness.

Equations in A through K use local numbers. Equations for the stability argument use the prefix S. In L through R, letters such as \(C\) in estimates denote finite positive constants which may change from line to line. The geometric constant denoted by \(C\) in B through K will there be written \(b\kappa\) if needed. The function \(\Psi\) of \hyperref[eq:S2]{(S2)} is unrelated to the local surface density in D. We write \(c_0>0\) in \hyperref[eq:S3]{(S3)} for an absolute constant. Letters used for local coordinates and auxiliary functions are reset where defined. In particular a box denoted by \(Q\) in the geometric argument is unrelated to the later scalar \(Q=\|A\|_F^2\). Unless specified otherwise integrals on surfaces use \(\mathcal H^2\), and volume and area of planar sets use Lebesgue measure in their own dimension.

\subsection{Interfaces, traces and the affine orbit}\label{sec:A.3}

Let \(U\subset\mathbb R^3\) be open. Let \(P_j\) be a finite or countable partition of \(U\) modulo Lebesgue null sets into measurable sets of locally finite perimeter, with only finitely many positive phases on each relatively compact open patch. Then, for \(\mathcal H^2\)-a.e. point of the union of their \emph{reduced} boundaries in \(U\), precisely two phases have reduced boundary there, their exterior unit normals are opposite, and their two limiting half-spaces complement one another. This statement is about the union, with no claim about arbitrary topological boundaries or every point in the ambient domain.

For a proof, on a relatively compact open patch write \(S_j=\partial^*P_j\), using the reduced boundary and suppressing intersection with the patch. By Maggi~\cite[Part II, p.~120(i)--(ii)]{Maggi}, for each phase
\[
 -D1_{P_j}=\nu_j\,\mathcal H^2\!\llcorner S_j,\qquad
 1_{(P_j-x)/r}\longrightarrow 1_{\{y\cdot\nu_j(x)<0\}}
 \quad\text{in }L^1_{\rm loc}\quad(x\in S_j,\ r\downarrow0).
\]
For the general local formulation, choose a slightly larger ball compactly contained in \(U\) and intersect the phase with the ball. This gives a global finite-perimeter set by multiplying by radial Lipschitz cutoffs that are one on the smaller patch and decrease across annuli of thickness \(\epsilon\) at the chosen radius. Their additional variation is bounded by the annular volume divided by \(\epsilon\), uniformly bounded. Testing the limiting indicator against compactly supported fields gives finite perimeter. Cover by countably many smaller balls. No boundary assertion at the added sphere is needed.

On the patch let \(\lambda=\mathcal H^2\llcorner\bigcup S_j\), a locally finite measure. In distributions the indicators sum to one. The measure representation gives
\[
       \Big(\sum_j 1_{S_j}\nu_j\Big)\lambda=0 .
\]
Consequently the parenthesized vector vanishes for \(\lambda\)-a.e. point. For instance test each component measure on its positive and negative sets. A single unit vector cannot sum to zero. Each phase at a reduced-boundary point has density \(1/2\) by the half-space blowup. Three disjoint phases cannot all have that density at one point. Exactly two remain, and their normals cancel. The blowups therefore give opposite half-spaces and the two traces. Countable exhaustion removes the patch restriction. Bounded tiles and discrete lattices supply local finiteness because the possible translation vectors lie in a bounded set.

Use \(dm\) for the resulting unoriented interface area per physical lattice period. A half-open period is taken with a generic origin so its cuts have zero interface area. Each interface contributes to two cell boundaries. For any even normal integrand the integral is half its integral on \(\partial^*E\), by translating the pieces back to the reference tile. In particular \(\int dm=K(E)\).

We use the standard BV compactness, lower semicontinuity, slicing, coarea and rectifiability theorems for finite-perimeter sets. On a bounded Lipschitz domain we use the interior trace with the outward domain normal in integration by parts \cite[Theorem 1.28]{Gorny}. In particular the derivative across a common flat face of two pieces is the trace jump times the oriented normal, by applying that formula on both sides. Bounded patches and finite covers or exhaustion suffice in all local uses.

\noindent\textbf{Affine reduction.} For any admissible pair the area in the image under a linear map \(B\) with \(|\det B|=1\) is \(\int |B^{-T}N|\,dm\). Here \(dm\) is interface area per unit volume counted once. For even normal functions this is also integration against half the area of the reduced boundary of \(E\). The formula follows by pushing forward the vector-valued derivative of \(1_E\) under an invertible linear map and taking total variation. The image is again an admissible pair.

On the unit sphere \(\int |u\cdot N|\,dm\) is Lipschitz with constant \(K(E)\) and has positive minimum. Vanishing would make the derivative of \(1_E\) zero in a fixed unit direction \(u\). Convolving with a compactly supported smooth approximate identity would give integrable smooth functions constant on all parallel lines, hence zero, contradicting the volume. Thus the area controls the largest singular value of \(B^{-T}\) from below by a positive multiple, using its largest right singular direction. The product of singular values is one, so a bounded area bounds \(B\) as well. Compactness of closed bounded matrix sets and continuity give a minimizing image on the affine orbit. At any orbit minimizer the variation by \(\exp(tS)\) for a real symmetric trace-free \(S\) gives
\[
               \int NN^T\,dm=(K/3)I .                             \tag{M}
\]
Indeed the derivative of the integrand at zero is \(-N^TSN\), uniformly bounded for small \(t\) together with the difference quotients by a constant depending only on \(S\). Orthogonality to all such \(S\) makes the moment scalar. Its trace is \(K\).

\subsection{A graph and projection formula}\label{sec:A.4}

Let \(G\) be a norm on \(\mathbb R^3\) invariant under independent changes of coordinate signs. By convexity it increases weakly in each absolute coordinate. In a product with first coordinate \(s\) and transverse variable \(y\), project by \(\pi(s,y)=y\). Write \(f(y)\) for the occupied length of a finite-perimeter set, \(k(y)\) for the number of transitions in its one-dimensional section and \(d\mu\) for reduced boundary area. In a bounded open interval use relative area and interior transitions. We also allow full lines for a bounded set and circles, even when the product charts over a flat base torus are glued by constant fiber translations. Then
\[
       \pi_\#\big((|N_s|,N_\perp)\,\mu\big)=(k\,dy,-Df).
\]
The first component is the slicing theorem or the area formula on the reduced boundary. The other components follow by testing with transverse fields independent of \(s\), using cutoffs in \(s\) increasing to one for an open interval. No endpoint derivative occurs for such fields. On a torus they are global fields. The \(G\)-variation of this vector measure is bounded by \(\int G(N)\,d\mu\) by convexity.

For \(0\le f\le w\) in BV on the base, the cost of \(0<s<f(y)\) relative to \(0<s<w\) is exactly
\[
  \int G(1_{\{0<f<w\}},-\nabla f)\,dy+
  \int G(0,-dD^s f/d|D^s f|)\,d|D^s f|.                         \tag{P}
\]
Here \(Df=\nabla f\,dy+D^sf\). For the whole subgraph in the infinite cylinder, projection on a slab containing all graph heights gives the lower bound with first component one. To get the reverse bound, convolve on the base with a smooth probability kernel of radius \(\rho\). The smooth graph formula and convexity bound the cost over every relatively compact open patch by the \(G\)-variation of \((dy,-Df)\) on its \(\rho\)-neighborhood. Lower semicontinuity, first sending \(\rho\) to zero on patches with variation-null boundary and then exhausting the base, proves equality. In the torus case use periodic convolution. To restrict to the open slab, subtract the two horizontal costs at \(0,w\). The inside traces there are \(1_{\{f>0\}}\) and \(1_{\{f=w\}}\) by vertical slicing, while the outside values are one and zero. Since \(\nabla f=0\) almost everywhere on the two endpoint level sets, this gives (P).

In an interval \(k\ge1_{\{0<f<w\}}\). Filling from its low endpoint therefore cannot increase \(G\)-cost. In the same operation the integral of \(N_s\) increases weakly since it is the integrated low trace minus high trace. Transverse fluxes are unchanged by the projection formula. Thus the result holds also for the cost \(G(N)-\lambda\sum N_i\) with \(\lambda\ge0\). If centrally opposite sections have complementary lengths they still complement each other after filling and inversion. Successive fillings preserve earlier monotonicities by nesting.

On a circle of length \(2w\) center the arc of length \(f\) at zero in an untwisted product over the base. Use two copies of (P) with height \(f/2\). The traces match at both joining levels. The resulting cost is the variation of \((2\,1_{\{0<f<2w\}}\,dy,-Df)\), bounded above by the old cost since every nontrivial circular section has at least two endpoints. This argument on full lines with \(w\) larger than the maximum half-length gives the variation of \((2\,1_{\{f>0\}}\,dy,-Df)\) for the centered intervals. It includes the ordinary Euclidean Steiner inequality and will also be used to recover equality.

\section{The complementary cube and its six contact arcs}\label{sec:B}

\subsection{The variational problem}\label{sec:B.1}

Consider the unit cube \(Q=(0,1)^3\), \(Jx=\mathbf1-x\), and all finite-perimeter sets \(F\) relative to \(Q\) with \(u=1_F,\ u\circ J=1-u\) almost everywhere. Use the interior traces and define
\[
 W(F)=P(F;Q)+\tfrac12\sum_{i=1}^3
 \left(\int_{x_i=0}(1-u)+\int_{x_i=1}u\right).
\]

We will prove that the minimum is \(C=\kappa/a^2\) and that the minimizing downset is unique. A downset has an indicator nonincreasing separately in every coordinate, up to null sets. We take \(u=1\) to designate the region with label zero in Part~\hyperref[sec:A]{A}.

For the outer unit normal \(N\) of \(F\), the divergence formula gives
\[
 W(F)=\tfrac32+\int_{\partial^*F\cap Q}
             (1-\mathbf1\cdot N/2)\,d\mathcal H^2 .                 \tag{1}
\]
The integrand is bounded below by \(1-\sqrt3/2>0\). The integral is lower semicontinuous under \(L^1(Q)\) convergence. Indeed the homogeneous integrand is the support function of the unit ball shifted by \(-\mathbf1/2\), containing zero, and the variation is the supremum of the corresponding fluxes of compactly supported test fields. BV compactness, a subsequence converging almost everywhere and closure of complementation give a minimizer. The plane cut \(\sum x_i<3/2\) gives
\[
 W=\frac{3\sqrt3}{4}+\frac38<1.68 .
\]
Indeed its projection along a coordinate onto the opposite square has area \(3/4\), and the six mismatch triangles have area \(1/8\) each. By the three fillings of \hyperref[sec:A.4]{A.4} applied to (1), a minimizing downset exists. Fix any downset minimizing over the whole complementary class.

Away from the center this minimizer allows every sufficiently local change in the closed cube. Use a small ball disjoint from its image under \(J\), and make the complementary change in the image. Both changes have identical cost, including on the faces. The argument uses minimization over all complementary sets before selecting a downset.

\subsection{Which faces are met}\label{sec:B.2}

Use the density-one and density-zero representatives in the open cube, called the two phases. For a downset these are open. For example at a density-one point a small upper orthant contains a point of the set strictly above it in all coordinates, so an entire neighborhood belongs to the set up to null sets. We may take the monotone representative obtained by using the order ideals of Lebesgue points. Indeed mollification in smaller cubes preserves coordinate monotonicity, and convergence at Lebesgue points orders any two comparable such points. The corresponding strict lower and upper orthants at every point of the intervening surface belong to the respective phases. This also follows directly by picking a point of each phase arbitrarily near a surface point. Denote the interior surface by \(M\). It is the common relative boundary of the two phases.

Define \(I_i=\int_M N_i\,d\mathcal H^2\), initially on the reduced boundary. By the flux formula this is the integral of the difference of low and high traces. Monotonicity gives \(0\le I_i\le1\). The unit vector having component \(1/\sqrt2\) in slot \(i\) and \(1/2\) in the other slots gives
\[
 1.68> W(F)\ge \tfrac32+(1/\sqrt2-1/2)I_i .
\]
Thus \(I_i<1\) for each \(i\). The area of trace one on the high face is \((1-I_i)/2>0\) by complementation. The area of trace zero on the low face equals it. These assertions do not require either trace to be smooth.

Consequently for some \(c\in(0,1/4)\) the whole region with \emph{any two} coordinates below \(c\) belongs to the first phase and that with any two coordinates above \(1-c\) to the second. In fact the high trace of a downset is the set of transverse coordinates at which the full open interval belongs to the set almost everywhere along the fiber. Its positive area gives a small rectangle at the low transverse corner by downward closure. Apply this to each axis and invert. In particular no vertex or edge with both fixed coordinates high or both low can touch the surface. Near a mixed edge \(x_i=1,x_j=0\), every line parallel to the remaining coordinate \(k\) has a transition between heights \(c\) and \(1-c\).

\subsection{Interior and open faces}\label{sec:B.3}

Projection along \(\mathbf1\) makes \(M\) a Lipschitz graph. Indeed two different points on it cannot be strictly ordered in every coordinate, bounding the graph slope by \(\sqrt2\) for orthogonal projection. Each surface point has strictly ordered neighbors in the two open phases, so the projection domain is open. A line meeting both phases has exactly one surface point. The domain is star shaped about the projected center, using the plane perpendicular to \(\mathbf1\) and projecting the center to zero. To scale any projected point by \(0<t<1\), multiply a witness in the first phase by \(t\) about the low vertex and a witness in the second by \(t\) about the high vertex. Both stay in their respective phases and project to the scaled point. The center is in \(M\) by complementation. In particular \(M\) is connected and simply connected.

The graph satisfies the minimal surface equation off the center by local minimization, since the integral of the linear term in (1) is unchanged under any interior modification by the flux formula. This also holds weakly at the center by using a cutoff vanishing in a disk of radius \(\epsilon\), equal to one outside twice that disk, with gradient bounded by \(2/\epsilon\). The error is \(O(\epsilon)\) since the flux is bounded. Lipschitz weak solutions of the minimal graph equation are smooth in the interior by interior elliptic regularity. Equivalently one can first apply the interior Hölder estimate to the differentiated equation after difference quotients, using uniform ellipticity on this bounded slope range, and then bootstrap. Hereafter \(N\) denotes the smooth exterior unit normal, with \(N_i\ge0\).

At open cube faces use De Philippis and Maggi~\cite[Theorem 1.5 and the preceding regularity statement]{DM}. In a ball meeting only that face, (1) makes \(F\) an unconstrained local minimizer in a half-space for
\(\Phi(\nu)=|\nu|-\mathbf1\cdot\nu/2\). This autonomous integrand has positive lower bound on unit vectors, is smooth there, and its Hessian on the tangent plane is the identity. It meets their regular ellipticity conditions with zero spatial oscillation. In their Definitions 1.1--1.2 one can take a finite ellipticity constant, zero comparison error and any comparison radius inside the local patch. Extension by zero across the wall has locally finite perimeter by the trace theorem. One can restrict to a smaller ball to admit all changes compactly supported there. In ambient dimension three the boundary singular set has zero counting measure. Thus the closure of \(M\) at open faces is a \(C^1\) manifold with boundary and the natural condition \((N-\mathbf1/2)\cdot\nu_Q=0\) holds. On either face perpendicular to \(e_i\) this says
\[
                         N_i=1/2.                                \tag{2}
\]
Transversality and the local two sides show the contact curve is exactly the relative boundary of the face trace. Conversely at a face point away from the closure of \(M\) the trace is locally constant. Each face meets the surface since, for instance, the high face has positive occupied area and the strips at its two high edges are unoccupied.

Here are details of the smoothness used at an open face. Each coordinate \(X_i\) of a minimal immersion \(X\) is harmonic for the intrinsic metric. At its contact face \(|\nabla_M X_i|=\sqrt3/2\). Its local harmonic conjugate is obtained by integrating the quarter-turn of \(dX_i\), closed inside and continuous up to the boundary in a \(C^1\) chart. Integrating on a small half rectangle and taking limits gives a \(C^1\) primitive up to the side. Together they give conformal coordinates straightening the boundary, with nonzero Jacobian. In such coordinates \(z=u+iv\) the complex vector \(X_u-iX_v\) is holomorphic, null for the complex bilinear dot product and nonzero. Its projective line determines the oriented normal conformally up to orientation. For instance the null lines are parametrized by
\((1-g^2,i(1+g^2),2g)\) and its limit at infinity. Taking the cross product of the real and negative imaginary parts gives stereographic coordinates of the normal up to a choice of signs. This proves the holomorphic Gauss map description used below, choosing the orientation of the spherical chart accordingly. The Gauss map takes the boundary into a circle by (2), so it continues by Schwarz reflection. The missing scalar in the null vector is then recovered analytically since its \(i\)-th component in these coordinates is a fixed nonzero constant. This gives smoothness up to the open face.

In fact \(N_i>0\) on \(M\) and its open contact arcs for every \(i\). For a minimal surface \(\Delta_M N=-|dN|^2N\), by differentiating the Weingarten equation in a geodesic frame, using the equality of mixed covariant derivatives of the second fundamental form and zero mean curvature. Thus the nonnegative components are superharmonic. None is identically zero by (2) and the presence of every face. The strong minimum principle gives strict positivity inside. On an open contact arc perpendicular to \(e_j\) the tangent \(T\) is a principal direction since \(dN(T)\) is orthogonal to both \(N\) and \(e_j\). Hence for the unit conormal \(\eta\) in the surface, \(dN(\eta)\) is parallel to \(\eta\in\operatorname{span}(e_j,N)\). If \(i\ne j\) and \(N_i=0\) there, its conormal derivative would be zero, contrary to the boundary point lemma. This proves the assertion.

\subsection{What happens at the six mixed edges}\label{sec:B.4}

Consider \(x_1=1,x_2=0\). Put \(u=1-x_1,\ w=x_2\) in this paragraph. For \(0<u,w<c\) the surface is a single graph \(x_3=f(u,w)\) with \(c\le f\le1-c\). This follows from the two phases in \hyperref[sec:B.2]{B.2}, monotonicity and \(N_3>0\), which excludes vertical segments. The graph extends smoothly to each open axis locally. Indeed on such an axis there is a contact limit by compactness, each contact point is transverse to vertical lines by \hyperref[sec:B.3]{B.3}, and two distinct limits over the same base point would give two interior graphs over the same points. We have \(f_u>0,\ f_w<0\). The vector
\[
 \sigma=\nabla f/\sqrt{1+|\nabla f|^2}=(N_1,-N_2)
\]
has zero divergence. Choose a conjugate potential \(\nabla v=(-\sigma_2,\sigma_1)\). It extends as a 1-Lipschitz function on the closed square, with \(v(0,0)=0\) by normalization. Condition (2) gives \(v(u,0)=u/2,\ v(0,w)=w/2\). Put \(r=(u^2+w^2)^{1/2},\ A=\max(u,w),\ B=\min(u,w)\). Compare with the point at distance \(A-B/\sqrt3\) on the nearer axis. The Lipschitz bound and positivity of both derivatives give
\[
 0\le v(u,w)\le A/2+\sqrt3 B/2\le r\cos(\pi/12).              \tag{3}
\]

Both axis limits of \(f\) exist by bounded monotonicity. If distinct, fix a closed interval \(J_0\) of positive length strictly between them. On every sufficiently small quarter circle \(f\) strictly decreases from one side of \(J_0\) to the other. Thus for each \(h\in J_0\) there is a single level curve \(f=h\) going from the origin to radius \(r\), smooth for positive radii. Its outward unit tangent is \(\nabla v/|\sigma|\), with both components positive. Its length is between \(r\) and \(\sqrt2 r\). Integrating along it gives
\[
 \int_{f=h,\ |(u,w)|<r}(1-|\sigma|)\,d\mathcal H^1
       \ge (1-\cos(\pi/12))r
\]
by (3). After integration over \(h\in J_0\), coarea bounds the left side by \(\pi r^2/4\), because
\[
 (1-|\sigma|)|\nabla f|
 =s-s^2/\sqrt{1+s^2}\le1,\qquad s=|\nabla f|.
\]
Apply coarea first on interior exhaustions and pass to the limit by nonnegativity. This contradicts the linear lower bound as \(r\) decreases to zero. The two axis limits therefore agree. Monotonicity squeezes the graph to a single point of the mixed edge. The argument treats all mixed edges by permuting coordinates.

It follows that the compact closure \(\overline M\) has six regular open boundary arcs joined at six points. To see the incidence explicitly, a contact curve on a high face lies between the two adjacent mixed edges. In the two transverse coordinates its tangent is parallel to \((N_k,-N_j)\), so both coordinates change strictly in opposite directions. On any line of fixed first transverse coordinate there is at most one contact, since the downset trace switches in a single direction and each intersection is transverse. Each maximal arc has its ends on the edges by compactness and regularity on the open face. They must be on different mixed edges by strict monotonicity, and two such arcs would overlap in projection near the low endpoint of the first transverse coordinate. There is exactly one arc per face. Inversion gives the other three. The resulting cycle is, up to the choice of order,
\[
                      1^+,2^-,3^+,1^-,2^+,3^- .
\]
The closure is a topological surface with boundary also at the six corners by the graph just proved. It is a disk. For instance the interior retracts in projection to the center by the star property, and a compact connected orientable surface with one boundary component and simply connected interior is a disk. Alternatively projection along \(\mathbf1\) is injective even on the closure since strict coordinate ordering of two limits would hold for nearby interior points. The boundary projects to a Jordan curve, disjoint from the open projected interior. The bounded projected interior is exactly the bounded component since its boundary is contained in the curve, which gives the same conclusion.

The Gauss map extends continuously at each corner. We give the details because a regularity theorem for equal contact angles on both walls would not directly treat the two signs here. In the edge graph above, \(f+iv\) is a local conformal coordinate. Indeed the metric in the two base variables is \(g=I+\nabla f\otimes\nabla f\) and the rotated covector of \(df\) is obtained by rotating \(\sqrt{\det g}\,g^{-1}\nabla f=\sigma\). Both \(f\) and \(v\) are continuous at the vertex. The map is injective on a small closed square. Points on one level of \(f\), ordered by \(u\), have increasing \(w\) and strictly increasing \(v\), and only the vertex maps to \(v=0\). Its image is a closed Jordan domain. A Riemann map with the Carathéodory extension therefore gives a conformal half-disk chart centered at the vertex, homeomorphic up to both sides.

Conjugate the local conformal coordinate if required for a consistent orientation. In this chart the two adjacent arcs map by the normal to two circles \(N_1=1/2,\ N_2=1/2\) on the unit sphere. They intersect at \((1/2,1/2,\pm1/\sqrt2)\). Send the positive intersection to zero and the negative one to infinity by a complex spherical linear fractional coordinate. The resulting holomorphic function \(G\) is bounded, since all normals lie in the closed positive octant. On the positive and negative real intervals it lies in two distinct lines through zero. Rotate the target so the first line is real and the second has angle \(\gamma\pi\) modulo \(\pi\), with \(0<\gamma<1\). On the upper half disk with \(0<\arg z<\pi\), \(z^{-\gamma}G(z)\) reflects across both intervals to a holomorphic function on the punctured disk, bounded by \(C|z|^{-\gamma}\). Its singularity is removable by the Laurent coefficient bounds, since every negative Laurent coefficient of order \(k\ge1\) is \(O(r^{k-\gamma})\) on a circle of radius \(r\). Hence \(G\to0\), as required. In particular each corner normal has two components \(1/2\) and the remaining one \(1/\sqrt2\).

\subsection{A double covering of a spherical triangle}\label{sec:B.5}

Use the complex orientation of the sphere for which the Gauss map is holomorphic. It is nonconstant, since a constant normal would have all three components \(1/2\) by (2). Set
\[
                   \mathcal T=\{N\in S^2:N_i>1/2\ (i=1,2,3)\}.
\]
This is a Jordan triangle. Squaring the positive components identifies its closure homeomorphically with a closed planar triangle. The Gauss map takes \(M\) onto \(\mathcal T\) with multiplicity two.

Indeed each boundary arc has image in the quarter circle given by (2) in the closed positive octant. Its endpoints are the appropriate two vertices of \(\mathcal T\). Within that quarter circle its path is homotopic with fixed endpoints to the short triangle side. For any target away from the three quarter circles, this homotopy does not encounter the target. In a spherical chart with pole outside the octant, the winding of the boundary images is therefore of absolute value two inside the triangle and zero outside, by the six-arc order. Winding counts the interior multiplicity with a fixed sign. This is a topological count and requires only continuity at the corners. One can remove disjoint small disks about all inverse images, finite by compactness away from the boundary and isolated zeros, and sum the positive local orders in the complex orientation. The open mapping principle now rules out even interior points mapping to a side or to any exterior portion of a quarter circle, since arbitrarily nearby values outside the triangle off those circles would have to be covered. This proves the assertion.

The map \(J\) is an isometry of the surface, preserving its complex orientation, with \(N\circ J=N\). Its tangent action at the center is \(-I\). Consequently the normal has local degree at least two there, hence exactly two. All other points come in distinct pairs \(p,Jp\) of equal normal. They have local degree one and exhaust their fibers. To see the degree assertion at the center directly, express the nonconstant normal in a local complex chart. The leading power is unchanged by replacing its argument by minus that argument to first order, so its degree is even.

Identify the triangle conformally with the unit disk \(\mathbb D\). Write \(s\) for its disk coordinate and \(n(s)\) for the inverse map to the sphere. Choose the chart so \(n(0)=\mathbf1/\sqrt3\). By the Carathéodory extension the sides correspond to arcs. Permutations fixing the center act by disk rotations and reflections since they are conformal or anticonformal on the sphere. Rotate the disk to put the midpoint of the first arc at 1. Thus the arcs \(I_1,I_2,I_3\) corresponding to \(N_i=1/2\) have midpoints with arguments \(0,2\pi/3,4\pi/3\) in some ordering of the axes. Choose that ordering. Their endpoints are the three roots of \(s^3=-1\). Put \(\alpha=s(N(\mathbf1/2))\) where \(\mathbf1/2\) is the center of the physical cube. We must show \(\alpha=0\).

On each regular open arc the Gauss map takes values strictly inside the corresponding side and has nonzero derivative there. In the straightened coordinates of \hyperref[sec:B.3]{B.3} a holomorphic function extending across the side, with first nonconstant term of degree \(m\), has limiting image directions on the interior half disk sweeping an angle \(m\pi\). The image must stay inside the closed tangent sector of the triangle. At a vertex this sector has angle strictly less than \(\pi\), since the two circles cross transversely. At an open side the angle is \(\pi\), forcing \(m=1\). This proves both assertions. The map thus traverses each open side once per lift, using its two endpoint values. The same reflection principle applied to the disk chart and its inverse makes them smooth with nonzero derivative along open sides.

\subsection{Boundary length in terms of the branch point}\label{sec:B.6}

Use a local inverse \(X(s)\) to the Gauss coordinate on the surface away from \(\alpha\). Its two determinations are \(X\) and \(\mathbf1-X\). On each such branch use the quadratic differential
\[
             \Phi=\langle X_{ss},n\rangle\,ds^2
                 =-\langle X_s,n_s\rangle\,ds^2 ,
\]
where \(\partial_s=(\partial_u-i\partial_v)/2\) for \(s=u+iv\) and products are complex bilinear. It transforms as a quadratic differential since \(X_s\) is tangential. It is holomorphic. In fact \(X_{s\bar s}=0\) by harmonicity, \(n_{\bar s}\) is proportional to \(X_s\) because \(\langle n_{\bar s},X_s\rangle=0\), and \(\langle X_{ss},X_s\rangle=0\). This proves \(\partial_{\bar s}\langle X_{ss},n\rangle=0\).

For a real tangent vector \(T\) in the parameter plane along a principal line,
\[
         2|\Phi(T,T)|=|dX(T)|\,|dn(T)|.                           \tag{4}
\]
Indeed in conformal coordinates aligned with the principal directions the second fundamental coefficients are opposite on the diagonal and zero off it, so \(\Phi(T,T)\) is real and half the signed normal second fundamental form on that tangent. The trace-free shape operator has opposite eigenvalues. In particular \(\Phi\) vanishes precisely at zeros of the differential of the normal when computed in regular immersion coordinates, with the same order by (4) and the smooth positive metric there.

The sign of \(\Phi\) changes between branches, so \(\mathcal Q=\Phi^2\) is a single quartic differential on the disk. At the branch value it has a simple pole. In a coordinate \(t\) on the surface with \(s-\alpha=t^2\), the normal derivative vanishes to order one. The quadratic coefficient in \(t\) thus has a simple zero. Squaring and dividing by \((2t)^4\) gives order \(-1\) in \(s-\alpha\).

On open sides \(\mathcal Q\) is positive on nonzero real boundary tangents by (4) and the curvature-line property. Reflect it across the unit circle. Equivalently in a straightened holomorphic coordinate its coefficient is real there, and the conjugate reflection defines the extension. It has one more simple pole at the reflected \(\alpha\), which means infinity when \(\alpha=0\).

At every endpoint \(v_j\) of the side arcs the reflected quartic differential has pole order at most two. In a regular coordinate there the square root of the absolute value of its coefficient is integrable for planar area. On the disk this follows from \(|\langle X_s,n_s\rangle|\le |X_s||n_s|\) using Cauchy--Schwarz. Both squared lengths integrate to finite multiples of the areas of the surface and the spherical triangle by conformality and the covering count. Reflection preserves local integrability. For the holomorphic punctured-disk coefficient \(q\) in coordinates centered at the endpoint, subharmonicity and the disk mean inequality for \(|q|^{1/2}\) on disks of radius \(|z|/2\) give \(|q(z)|^{1/2}=o(|z|^{-2})\). Thus the pole has order at most three. In coordinates straightening the circle, the coefficient is positive on both real segments, so its order is even.

A nonzero meromorphic quartic differential on the sphere has total order \(-8\), from the change \(ds=-z^{-2}dz\) at \(z=1/s\) and total order zero of a rational function. The two simple poles and three possible double poles exhaust this count. There are no zeros and all three corner poles are double. Hence with a nonzero constant \(C_4\),
\[
              \mathcal Q=\frac{C_4\,ds^4}
                {(s-\alpha)(1-\bar\alpha s)(1+s^3)^2}.
\]
For \(s=e^{i\theta}\) let \(\lambda(\theta)=|dX/d\theta|\) on either branch. Equation (4) now gives
\[
 \lambda(\theta)=c_0\,\frac{\mu(\theta)}{|e^{i\theta}-\alpha|},
 \qquad
 \mu(\theta)=\frac{1}{|1+e^{3i\theta}|\,|dn/d\theta|},
 \qquad c_0=2\sqrt{|C_4|}>0 .                                     \tag{5}
\]
The density \(\mu\) is positive on every open arc, invariant under the six disk symmetries, and integrable. The last fact also follows directly since the arcs in the cube have monotone transverse coordinates and finite length, while the branch value stays inside the open disk.

\subsection{Three equal widths force the branch point to be central}\label{sec:B.7}

Let \(w_i\) be the difference between the two supporting cube planes perpendicular to \(e_i\). Here \(w_i=1\) for every \(i\). On \(I_j\) write
\[
 F_i(\theta)=
 \begin{cases}
 0,& i=j,\\
 n_k(e^{i\theta})/(\sqrt3/2),&\{i,j,k\}=\{1,2,3\}.
 \end{cases}
\]
Then
\[
 w_i=c_0\int_0^{2\pi}
          F_i(\theta)\mu(\theta)|e^{i\theta}-\alpha|^{-1}\,d\theta.    \tag{6}
\]
Indeed the tangent to the \(j\)-th face arc has direction \(e_j\times n\) up to sign, with length \(\sqrt3/2\) before normalization. Thus \(F_i\) is the absolute coordinate speed per unit length. Total variation around all six arcs is \(2w_i\). On going from one \(i\)-face to the other the two intermediate arcs have the same strict direction of change in coordinate \(i\), since each is monotone and their joint endpoint is strictly between the supporting planes. The return has opposite direction. There are two lifts of every side, proving (6).

Suppose \(\alpha\ne0\). By a disk symmetry and relabeling we may put \(\beta=\arg\alpha\) in \([0,h]\) with \(h=\pi/3\). Let
\[
 k(\theta)=|e^{i\theta}-\alpha|^{-1},\quad
 R\theta=4h-\theta,\qquad D(\theta)=k(\theta)-k(R\theta).
\]
Reflection \(R\) exchanges labels 1 and 3. Since \(F_3-F_1\) changes sign and \(\mu\) is invariant, \(w_3-w_1\) is \(c_0\) times the integral of \((F_3-F_1)\mu D\) over \([-h,2h]\). On its interior \(D>0\), because
\[
 \cos(\theta-\beta)-\cos(4h-\theta-\beta)
            =2\sin(2h-\beta)\sin(2h-\theta)>0.
\]
On \(I_1=(-h,h)\) the factor \(F_3-F_1\) is at least \((1/2)/(\sqrt3/2)\). On \((h,2h)\subset I_2\) its absolute value is at most \((1/\sqrt2-1/2)/(\sqrt3/2)\), since both other components of the normal range from \(1/2\) to \(1/\sqrt2\).

Pair \(h+t\) with \(h-t\), \(0<t<h\). The densities \(\mu\) agree by the reflection exchanging 1 and 2. We have
\[
 k(h-t)\ge k(h+t),\qquad k(3h+t)\le k(3h-t)
\]
by comparing cosines relative to \(\beta\). Therefore \(D(h-t)\ge D(h+t)\). The larger positive coefficient on \(I_1\) dominates the possible negative contribution on the paired half arc. The remaining interval \((-h,0)\) contributes strictly positively. This proves \(w_3>w_1\), impossible in a cube. We conclude \(\alpha=0\).

\subsection{Recovering permutation symmetry}\label{sec:B.8}

At \(\alpha=0\), (5) gives identical length elements on arcs related by a disk symmetry. For a permutation \(P\) compare \(\overline M\) to \(P^{-1}\overline M\) by matching the arcs on the same high or low face, point by point at equal normal. This matches endpoints as well, since each such face meets the same two neighboring faces in the six-cycle after relabeling. The arclength elements agree by (5). In the parameter \(\theta\) from the common normal, the derivatives of both arcs are parallel to \(e_i\times n\) and have the same length. Their signs agree since the corresponding endpoint on a neighboring face has its transverse coordinate zero or one, and the other endpoint has that coordinate strictly between zero and one. Thus the two arcs differ by a constant vector. The arc endpoints glue, so this is a single vector for all six arcs. Every face fixes one of its components to zero. The two boundary curves agree.

The two surfaces are Lipschitz minimal graphs over the same bounded planar domain in projection along \(\mathbf1\). Indeed the projected common Jordan curve determines the domain as in \hyperref[sec:B.4]{B.4}. Their continuous boundary values agree. The difference of the heights has zero boundary values, and testing the two minimal graph equations against the positive part of their difference minus any \(\epsilon>0\) gives equality by strict monotonicity of \(p\mapsto p/\sqrt{1+|p|^2}\). This test has compact interior support by continuity and the domain is bounded. Interchange the two graphs and send \(\epsilon\) to zero. The graphs agree. The lower phase is uniquely determined by the surface and the choice of the low corner, so \(F\) is permutation invariant up to null sets.

\subsection{Identification of the cut with a solution on a triangle}\label{sec:B.9}

We now derive the graph from this minimizing downset. The spherical triangle found in \hyperref[sec:B.5]{B.5} gives \(N_i>1/2\) everywhere inside \(M\). In particular no two distinct points of \(M\) are weakly ordered coordinate by coordinate. If \(p\le q\) were such a pair, short steps from \(p\) toward \(q\) enter the upper phase and short steps from \(q\) toward \(p\) enter the lower, contrary to monotonicity. Thus if \(p\le PJp\) with inequality in some coordinate and \(P\) a permutation, \(p\) must be in the lower phase. Indeed the two points are interchanged in phase, and simultaneous boundary membership was just excluded. The reversed test gives the upper phase. These observations also give the labels on the two cubes with all signs equal about the center.

Take \(y=(1-X,Z,W)\), \(0<X,Z,W<1/2\). Suppose first that \(Z\le W\) and let \(P\) interchange coordinates 1 and 2. Then \(PJy=(1-Z,X,1-W)\). If \(X\ge Z\) the first test applies. For \(X<\min(Z,W)\) write \(x=2X,\ t=2(W-Z),\ h=2(Z+W)\). For fixed \((x,t)\in T\) we have
\[
  2x+|t|<h<2-|t|,\qquad
  y=(1-x/2,(h-t)/4,(h+t)/4).
\]
The point at the lower endpoint belongs to the lower open phase by the same test. At the upper endpoint \(W=1/2\) and \(PJy\le y\) with strict inequality in at least one coordinate. This is the upper open phase. Exchange the last two axes if \(t<0\). Thus there is exactly one interior transition, at \(h=H(x,t)\), even in \(t\) by symmetry. This proves the rule of \hyperref[sec:A.1]{A.1} in the open cube.

The implicit function theorem gives smoothness in \(T\). For the parametrization just displayed with \(h=H\), eight times the cross product \(y_x\times y_t\) is \((H_x,1+H_t,1-H_t)\). This points toward the upper phase and has length \(f(\nabla H)\). Hence \(N_2+N_3=2/f>1\), so \(H\) has bounded gradient and a Lipschitz extension to the closed triangle. The endpoint bounds coincide at \(1+x\) on the sloping sides.

The base \(x=0\) has no hidden obstacle. The unique point on each mixed edge has remaining coordinate \(1/2\), since composing inversion with the swap of the two fixed axes preserves this edge and reverses that coordinate. Thus the open arc on \(y_1=1\) joins \((1,0,1/2)\) to \((1,1/2,0)\). By \hyperref[sec:B.4]{B.4} both transverse coordinates lie strictly between 0 and \(1/2\) on its interior. For \(|t|<1\) the limiting graph point can only be on this open arc, since the endpoints have \(|t|=1\). Transversality in the height direction gives a smooth graph up to the open base and \(H_x/f=N_1=1/2\) there.

Minimality in the interior gives the Euler equation for the area density \(f/8\) by compactly supported graph variations. Thus \(D f(\nabla H)-(1/2,0)\) has zero divergence and zero normal component on the base. The weak equation in \hyperref[sec:A.1]{A.1} holds for every indicated test. Indeed away from the vertices the immersion extends smoothly across the artificial sloping cuts inside the cube, and along the open base by \hyperref[sec:B.3]{B.3}. Integrate by parts with the test multiplied by a cutoff zero within \(r\) of the vertices and one beyond \(2r\), with gradient bounded by \(2/r\). The flux is bounded and the cutoff gradients have bounded \(L^2\) norm. The additional term is bounded by a constant times the \(L^2\) norm of the test in the shrinking disks and tends to zero. This proves the asserted equation. Strict convexity of \(f\) gives uniqueness by subtracting two equations and testing with the difference, whose side traces are zero. The same supporting-plane inequality shows that \(H\) minimizes \(\int_T(f(\nabla G)-G_x/2)\) among all Lipschitz functions \(G\) with the side data. Consequently all minimizing downsets coincide.

\subsubsection*{Area and return to a lattice tile}

The interior area is \(6\int_T f/8\) since the six patches cover the surface except for null cuts. At coordinate midplanes the intersections have area zero by the strict normal bounds. On a high wall the trace of the lower phase is the region bounded by the decreasing arc and the two low axes. Its area in \(dt\,dh/8\) is \(\int_{-1}^1(H(0,t)-|t|)\,dt/8\). Low mismatches have the same areas by inversion. Integrating \(H_x\) along the \(x\)-interval gives \(\int_T H_x=3-\int_{-1}^1 H(0,t)\,dt\). Therefore
\[
  \min W=\frac34\left(1+\int_T(f(\nabla H)-H_x/2)\right)=C .
\]

Finally any complementary cube phase reflected evenly into \([-1,1]^3\) gives a tile for \(\Lambda\). Periodization by \(2\mathbb Z^3\) is binary and the absolute centered residues change from \(|y_i|\) to \(1-|y_i|\) under translation by \(\mathbf1\), giving the complementary indicator. Reflection gives matching inner traces and eight copies of each high trace on the outer boundary. Thus the perimeter is \(8W\) and the volume is four. Dilation by \(b\) gives volume one and half-perimeter \(4b^2 W=a^2 W\). Applied to the minimizing downset this establishes the admissibility of \(E_*\) and \(K(E_*)=\kappa\).

\section{Enclosure of the value and variation of the box}\label{sec:C}

\subsection{A two-sided integral certificate}\label{sec:C.1}

Write \(H_0=1+x\). Take any Lipschitz continuous, piecewise quadratic stream function \(\psi\) with \(\psi(0,t)=t/2\) and \(\psi_x^2+2\psi_t^2<2\) in every triangle closure. Put \(q=(\psi_t,-\psi_x)\). Its distributional divergence vanishes. The normal fluxes agree across edges since the tangential derivatives of the shared quadratic trace agree. On the base the outward flux is \(-1/2\). The three-dimensional Cauchy--Schwarz inequality gives
\[
 f(p)\ge q\cdot p+\sqrt{2-\psi_x^2-2\psi_t^2}.
\]
In the variables \((p_1,\sqrt2p_2,\sqrt2)\) the testing vector is
\((q_1,q_2/\sqrt2,\sqrt{1-q_1^2-q_2^2/2})\), of unit norm. For any Lipschitz \(G\) with the side data,
\(\int_T(q-(1/2,0))\cdot\nabla(G-H_0)=0\) by integration on individual triangles. Apply this at \(G=H\) to get
\[
 \frac12+\int_T\left[\psi_t+\sqrt{2-\psi_x^2-2\psi_t^2}\right]
 \le \frac{4\kappa}{3a^2}
 \le 1+\int_T\left[\sqrt{2+G_x^2+2G_t^2}-\frac{G_x}{2}\right]. \tag{V}
\]

The upper bound follows from \hyperref[sec:B.9]{B.9} for every Lipschitz \(G\) with the prescribed side data. The two test functions may be chosen independently.

The program \texttt{triangle\_check.py} reads \texttt{triangle\_64.json} with \(n=64\). The file contains a common denominator \(D\), then nodal numerators for \(G,\psi\) on the triangular grid \((x,t)=(i,i+2j-2n)/(2n)\) with \(i,j\ge0,\ i+j\le2n\), in increasing order of \(i\) then \(j\). The coarse grid uses the even indices. In the halved indices the coarse triangles are the translates of the triangle with vertices \((0,0),(1,0),(0,1)\) and its reflection through \((1/2,1/2)\) in each unit grid square, retaining exactly the triangles inside the index simplex. There are \(n^2\) triangles of equal area \(1/n^2\). Interpolate at vertices and midpoints by the quadratic Lagrange basis \(\lambda_i(2\lambda_i-1),4\lambda_i\lambda_j\) in barycentric coordinates. Shared nodal values imply continuity. The code verifies both boundary conditions and evenness of \(G\). The gradients are affine per element and stored at vertices with denominator \(L=2D\). In the reference orientation, the three barycentric gradients on a coarse triangle are \(n(-1,-1)/2,\ n(2,0)/2,\ n(-1,1)/2\), with all signs reversed for the opposite orientation. Thus the six nodal values give precisely the vertex gradients used in the program.

To verify integration, let \(p_i\) be the two gradient numerators at the three vertices of one element, and let \(\sigma=1\) for \(G\), \(-1\) for \(\psi\). The numerator of the radicand with denominator \(L^2\) is
\[
 R=\sum_{i,j}\lambda_i\lambda_j R_{ij},\qquad R_{ij}=2L^2+\sigma(p_{i1}p_{j1}+2p_{i2}p_{j2}).
\]
Its lower and upper bounds are the minimum and maximum of these integers. Positivity also checks the dual constraint. With \(C_0\) their midpoint rounded down and \(d\) their maximum minus \(C_0\), set \(z=(R-C_0)/C_0\). The code verifies \(d/C_0<1/10\), then chooses \(m\) with
\((d/C_0)^{m+1}/(1-d/C_0)\le10^{-15}\). The first \(m+1\) terms of \((1+z)^{1/2}\) have uniform error at most this amount since the binomial coefficients have modulus at most one.

The truncated polynomial is integrated exactly. For degree \(k=2m\) the code uses the barycentric nodes \((i,j,l)/k\), \(i+j+l=k\). Independently of how the rational weights were generated, their moments against every degree-\(k\) barycentric monomial are verified to equal \(2i!j!l!/(k+2)!\) for the corresponding exponents. This suffices also for every lower degree since the barycentric coordinates sum to one. The binomial tail is bounded on the whole triangle before integration, without any positivity assumption on quadrature weights. The computed truncated mean lies between zero and two, and \(\sqrt{C_0}/L<3\). At the scale \(10^{18}\) integer square root and final divisions introduce less than four units of error including the linear term. Adding or subtracting 3010 units covers this and the tail per element. The final inequalities are cubed and checked as integer comparisons since \(a^6=4\).

The resulting rational bounds are
\[
 \frac{5476752468874943131461}{3276800000000000000000}
 \le\frac{\kappa}{a^2}\le
 \frac{27383762349426398812551}{16384000000000000000000}.
\]
Cubing with \(a^6=4\) gives the interval in \hyperref[sec:A.1]{A.1}. In particular \(1.671372<C<1.671373\).

\subsection{The rectangular problem}\label{sec:C.2}

Let \(w_i>0\), \(w_1w_2w_3=1\), \(D=\operatorname{diag}(w_i)\). Work in the box \(Q_w=\prod_i(0,w_i)\) and impose \(u(w-x)=1-u(x)\) almost everywhere for the indicator of a relative finite-perimeter set \(F\). Denote by \(W_w(F)\) its interior perimeter plus half the area where the trace of \(u\) is one on high faces or zero on low faces. We claim
\[
 \min_{w,F} W_w(F)=\kappa/a^2,\qquad
 W_w(F)=\kappa/a^2\ \Longrightarrow\ w=(1,1,1).                  \tag{7}
\]
Here \(a=2^{1/3}\) and \(\kappa\) is as in Part~\hyperref[sec:B]{B}. The notation \(N\) is the exterior unit normal of \(F\), and \(A_i=w_jw_k=1/w_i\) is the area of either face perpendicular to \(e_i\).

Indeed the flux identity now reads
\[
 W_w(F)=\tfrac12\sum_i A_i+
             \int_{\partial^* F\cap Q_w}(1-\mathbf1\cdot N/2)\,d\mathcal H^2 .
\]
The first term confines the lengths on each bounded sublevel to a compact subset of the positive cone by the product constraint. Pull back to the unit cube by \(D\). The integral becomes homogeneous variation with integrand \(|D^{-1}\nu|-\mathbf1\cdot D^{-1}\nu/2\), uniformly coercive on that compact parameter set. Subsequence convergence of the lengths gives uniform convergence of these integrands on the unit sphere. The variation bound controls the resulting error, so BV compactness and lower semicontinuity give attainment. The filling argument of \hyperref[sec:B.1]{B.1} applies with section lengths bounded by \(w_i\). We may choose a downset minimizing over all pairs, with the same lengths as any given minimizing pair.

For \(I_i=\int_{\partial^* F\cap Q_w} N_i\,d\mathcal H^2\), we have \(0\le I_i\le A_i\). If \(I_i=A_i\) then the same constant test vector as in \hyperref[sec:B.2]{B.2} and the arithmetic-geometric mean give
\[
 W_w(F)\ge A_i/\sqrt2+(A_j+A_k)/2
       \ge 3(1/(4\sqrt2))^{1/3}>1.68,
\]
contrary to the cube trial. For later use, fix the lengths and let \(F\) be a downset minimizing \(W_w\) over all complementary sets for these lengths. If \(I_i<A_i\) for each \(i\), the following geometric conclusions hold without any minimization in the lengths. All six face traces are nontrivial. The corner rectangles in \hyperref[sec:B.2]{B.2} therefore exist with some \(c<\min_i w_i/4\). The high thresholds are now \(w_i-c\) instead of \(1-c\).

All the geometric arguments of \hyperref[sec:B.3]{B.3}--\hyperref[sec:B.6]{B.6} and the width formula in \hyperref[sec:B.7]{B.7} apply without rescaling the metric. In \hyperref[sec:B.3]{B.3} and in the Jordan curve argument, project orthogonally along the actual box diagonal \(w\) onto \(w^\perp\). Both vertices \(0,w\) project to zero, so contraction of the two witnesses about the respective vertices gives points on a common line. For a surface difference \(p+t w/|w|\), \(p\perp w\), the strict ordering obstruction gives \(|t|\le |p||w|/\min_i w_i\), since otherwise all three coordinates of the difference have the same strict sign. This finite Lipschitz bound suffices for the center cutoff, connectedness and area estimates for each box. No uniform slope estimate as the lengths vary is needed. The local perimeter integrand is unchanged. Each of the six planes is orthogonal to the same axis as before, so the contact components are still \(1/2\). At each mixed edge use the distances to its two incident faces and the untouched remaining coordinate, whose range at the edge stays in \([c,w_k-c]\). The quarter-disk estimate is local. The topological and conformal conclusions depend only on the order of the faces, the angles, finite area, the common positive octant and the isometry \(X\mapsto w-X\). In particular (5) and (6) of Part~\hyperref[sec:B]{B} hold for these actual lengths \(w_i\). The spherical parametrization is the same, and \(\alpha\) now denotes the disk coordinate of the normal at \(w/2\).

\subsection{Lengths and the force on each face}\label{sec:C.3}

Use \(s_0=\sqrt3/2\), \(h=\pi/3\), and let \(\lambda\) be the speed in (5) of Part~\hyperref[sec:B]{B}. Each of the two physical arcs with index \(i\) has length
\[
 L_i=\int_{I_i^{\rm arc}}\lambda(\theta)\,d\theta .
\]
Here \(I_i^{\rm arc}\) is the side on the parameter circle, to distinguish it from the projected area used above. On it put
\[
 p_i=s_0-\frac{n_j+n_k}{2s_0},\qquad
 P_i=\int_{I_i^{\rm arc}}p_i(\theta)\lambda(\theta)\,d\theta,\qquad
 c_*=\frac{1-1/\sqrt2}{s_0}.
\]
The two normal components satisfy \(n_j^2+n_k^2=3/4\) and each is between \(1/2\) and \(1/\sqrt2\). Thus \(1/2+1/\sqrt2\le n_j+n_k\le\sqrt{3/2}\), by the minimum at an endpoint and the maximum at equality. It follows that
\[
                            0<p_i\le c_*/2 .                      \tag{8}
\]

Let \(T_i\) be the derivative of the energy when \(w_i\) is increased at speed one, stretching the entire phase affinely in direction \(i\). We claim
\[
                 T_i=\tfrac12(w_j+w_k)+P_i.                       \tag{9}
\]

Here and later length derivatives refer to affine transport, also when the volume changes. Put \(a_0=\mathbf1/2,\ \phi=1-a_0\cdot N,\ V=X_i e_i/w_i\). The derivative of the area integrand on the moving minimal surface, pulled back to time zero, is
\[
    \frac{d}{dt}(\phi\,dA)\Big|_0
       =\operatorname{div}_M\big[\phi V^\top+(V\cdot N)a_0^\top\big]\,dA.
\]
Indeed the normal derivative in time is \(-\sum_{\tau}\langle D_\tau V,N\rangle\tau\) for an orthonormal tangent frame. Expanding the divergence gives the area derivative \(\phi\operatorname{div}_M V\) and this normal correction with factor \(-a_0\), since the two shape terms cancel by symmetry and \(\operatorname{div}_M N=0\). On a wall of index \(j\) the exterior conormal is \(\eta=\pm(e_j-N_jN)/s_0\), with plus on the high face. As \(N_j=(a_0)_j=1/2\), the boundary flux is
\[
      V\cdot[\phi\eta+(a_0\cdot\eta)N]=\pm V_j\phi/s_0=\pm V_jp_j.
\]
Only the high face of index \(i\) contributes. Corners add no term, since the bounded-slope projection bounds the area in a radius \(r\) ball by \(O(r^2)\) and cutoffs cost \(O(1/r)\) in gradient there. The arcs have finite length. The constant face term \(\sum A_i/2\) has derivative \((w_j+w_k)/2\) for the two other indices. This proves (9).

Affine deformation and simultaneous rescaling of the box preserve complementation. Taking infinitesimal logarithmic length changes with zero sum at the minimizing pair yields
\[
                           w_1T_1=w_2T_2=w_3T_3 .                \tag{10}
\]
The derivative in any such direction is the sum of the length derivatives times the length velocities by the smooth affine area formula. We have used no differentiability of a minimized energy with respect to the shape.

\subsection{The strict imbalance}\label{sec:C.4}

Suppose \(\alpha\ne0\). As before, relabel so \(0\le\beta=\arg\alpha\le h\). Retain the reflection \(R\), kernel difference \(D(\theta)\) and arc measure from \hyperref[sec:B.7]{B.7}. The proof of \hyperref[sec:B.7]{B.7} gives the quantitative estimate
\[
 w_3-w_1\ge c_*(L_1-L_3)>0 .                                    \tag{11}
\]
Indeed \(L_1-L_3=c_0\int_{-h}^h\mu D>0\). Pairing the arc \((h,2h)\) with \((0,h)\) costs at most \((1/\sqrt2-1/2)/s_0\) times the corresponding part of this integral, leaving at least \(c_*\) on the whole of \((-h,h)\). By symmetry and (8),
\[
 P_1-P_3=c_0\int_{-h}^h p_1\mu D\le (c_*/2)(L_1-L_3).           \tag{12}
\]

We also need \(w_2\ge w_1\). Exchange indices 2 and 3 by reflecting about the midpoint of side 1. The same comparison now has \(-h\le\beta\le0\). At \(\beta=-h\) the relevant reflection fixes \(\alpha\), so the widths in this comparison are equal. For \(-h<\beta\le0\), \(D>0\) on the same open half circle. To verify the pairing bound in this range, put \(d(\theta)=|e^{i\theta}-\alpha|\). Rationalizing the difference gives
\[
 D(\theta)=
 \frac{4|\alpha|\sin(2h-\beta)\sin(2h-\theta)}
 {d(\theta)d(R\theta)(d(\theta)+d(R\theta))}.
\]
For \(0<t<h\), the numerator at \(h-t\) is at least that at \(h+t\) since \(\sin(h+t)-\sin(h-t)=2\cos h\sin t>0\). Both distances in its denominator are no larger. Indeed
\(d(h-t)\le d(h+t)\) by \(\sin(h-\beta)>0\), and \(d(3h+t)\le d(3h-t)\) by \(\sin(3h-\beta)\le0\). This proves the needed paired inequality. Consequently \(w_2\ge w_1\), with equality only at \(\beta=h\). The same proof as (11)--(12) gives, for a downset minimizing over all complementary sets in a fixed box, with the six contacts and the above labeling,
\[
     0\le P_1-P_j\le (w_j-w_1)/2,\quad j=2,3.
\]
At equality of the compared widths this follows also by reflection. For \(\alpha=0\) all three widths and corrections agree by symmetry.

Now (9), (11) and (12) imply
\[
 \begin{aligned}
 w_3T_3-w_1T_1
  &=\tfrac12 w_2(w_3-w_1)+(w_3-w_1)P_3-w_1(P_1-P_3)\\
  &\ge (w_3-w_1)\big((w_2-w_1)/2+P_3\big)>0 .
 \end{aligned}
\]
This contradicts (10). Thus \(\alpha=0\), so the widths are equal by B (5)--(6) and permutation invariance of their integrands after relabeling. The product condition makes every length one. Part~\hyperref[sec:B]{B} gives (7).

\section{A lower cost for normals outside the spherical triangle}\label{sec:D}

\subsection{The surface density}\label{sec:D.1}

Let \(Q=\prod(0,w_i)\) have arbitrary positive side lengths. Let \(A_i\) denote the area of either face of index \(i\), \(m=1/\sqrt2\), \(a=2^{1/3}\), \(C=\kappa/a^2\). Write \(J(w)\) for the minimum over relative finite-perimeter sets \(F\) with \(1_F(w-x)=1-1_F(x)\) almost everywhere, of
\[
 \tfrac12\sum A_i+\int_{M_F}\Phi(N),\qquad
 \Phi(n)=|n|-\tfrac12\sum n_i,\qquad M_F=Q\cap\partial^*F.
\]
Here \(N\) is the exterior normal and area measure is implicit. Put
\[
 h(n)=\max\left\{\sum_i(p_i-1/2)|n_i|:\ p_i\ge1/2,\ |p|\le1\right\}.
\]
This is an unconditional norm, invariant under permutations. Indeed it is the support function of the convex hull of the independent sign changes of the vectors \(p-\mathbf1/2\), and this hull contains the signed axial vectors of length \(m-1/2\). It dominates \((m-1/2)\|n\|_\infty\). At a nonnegative unit vector \(n\), \(h\le\Phi\), with equality precisely when every \(n_i\ge1/2\). We claim
\[
 \tfrac12\sum A_i+\int_{M_F}h(N)
 \ \ge\ \min\left(J(w),\ \tfrac12\sum A_i+(m-1/2)\min_i A_i\right).       \tag{R}
\]
The second term accounts for a full transition in one direction. It is at least \(3(1/(4\sqrt2))^{1/3}|Q|^{2/3}>1.68 |Q|^{2/3}\). Hence (R) and Part~\hyperref[sec:C]{C} give the sharp lower bound \(C |Q|^{2/3}\), with equality requiring all lengths equal.

\subsection{Regularization and coordinate rearrangement}\label{sec:D.2}

Take \(0<\delta<1/20,\ 0<\epsilon\le1,\ l=1/2-3\delta\). Let \(D\) be diagonal with independent identically distributed entries of mean one, with smooth probability density supported in \((1-\delta,1+\delta)\). Define
\[
 h_\delta(n)=\mathbb E h(Dn),\quad G(n)=h_\delta(n)+\epsilon|n|,\qquad
 \Psi(n)=G(n)-\epsilon l\sum n_i .
\]
Then \(h_\delta\ge h\), with uniform convergence on the sphere. These averages have the exact identity
\[
 \partial_i h_\delta(n)=0\quad(0\ne n,\ |n_i|/|n|\le l).              \tag{R1}
\]
Indeed a maximizing \(p\) for \(h(v)\), \(v\ne0\), has \(p_i=\max(1/2,|v_i|/\lambda)\) with \(\lambda\ge|v|\) determined by the unit norm. Maximize the linear objective minus \(\lambda|p|^2/2\) subject to the three lower constraints. If \(|n_i|/|n|\le l\), then \(|(Dn)_i|/|Dn|<1/2\) uniformly. Since \((1+\delta)l/(1-\delta)<1/2\), the constraint remains active in a neighborhood, and the optimizing coordinate is \(1/2\). The value is locally independent of that coordinate. The average is smooth off zero, by multiplicative convolution in each nonvanishing coordinate in log coordinates, with any coordinate zero at the point omitted in a neighborhood by (R1). Thus \(\Psi\) is smooth off zero, positive, homogeneous of degree one with strictly positive tangential Hessian. On unit normals
\[
                     \partial_i\Psi(N)=0 \quad\Longleftrightarrow\quad N_i=l .       \tag{R2}
\]
For \(N_i>l\) use monotonicity of \(h_\delta\) in positive coordinates. Negative coordinates have nonpositive derivative of \(G\).

Minimize the integral of \(\Psi\) over the same complementary class at fixed lengths. The direct method of \hyperref[sec:B.1]{B.1} applies by positivity, convexity and homogeneity. By \hyperref[sec:A.4]{A.4} we may choose a minimizing downset since \(G\) is unconditional and \(\epsilon l\) is positive.

If the flux \(\int_{M_F}N_i=A_i\) at this downset for some \(i\), then \(\int_{M_F}\Psi\ge (m-1/2)A_i\). Indeed \(|n|-l\sum n_i\) is nonnegative. Otherwise the corner rectangles of \hyperref[sec:B.2]{B.2} exist with the lengths \(w_i\), and all six faces have both traces on positive area.

\subsection{Regularity and equations}\label{sec:D.3}

In this second case let \(M\) be the intervening surface. The graph and connectedness argument in \hyperref[sec:C.2]{C.2} applies with projection along the physical box diagonal. The graph has bounded slope. In particular the area in a ball of radius \(r\) is \(O(r^2)\). Local comparisons in a ball disjoint from its centrally reflected image are legitimate by complementation, with identical energy in the two balls because inversion and complementation preserve the oriented normal together. The center is removable from the weak graph equation by the same cutoff as for Part~\hyperref[sec:B]{B}. On bounded slope ranges the graph integrand has smooth uniformly elliptic Hessian. Thus the surface is smooth in the interior.

For regularity on open faces use De Philippis and Maggi~\cite[Theorem 1.5 and the contact law following (1.3)]{DM}. The autonomous integrand \(\Psi\) has the positive bounds, smoothness and uniform tangential ellipticity required there for each fixed \(\delta,\epsilon\). The comparison is local in a half-space with zero error, using the same extension and restriction as in \hyperref[sec:B.3]{B.3}. The wall singular set has zero counting measure. Thus the interface is \(C^1\) to an open wall and meets it with (R2). This is transverse. Locally write the surface as a graph in a direction parallel to the wall and transverse to the surface. The base is a half-disk and the equation has the natural zero conormal condition for a smooth uniformly convex graph integrand on the gradient range.

For details of boundary smoothness, use coordinates \((y,t)\) on the half-disk with \(t>0\), graph height \(U\), and graph density \(A\). Write \(R(p,q)=(-q,p)\). The equation and boundary data are \(\operatorname{div} DA(\nabla U)=0,\ (DA)_t=0\), where the subscript denotes the flux component. A primitive \(\nabla V=R DA(\nabla U)\) has constant trace which we set to zero. Shrink the chart by continuity to invert \(DA\) on a convex ball about the contact flux. Then
\[
       \operatorname{div}\big[R(DA)^{-1}(R^T\nabla V)\big]=0.
\]
The flux derivative here is \(R(D^2A)^{-1}R^T\) at the corresponding slope. Both equations are uniformly elliptic in the smaller chart. Tangential difference quotients solve linear divergence equations with averaged coefficients and homogeneous conormal or Dirichlet data, respectively. Reflect the first quotient evenly, the second oddly, and both coefficient matrices by conjugation with \(\operatorname{diag}(1,-1)\) on the reflected half. These are weak interior equations by splitting a test into its even and odd parts. The quotients are bounded by the local \(C^1\) bounds. Caccioppoli and the interior De Giorgi--Nash estimate put \(U_y,V_y\) in \(H^1\cap C^\gamma\) locally up to the wall for some \(\gamma>0\). Now \(V_y=-(DA)_t\) and strict ellipticity recover \(U_t\) with the same Hölder continuity. On the original half-disk the coefficients of the differentiated equations are Hölder. In particular \(U_y\) is an \(H^1\) solution of the homogeneous conormal problem with matrix \(D^2A(\nabla U)\) by weak convergence of the difference quotients. We need only \(C^2\) regularity of \(U\) at an open wall. Apply Dong, Jeon and Vita~\cite[Theorem 1.4]{DJV} after scaling, with weight exponent zero, \(k=1\) and zero right side. The matrix is bounded and uniformly positive on the smaller half-disk. Its Hölder bound implies that its mean oscillation on a radius \(r\) half-ball is \(O(r^\gamma)\), a Dini modulus. Thus \(U_y\) has continuous first derivatives up to the flat boundary. In the interior,
\[
  A_{p_t p_t} U_{tt}=-A_{p_y p_y} U_{yy}-2 A_{p_y p_t}U_{yt}.
\]
This extends \(U_{tt}\) continuously to the wall since the coefficient on the left is bounded below. Integration along the normal segments gives \(C^2\) regularity there. No continuity of the reflected coefficients is needed.

Write \(S=dN\) on the tangent plane and \(B=D^2G(N)|_{N^\perp}\). The interior equation is \(\operatorname{tr}(BS)=0\). Indeed under a normal variation of speed \(\zeta\) the derivative of the normal is \(-\nabla_M\zeta\) and that of area is \(\zeta\operatorname{tr} S\) times area. Integration by parts with compact support leaves \(\operatorname{div}_M D\Psi(N)=0\) because \(D\Psi(N)\cdot N=\Psi(N)\). The linear term has zero Hessian, giving the claim. Also
\[
        \operatorname{div}_M(B\nabla_M N_i)=-\operatorname{tr}(BS^2)N_i.            \tag{R3}
\]
Indeed \(\nabla_M N_i=S e_i^\top\), and \(BS\) has zero divergence in its first index. To see this, differentiate \(\operatorname{tr}(BS)=0\) in a tangent frame geodesic at the point, use Codazzi for \(S\) and full symmetry of \(D^3G\) for the derivative of \(B\). The terms normal to the tangent plane in the frame derivatives vanish by \(D^2G(N)N=0\). In indices the two terms of \((\operatorname{div}BS)_j\) are \(G_{ikl}S_{li}S_{kj}+B_{ik}\nabla_j S_{ki}\). Interchanging \(k,l\) in the first term gives \(\nabla_j\operatorname{tr}(BS)\) for the sum. The covariant derivative of \(e_i^\top\) in direction \(t\) is \(-N_i St\), proving (R3).

All components of \(N\) are nonnegative. Each is positive in the interior by (R3), connectedness and its own open wall contact. At a wall \(j\), constancy of \(N_j\) implies that the unit boundary tangent \(\tau\) and conormal \(\eta\) are principal directions, by differentiating along \(\tau\). If \(N_i=0\) there for \(i\ne j\), its conormal derivative vanishes because \(\eta\) lies in the span of \(e_j,N\). This contradicts the boundary point lemma. Thus all components are positive on the open contacts too. In particular the contact arcs are strictly monotone in the two other coordinates, by their tangents parallel to \(e_j\times N\).

\subsection{Control at the mixed edges}\label{sec:D.4}

Near a mixed edge \(x_1=w_1,x_2=0\), put \(u=w_1-x_1,\ v=x_2\). The remaining coordinate is a smooth graph \(x_3=f(u,v)\), \(f_u>0,\ f_v<0\), confined between two levels strictly inside its range. Existence, uniqueness and regularity to the open axes follow from the corner rectangles, \(N_3>0\) and the argument of \hyperref[sec:B.4]{B.4}. Put
\[
 g(p)=G(p_1,p_2,1),\quad \sigma=Dg(\nabla f),\quad
 \nabla V=(-\sigma_2,\sigma_1).
\]
The normal is proportional to \((f_u,-f_v,1)\). The graph integrand is \(g(\nabla f)\) up to linear and constant terms. Thus \(\sigma\) has zero divergence. The Lipschitz potential \(V\) exists on the square, is continuous on its closure, and is normalized by \(V(0,0)=0\). Both partial derivatives are positive. On the axes \(V(u,0)=\epsilon lu\), \(V(0,v)=\epsilon lv\) by (R1) and (R2).

Let \(G_0(q)=G(q_1,q_2,0)\). We have
\[
          |V(P)-V(Q)|\le G_0(P-Q).
\]
This follows from the supporting plane of \(G\) and its unconditional permutation symmetry, including the quarter-turn in two coordinates. For a point \(P=(u,v)\) of Euclidean length \(r\), pick the axis of its larger component, say the first. Then \(\partial_1 G_0(P)\ge\epsilon/\sqrt2\) by the Euclidean summand. By uniform continuity on a compact annulus choose \(t>0\) small enough, independent of direction, so that comparison with \((tr,0)\) yields
\[
                      V(P)\le G_0(P)-c r
\]
for some \(c>0\). Indeed the comparison gives \(\epsilon ltr+G_0(P-tr e_1)\), and the derivative of \(G_0\) along \(e_1\) on that segment exceeds \(\epsilon l\) by a uniform positive amount since \(l<1/\sqrt2\). The other ordering is identical.

The two monotone axis limits of \(f\) at the origin must agree. If distinct, a nontrivial closed interval of heights strictly between them would meet every sufficiently small quarter circle once per height. A level curve of \(f\) then runs from the origin to a point \(P\) on each such circle, with unit tangent \(T=(-f_v,f_u)/|\nabla f|\) in the positive quadrant. Its length is at most \(\sqrt2 r\) by monotonicity. Integrating along it gives
\[
                  \int (G_0(T)-\nabla V\cdot T)\,ds\ge c r .
\]
On the other hand, by homogeneity and unconditional symmetry,
\[
  0\le (G_0(T)-\nabla V\cdot T)|\nabla f|
       = G_0(\nabla f)-\sigma\cdot\nabla f
       \le G(0,0,1).
\]
Here \(T\) is the quarter-turn of the unit gradient, so \(\nabla V\cdot T=\sigma\cdot\nabla f/|\nabla f|\) and the last inequality follows from the supporting plane at \((\nabla f,1)\) and \(G_0(\nabla f)\le g(\nabla f)\). Integrating over levels and applying coarea gives an \(O(r^2)\) upper bound, a contradiction. Monotonicity now gives continuity at the corner.

This proof applies to each mixed edge. The surface closure has six corner points, with just the two indicated incident regular arcs at any corner. Locally this follows from the graph on a closed quarter square. No other edge can be approached by the corner rectangles.

\subsection{Keeping the Gauss map inside the triangle}\label{sec:D.5}

We need no pointwise differentiability at a corner. We first prove that \(N\) has finite Dirichlet energy near it. Let \(i,j\) be the indices of the incident walls. On the closed positive octant of the sphere there is a smooth bounded one-form \(\beta\), smooth also in a neighborhood, with \(d\beta\) the spherical area form and with zero tangential restriction to both arcs \(n_i=l\), \(n_j=l\). Indeed start with any primitive in a disk containing the octant. On each arc take the line integral from the unique intersection. The two resulting functions agree there and have a common smooth extension. Near the intersection use the sum of the two functions in transverse coordinates straightening the arcs. Elsewhere extend from each arc separately and use a partition of unity. Subtract the differential of this extension from the initial primitive.

In an orthonormal eigenframe of \(S\), its eigenvalues either both vanish or have opposite signs with ratio of absolute values bounded above and below by ellipticity and \(\operatorname{tr}(BS)=0\). Thus \(|dN|^2\le C_1(-\det S)\). For a cutoff \(\chi\) supported in the corner chart but vanishing near the vertex, Stokes' theorem on \(M\) gives
\[
 \int\chi^2 |dN|^2\le C_1\left|\int\chi^2 N^*d\beta\right|
       \le C_2\int |\chi|\,|\nabla_M\chi|\,|dN|.
\]
There is no wall term since the Gauss map on each wall lies on the corresponding arc. One can apply Stokes first up to curves just inside the wall and pass to the limit using continuity of the normal and its first derivatives. Absorption gives an upper bound by \(C_3\int|\nabla_M\chi|^2\). A fixed exterior cutoff and an interior cutoff across radii \(r,2r\) have uniformly bounded energy by the quadratic area bound. Fatou proves finite energy.

Consequently one can cut off this corner by curves on which \(N_i,N_j\to l\) uniformly and the third component tends to \(\sqrt{1-2l^2}>l\). For detail, take the Euclidean distance to the corner on the surface. Coarea and Cauchy--Schwarz give
\[
 \int_r^{2r}\int_{M\cap\partial B_t}|dN|\,ds\,dt
       \le O(r)\left(\int_{M\cap B_{2r}}|dN|^2\right)^{1/2}=o(r).
\]
Choose a regular radius with inner integral \(o(1)\), also regular on both wall arcs. Each arc meets the sphere once by strict coordinate monotonicity from its endpoint. The intersection is a compact regular one-manifold with those two boundary points, so one component joins them. Along that component the oscillation is \(o(1)\), and the endpoint conditions give the stated limits. It cuts off the corner in the quarter-square graph chart by the Jordan curve theorem. The cut and the bounded side toward the corner shrink to the vertex, as is also seen by projecting onto the two base coordinates. Use disjoint charts for the six corners.

Suppose a component \(N_i\) takes a value strictly less than \(l\). Cutting off all six corners sufficiently close, it has a minimum below \(l\) away from the cuts. This cannot occur inside by (R3) and the strong minimum principle, since a constant value below \(l\) is excluded by contact with wall \(i\). At a wall \(j\ne i\), \(N_j=l\) and the remaining component is positive. Thus \(\tau\cdot e_i\ne0\). As \(\tau\) is principal, the vanishing tangential derivative of \(N_i\) forces \(S\tau=0\). The trace equation then gives \(S=0\), contrary to the boundary point lemma applied to (R3). Wall \(i\) is excluded by (R2). This proves \(N_i\ge l\) everywhere needed.

\subsection{Passing to the original density}\label{sec:D.6}

Take \(\delta,\epsilon\downarrow0\) together. The energies converge on each fixed competitor by uniform convergence of the densities on the sphere. The minimizing downsets have uniformly bounded interior area by \(h_\delta\ge h\ge(m-1/2)\|\cdot\|_\infty\) and a fixed trial. In the full-transition case the second alternative of (R) holds at once. Otherwise \(\Psi(N)\ge\Phi(N)-o(1)\) uniformly on the unit vectors with all \(N_i\ge l\), by compactness and equality of \(h,\Phi\) on the limiting triangle. The ordinary cost of each such set is at least \(J(w)\). Comparing to any given input and passing to the limit proves (R). No regularity constants for the smoothed problems need to be uniform in the parameters.

\section{A quantitative estimate for arbitrary rectangular lengths}\label{sec:E}

\subsection{The bound}\label{sec:E.1}

Use \(h\) from Part~\hyperref[sec:D]{D} and \(C\) from Part~\hyperref[sec:A]{A}. Let a rectangular box have sides \(x\le u\le v\), \(xuv=1\). Write
\[
 S=xu+xv+uv,\qquad y=v^{-1/2},\qquad B=2/y+y^2-3,\qquad \Delta=v-y .
\]
For a relative finite-perimeter set in this box whose indicator is complemented by central inversion almost everywhere, let \(M\) denote its interior reduced boundary and \(N\) its exterior normal. The claimed estimate is
\[
                   S/2+\int_M h(N)\ge C+G .                       \tag{7}
\]
Put \(c_0=.0123\) and \(q_0=.114\). For \(y<.875\) take \(G=c_0\). Otherwise choose the last available triple with \(y\ge y_0\) in
\[
 (y_0,l,k)=(.875,4.33,.310),\quad(.90,5.5,.301),\quad(.91,6.1,.299).
\]
Define
\[
 G=\min\left(c_0,\ \frac{S-3-B}{10}
                +\frac{3(1+q_0)B+(q_0-2k)\Delta^2}{6}\right).
                                                                    \tag{8}
\]
The bound \(G=0\) remains available. When \(y\ge.90\) we have
\[
                   G\ge\min(c_0,.10(S-3)).                          \tag{9}
\]
Indeed for \(y<1\) the ratio \(\Delta^2/B=(1+y+y^2)^2/(y^3(y+2))\) decreases, as follows by differentiating \((1+y+y^2)y^{-3/2}\). At .90 it is less than 3.5 and \(3(1+q_0)-(.62-q_0)3.5>.60\). The case \(y=1\) is immediate.

\subsection{The arc estimate with two equal short sides}\label{sec:E.2}

By (R) in \hyperref[sec:D.1]{D.1} it suffices to bound the ordinary fixed-box minimum \(J\) and the full-transition cost. The latter exceeds \(C+c_0\) since \((1.671373+c_0)^6<729/32\). For a minimizing downset with six contacts we use the fixed-length formulas of \hyperref[sec:C.2]{C.2}--\hyperref[sec:C.4]{C.4}. In particular, Euler homogeneity of the affinely transported cost gives \(2J=\sum w_iT_i=S+\sum w_iP_i\). There is no assumption of stationarity in the lengths here.

Take \(x=u=y,\ v=y^{-2}\) and first \(.875\le y<1\). If \(\alpha=0\) all widths coincide by B (5)--(6). Otherwise order as in \hyperref[sec:C.4]{C.4}. Since \(w_3>w_1\) and \(w_2>w_1\) unless \(\arg\alpha=h_0=\pi/3\), the two equal minima force \(\arg\alpha=h_0\), \(w_1=w_2=y\), \(w_3=v\). The reflection fixing this ray interchanges indices 1 and 2, so \(P_1=P_2\).

On the half of side 1 with \(0<\theta<h_0\) put
\[
 a'=n_2/s_0,\quad b'=n_3/s_0,\quad U=a'+b',\quad V=b'-a',\quad p=s_0-U/2,\quad s_0=\sqrt3/2 .
\]
The normal moves from the symmetric middle to the corner shared with side 2, where \(n_2=1/2\). Thus \(U^2+V^2=2,\ V\ge0\) and \(U\) decreases. Write \(d\nu=c_{\rm arc}\mu(\theta)\,d\theta\) on \(0<\theta<h_0\). Here \(c_{\rm arc}=2\sqrt{|C_4|}\) is the constant in B (5). Only this scalar in \(d\nu\) depends on the box. Put \(r=|\alpha|\) and \(k_r(t)=(1+r^2-2rt)^{-1/2}\). Define
\[
 K_\pm=k_r(\cos(h_0\mp\theta)),\qquad K_0=k_r(-\cos\theta),\qquad
 D=K_++K_--2K_0,\quad T=D+3K_0 .
\]
We have \(K_+\ge K_-\ge K_0\). The half-arcs at \(\theta,-\theta\) on side 1 have interchanged transverse normal components. Side 2 mirrors side 1. The two halves of side 3 have equal kernel \(K_0\). Thus B (6) gives
\[
 v=2\int(a'K_++b'K_-)\,d\nu,\qquad
 y=\int(b'K_++a'K_-+UK_0)\,d\nu.
\]
Put \(L=2y+v,\ H=2P_1+P_3,\ q=(2C-3)/3>q_0,\ m=s_0/(1/2+q)>1.40989\). Here \(H\) denotes a sum of corrections. Adding widths and adding corrections give \(L=2\int UT\,d\nu,\ H=2\int pT\,d\nu\). At the cube \(r=0\), \(T\) is constant and \(H/L=q\) by homogeneity. The normalized mean of \(U\) under \(\nu\) is therefore \(m\), since only an overall factor in \(\nu\) depends on the box.

Both \(K_0\) and \(T\) increase weakly with \(\theta\). The three arguments of \(k_r\) are the roots of \(4z^3-3z=-\cos(3\theta)\). On the open interval the derivative of their summed values under \(k_r\) with respect to the increasing right-hand side is one quarter the second divided difference of \(k_r'\) at these roots, by implicit differentiation. It is nonnegative since \(k_r^{(3)}\ge0\). Integrating the product of differences at two independent angles therefore gives nonnegative covariance of \(m-U\) with either weight. Collecting the identities yields
\[
 \begin{aligned}
 2J&=3+B+\sum_i w_iP_i,\qquad w=(y,y,v),\\
 P_1-P_3&=\int pD\,d\nu,\qquad 0\le K_+-K_-\le D,\\
 \Delta&=\int (UD/2-3V(K_+-K_-)/2)\,d\nu,\\
 H-qL&=(2s_0/m)\int(m-U)T\,d\nu\ge0,\quad
                                  \int(m-U)K_0\,d\nu\ge0 .
 \end{aligned}
\]

For each listed pair \((l,k)\), Cauchy--Schwarz gives
\[
 p-kU/2+3kV/2\le l(m-U),
 \qquad s_0+\sqrt{2((l-(1+k)/2)^2+(3k/2)^2)}<1.40989\,l .
\]
Since \(D\ge K_+-K_-\ge0\) and \(V\ge0\), multiplication by \(D\) and integration give
\[
 P_1-P_3\le k\Delta+l\int(m-U)D\,d\nu
                 \le k\Delta+\frac{lm}{2s_0}(H-qL).
\]
Since \(3\sum w_iP_i=LH-2\Delta(P_1-P_3)\) and \(L^2=9+3B+\Delta^2\), we obtain
\[
 6(J-C)\ge3(1+q)B+(q-2k)\Delta^2+(L-lm\Delta/s_0)(H-qL).
\]
The last term is nonnegative. Indeed \(L/\Delta=(1+2y^3)/(1-y^3)\) increases, and \((1/2+q_0)L(y_0)>l\Delta(y_0)\) at each of the three endpoints. Replace \(q\) in the first two terms by \(q_0\) to get the claim at equal short sides. The cube follows from \hyperref[sec:B.9]{B.9}. For exact arithmetic in the order of the three triples, replace \(s_0\) by its upper bound .866026. The squared slack \((1.40989l-.866026)^2-2[(l-(1+k)/2)^2+(3k/2)^2]\) exceeds .00130, .00662, .00123 respectively. The three values of \(.614 L(y_0)-l\Delta(y_0)\) exceed .0096, .0231, .0436.

At \(y=.875\), the expression before taking the minimum with \(c_0\) equals \(2978293/230496000>c_0\). If \(J<C+c_0\) anywhere below .875, minimize \(J\) on \(0<y\le.875\). The face cost diverges at zero and compactness is given in \hyperref[sec:C.2]{C.2}. The minimizer is interior, outside the full-transition case. For its affinely transported downset the derivative along \((e^{-t}y,e^{-t}y,e^{2t}v)\) must vanish. By Part~\hyperref[sec:C]{C} (9), (11), (12), half this derivative is
\[
         y\Delta/2+\Delta P_3-y(P_1-P_3)>0
\]
because \(P_3>0\) and \(P_1-P_3\le\Delta/2\). This proves the constant branch. Only values at fixed \(v\) will be used when separating \(x\) and \(u\), so the changes of \(k\) require no differentiability across their endpoints.

\subsection{Freeing the shorter lengths}\label{sec:E.3}

Fix \(v\). For \(y<.875\) the penalty is constant. Otherwise it is the minimum of a constant and a function of \(S\) of slope .10. If \(J-G<C\) occurs, minimize this difference on \(v^{-2}\le x\le v^{-1/2}\) with \(u=1/(vx)\). Compactness applies and equal shorter sides have just been excluded, so \(x<u\). We have \(S\le 2J<2(C+c_0)<3.37\), and no full transition.

Use the force comparison of \hyperref[sec:C.4]{C.4}, which compares the shortest side separately with each other side. Thus
\[
 xP_x+uP_u+vP_v=2J-S\ge2C-S,\quad
 0\le P_x-P_u\le (u-x)/2,\quad P_v\le P_x .
\]
In particular with \(L'=x+u+v\), \(L'P_u\ge2C-S-(x+v)(u-x)/2\). For the motion \((e^{-t}x,e^tu,v)\), at zero the transported cost has derivative
\[
  uT_u-xT_x=(u-x)(v/2+P_u)-x(P_x-P_u)
       \ge (u-x)((v-x)/2+P_u).
\] Multiplying the bracket by \(L'\) gives a lower bound
\[
 2C-S+(v^2-1/v)/2 ,
\]
since \((v-x)L'-(x+v)(u-x)=v^2-1/v+x(v-u)\). The bracket exceeds \(.10v\) because \(vL'=v^2+S-1/v\) and
\[
             1.10 S <2C+.40(v^2-1/v).
\]
For \(1\le v\le1.5\) use \(S\le v^2+2/v\) by maximizing \(x+1/(vx)\), then \(.70v^2+2.60/v<2C\) by convexity at the two endpoints. For \(v\ge1.5\) use \(1.10(3.37)<2C+.40(1.5^2-1/1.5)\). For a small negative \(t\) the sides remain ordered. We compare the transported set in this new box with the putative minimum, so no derivative of the minimized value \(J\) is involved. The left derivative of \(G\) is at most \(.10v(u-x)\), since \(S'=v(u-x)\). Small negative \(t\) therefore improves the objective, including at \(u=v\), a contradiction.

\subsection{Two forms used below}\label{sec:E.4}

For any side lengths of product one the following estimates thus hold for the same phase. One can discard the gain entirely by \hyperref[sec:D.1]{D.1}, use the full value in (8), or use
\[
     \min(.0123,(S-3)/10)\quad\text{if}\quad \max_i w_i\le .90^{-2}.
\]
The last option is (9), used in \hyperref[sec:H.2]{H.2}. For the full gain it is convenient to expand the second entry of the minimum in (8) as
\[
        (S-3)/10 + .457(2\sqrt v+1/v-3)
                          -(2k-.114)(v-1/\sqrt v)^2/6 .
\]
The signs of the two coefficients determine which one-sided root bounds are needed in \hyperref[sec:J.1]{J.1}. For \(y<.875\) the bound is the constant .0123, independent of the two shorter lengths. The scalar checks in \texttt{box.py} verify the endpoint inequalities of this part by rational arithmetic.

\section{Translation labels and the equality case at fixed lattice}\label{sec:F}

\subsection{Segment counts}\label{sec:F.1}

Write any unit-covolume lattice as \(AL_0\), \(|\det A|=1\), by mapping a basis to a basis. Let \(j(x)\) be the triple in \(\Lambda\) for which \(x\in E+bAj(x)\), defined almost everywhere. Then \(j(x+bAv)=j(x)+v\) for \(v\in\Lambda\). Orient each interface with normal \(N\) pointing from the minus side to the plus side, and let \(d=j^+-j^-\) be its actual jump. The local representation of \hyperref[sec:A.3]{A.3} applies. In particular \(Dj\) on the lift has density \(d\otimes N\) against interface area by summing the finite list of phase derivatives on each bounded patch. Since \(j(x)-A^{-1}x/b\) is periodic, integration of its derivative against a constant on the torus gives
\[
                 b\int d\otimes N\,dm=A^{-1}.                   \tag{F}
\]
One may choose either orientation when both \(N,d\) change sign. In (1) below begin with \(A=I\).

For an even nonnegative weight \(g(d)\) suppose that every finite list of nonzero lattice increments summing to \(v\ne0\) has sum of weights at least one. Then
\[
                  b\int g(d)|v\cdot N|\,dm\ \ge\ 1.                   \tag{1}
\]
Indeed almost every segment from \(x\) to \(x+bv\) has by BV slicing finitely many changes of label whose sum is \(v\). For each jump type, integrate the unsigned count along such segments and average the starting point over a period. Projection of the rectifiable jump set onto \(v^\perp\) has area Jacobian \(|N\cdot v|/|v|\), counting multiplicities. Each crossing is covered by an interval of starting points of length \(b|v|\) along the same line. Lifting the starting box to all its translates, the indicators of the translated boxes sum to one for each of the starting points on this interval, almost everywhere. This gives the mean on the left of (1). Only finitely many distinct labels occur in the original starting box enlarged by the segment. The argument is unchanged for a determinant-one image \(bA\Lambda\) with displacement \(bAv\), replacing \(v\cdot N\) by \(Av\cdot N\).

The same proof works with any common lower bound on the cost of a path in place of one, even for weight zero on some jump classes. Only the increments along the segment enter. No regularity of the topological boundary is used.

\subsection{Binary tests on changing tori}\label{sec:F.2}

For any linear automorphism \(D\) of \(\Lambda\), let \(\chi_D(d)\in\{0,1\}\) be the common parity of the coordinates of \(D^{-1}d\). For any upper triangular \(Y\) with positive diagonal \(w_i\) of product one, put \(S=\sum_i1/w_i\) and let \(G(w)\) be the gain in \hyperref[sec:E.1]{E.1}, sorting lengths as there. Then
\[
 b\int\chi_D(d)\,h\big(Y^{-T}D^TA^TN\big)\,dm
                          \ \ge\ C+G(w)-S/2 .                    \tag{T}
\]
One may always replace the gain by zero. Indeed \(|\det D|=1\) by preservation of covolume. Apply \(Y(AD)^{-1}\) to the tiling. Area vectors transform up to orientation by its inverse transpose and the labels in \(Y L_0\) become \(D^{-1}j\). In the transformed coordinates divided by \(b\), take the phase of even label on the torus with periods \(2Y\mathbb Z^3\), complemented under shift by \(Y\mathbf1\). Its reduced boundary counts just the odd jumps, by the two traces in \hyperref[sec:A.3]{A.3}. The physical period volume is two, so the left side is \(b^3/2=1/8\) times its total \(h\)-perimeter in these coordinates.

Project along the first axis. The base has periods \(2Y'\mathbb Z^2\) for the trailing block \(Y'\) and the circles have length \(2w_1\). Changing lifts on the base translates a fiber by a constant. By \hyperref[sec:A.4]{A.4} we may center the sections on the product with this same base without increasing \(h\)-cost. Their lengths satisfy \(f(y+Y'\mathbf1)=2w_1-f(y)\), so the complement shift becomes \((w_1,Y'\mathbf1)\). Repeat in the second direction, keeping the first circle in the base, then in the third. Nesting preserves all previous centerings. The final product has the separate reflections and the shift \(w\) complements its phase. The restriction to the positive box is therefore centrally complemented. The eight open octants contribute eight times the same area cost, and any omitted cost is nonnegative. Part~\hyperref[sec:E]{E} proves (T).

For \(Y=D=A=I\) we will use just the lower bound \(C-3/2\).

\subsection{Seven tests on the fixed lattice}\label{sec:F.3}

Now take \(A=I\). The fourteen short jumps are the eight sign triples and the six doubled coordinate vectors. We prove \(K(E)\ge\kappa\) and determine all equality cases.

Write \(s_1,\ldots,s_4\) for the four sign triples of product one and use these as the first four displacements. For \(v=s_j\) use these weights on nonzero \(d\in\Lambda\).
\[
 g_v(d)=\begin{cases}
 1 & d=\pm v,\\
 1/3 & d=\pm s_k,\ k\ne j,\\
 2/3 & d=\pm v\pm s_k,\ k\ne j,\\
 1/2 & \text{otherwise}.
 \end{cases}                                                        \tag{2}
\]
Signs in the third line are independent. Three or more increments always cost at least one. A single one costs one when it is \(v\). In a two-step path if either costs \(1/3\) the other must be on the third line. Otherwise both cost at least \(1/2\).

For the three displacements \(2e_i\) use
\[
    \alpha_i(d)=\tfrac12\operatorname{dist}(d_i,4\mathbb Z).
\]
This is subadditive by the triangle inequality modulo four and equals one at \(2e_i\).

\subsubsection*{The angular inequality}

For a unit normal \(N\) put
\[
 f(d,N)=\frac9{32}\sum_v g_v(d)|v\cdot N|+
                    \frac14\sum_i\alpha_i(d)|N_i|,\qquad
 h(N)=\max_{\substack{p_i\ge1/2\\ |p|\le1}}\sum_i(p_i-1/2)|N_i|.
\]
For every nonzero \(d\in\Lambda\),
\[
                 f(d,N)+1_{\{d\ {\rm odd}\}}h(N)\ \le\ 1.            \tag{3}
\]
The inequality is strict if \(d\) is outside the fourteen vectors on the short list.

Choose \(\sigma_v=\pm1\) so that \(\sigma_v v\cdot N=|v\cdot N|\). Then \(64f\le c\cdot |N|\), with componentwise absolute values and
\[
                 c=16\alpha+\left|\sum_v 18g_v(d)\sigma_v v\right|.
\]
An even jump \(\pm2e_i\) has \(g_v=2/3\) for all \(v\), \(\alpha=e_i\). For a jump with two entries of absolute value two and the other zero, the two \(v\)'s whose signs on the occupied indices agree with the jump up to overall reversal have weight \(2/3\), the others \(1/2\). The corresponding two entries of \(\alpha\) are one. All other nonzero even jumps have every \(g_v=1/2\) and may be bounded by increasing \(\alpha\) to \(\mathbf1\). The sixteen sign choices give respective maxima for \(|c|^2\) of
\[
                              4096,\qquad3848,\qquad3468 .
\]
These are at most \(64^2\), strictly so in the last two cases.

For odd jumps all \(\alpha_i=1/2\). For a sign triple one weight is one and the others \(1/3\). The same sixteen choices give \(c/64\) bounded componentwise, up to permutation, by
\[
                 (1/2,1/2,1/2)\quad\text{or}\quad (11,5,5)/16 .
\]

For any other odd jump all four weights are \(1/2\). The corresponding bounds are \((26,26,26)/64\) or \((11,2,2)/16\). For explicit reproduction, loop over \(d\) with entries \(0,\pm2\) having one or two zeros, then over the eight sign triples, then \((2,2,2),(3,3,3)\) to dominate all remaining even and odd cases. Use weights \(18g_v=18,6,12,9\) in the respective lines of (2), add \(16\alpha\) after taking the absolute sum for each of the \(2^4\) signs and sort decreasingly. The sorted odd lists, also checked in \texttt{fixed.py}, are \((20,20,20),(32,32,8),(32,32,32),(44,20,20)\) and \((8,8,8),(26,26,26),(44,8,8)\). Adding \(p-\mathbf1/2\) to the first bound for a short odd jump gives the unit-ball constraint. For the second one the squared norm after addition is at most
\[
             1+\frac{27}{256}+\frac38(m-1)<1,\qquad m=1/\sqrt2 .
\]
Indeed \(p_1\le m\), \(p_2+p_3\ge1\). The two long odd bounds give strict inequalities since the first is strictly below the half-vector and the second is dominated by the already strict second bound. This proves (3) by Cauchy--Schwarz.

The weighted sum of (1) gives
\[
              \int f(d,N)\,dm\ \ge\ \frac{4\cdot9}{32b}
                         +\frac{3}{8b}=\frac{3}{2b}.
\]
Combine this with (3). If \(V\) is the even phase in units \(b\) on the torus of periods two, the odd jumps give precisely its perimeter. Thus
\[
                     K(E)\ge \frac3{2b}
                           +\frac{b^2}{2}\int_{\partial^*V}h(N).
\]

By (T), multiplying the right side by \(b\) gives at least \(C\). Equality forces almost every jump to be short by strictness in (3). For these jumps we have a second pointwise bound,
\[
               1\ge d\cdot N/2+1_{\{d\ {\rm odd}\}}h(N).         \tag{4}
\]
For an axis this follows from \(|N|=1\). For an odd jump use \(d\cdot N\le\sum |N_i|\), then Cauchy--Schwarz in the definition of \(h\). The integrated right side is again at least \(\kappa\) by (F) and (T). Thus (4) holds with equality almost everywhere whenever \(K(E)=\kappa\).

\subsection{Recovery of the tile from the equality conditions}\label{sec:F.4}

Work in units \(b\), writing \(j\) for the label function in these units. In particular \(j(x+v)=j(x)+v\) for \(v\in\Lambda\). For almost every axial interface the oriented normal is \(d/2\). On every odd interface up to area zero,
\[
               d_i N_i=|N_i|,\qquad |N_i|\ge 1/2 \quad(1\le i\le3).    \tag{5}
\]
Indeed equality in both inequalities for (4) is necessary. A maximizing \(p\) for \(h\) must be the vector of absolute components of \(N\) by equality in Cauchy--Schwarz.

Fix the first direction and write \((x,y)\) with \(y\in\mathbb R^2\). For each integer \(k\) the set \(\{j_1\ge k\}\) is an epigraph \(x>t_k(y)\) up to null sets, with \(t_k\) globally Lipschitz. On the jump set of its indicator the measure derivative points to the increasing side of \(j_1\), with first component at least \(1/2\) in the unit direction. Thus all distributional derivatives in directions \((s,v)\) with \(s\ge\sqrt3|v|\) are nonnegative. This uses the locally finite partition formula, as only jumps changing \(j_1\) contribute. The indicator is nondecreasing in those directions by convolution. In particular it is nondecreasing on almost every \(x\)-line and has a finite threshold since \(j_1-x\) is bounded. For each transverse displacement \(v\) the two cone comparisons give
\[
               |t_k(y+v)-t_k(y)|\le\sqrt3 |v|
\]
for almost every \(y\). Mollifying the locally bounded thresholds and passing to Lebesgue values gives the claimed representatives.

Equivariance gives
\[
 t_k(y+2e)=t_k(y),\qquad t_{k+2}(y)=t_k(y)+2,\qquad
 t_{k+1}(y+(1,1))=t_k(y)+1,
\]
where \(e\) is either transverse coordinate vector. Therefore
\[
                     c(y)=(t_0(y)+t_1(y))/2
\]
is invariant under both transverse periods and under \((1,1)\). The first coordinate label equals zero precisely on \((t_0,t_1)\) up to null sets. For almost every line, the whole label is constant there. Indeed a change leaving \(j_1\) fixed must be an axial contact in another direction, whose normal has first component zero. Such contacts make no jumps on almost every line by BV slicing. Consequently almost every positive-length first section of the tile of label zero is the entire interval \((t_0,t_1)\) up to null sets.

Write \(\widehat E=E/b\) and \(A_0=\{y:\ell(y)>0\}\), \(\ell(y)=|\widehat E_y|\). Equivariance of \(c\) makes \((x,y)\mapsto(x-c(y),y)\) commute with the entire lattice. It is a bi-Lipschitz measure-preserving shear by the threshold bounds and Fubini. It sends \(\widehat E\) to its first Steiner symmetrization up to null sets. Hence the centered tile remains admissible after scaling back. Its perimeter cannot fall by \hyperref[sec:F.3]{F.3}, so the Euclidean centering inequality of \hyperref[sec:A.4]{A.4} is an equality.

Here is the implication for the section centers, including the singular part of \(D\ell\). With notation as in \hyperref[sec:A.4]{A.4}, put \(V=(|N_1|,N_\perp)\) on \(\partial^*\widehat E\). The pushforward \(m_0=\pi_\#(V\mu)\) has components \((2\,1_{A_0}\,dy,-D\ell)\). Its total variation is the centered perimeter by (P), hence equals the mass of \(\mu\). Let \(z\) be a Borel polar vector of \(m_0\), chosen with norm at most one everywhere. Then
\[
                 \int(1-V\cdot z\circ\pi)\,d\mu=0.
\]
The integrand is nonnegative and \(V\) is unit, so \(V=z\circ\pi\) almost everywhere. By slicing and the area formula the two endpoints above almost every \(y\in A_0\) therefore give the same \(V\). Their outer normals are the normalizations of \((-1,\nabla t_0)\) and \((1,-\nabla t_1)\). Indeed the Lipschitz graphs are differentiable almost everywhere, their tangents agree almost everywhere on the intersection with the reduced boundary by rectifiability, and the signs are fixed by slicing. Equality of first components after taking absolute values gives equal denominators. Thus \(\nabla(t_0+t_1)=0\) almost everywhere on \(A_0\).

Wherever \(t_1>t_0\), the intervening label has the form \((0,2j,2k)\) on almost every such line. Translating transversely by \((-2j,-2k)\) brings the section to \(A_0\). Periodicity gives \(\nabla c=0\) there too. The identities for \(t_k\) show that \(0\le t_1-t_0\le2\) and that this difference changes to its complement in two under shift by \((1,1)\). This shift preserves \(c\), so its gradient also vanishes almost everywhere on the zero-length set. The Lipschitz function \(c\) is constant.

Apply the same argument to each direction of the original tile. Translating by the three constants in these units gives a tile even and nonincreasing in the absolute coordinates, contained modulo null sets in \([-1,1]^3\). Indeed the one-dimensional sections are centered intervals of length at most two. Its \(2\mathbb Z^3\) periodization and its shift by \(\mathbf1\) are complementary by tiling. Hence the restriction to the positive unit cube is a complementary downset. The perimeter identity at the end of \hyperref[sec:B.9]{B.9} forces \(W=C\), so uniqueness there gives exactly the reference tile. Conversely that tile and all its translates attain \(\kappa\). This completes the fixed-lattice result.

\section{Uniform estimates for triangular presentations}\label{sec:G}

Consider a chosen presentation \(AL_0\) with \(|\det A|=1\) and \(\delta=\operatorname{tr}(A^TA)-3\le.0027\). The determinant forces \(\delta\ge0\). This part constructs a cost on the actual jumps with a pointwise upper bound and a complementary integral lower bound. No assumption on the normal moment is made here.

\subsection{A path criterion}\label{sec:G.1}

After a QR decomposition (orthogonal and upper triangular factors), rotate or reflect the physical coordinates and use upper triangular \(A\) with positive diagonal \(w_i\) and write \(B=A^{-1}\), \(Z=B-\operatorname{diag}(B_{ii})\). Let
\[
 s_1=(1,1,1),\quad s_2=(1,-1,-1),\quad
 s_3=(-1,1,-1),\quad s_4=(-1,-1,1).
\]
The short jumps are \(\pm s_i,\pm 2e_k\), with \(e_k\) the coordinate vectors. For numbers \(t_i\) and a common vector \(J\) define
\[
 \begin{aligned}
 R_i&=B_{ii}-t_i,&
 p_j&=((\operatorname{diag}(t_i)+Z)^Ts_j+J)/8,&
 m_j&=p_j\cdot s_j .
 \end{aligned}
\]
Then \(\sum_j s_jp_j^T+\operatorname{diag}(R_i/2)=B/2\) by the two identities \(\sum s_j=0\), \(\sum s_js_j^T=4I\). Taking its trace in \hyperref[sec:G.2]{G.2} will turn the seven path bounds into half the sum of the reciprocal diagonal lengths.

For each \(j\) fix three more weights \(c_j,e'_j,f_j\). In a discussion of a single \(j\) write \(m,c,e,f,p\) for \(m_j,c_j,e'_j,f_j,p_j\). Assume \(R_i>0\) and
\[
 m>0,\quad m/4<c<e<f,\quad e<m/2,\quad f<5m/8,\quad f<2c .
\]
On a short jump \(d\) the sign of \(p\cdot d\) must be that of \(s_j\cdot d\). Require that \(Y=|p\cdot d|\) exceed \(f\) on the axes, and satisfy \(Y>m/4\) and \(Y+e+c>m\) on short odd jumps.

Use the following even function \(g_j(d)\) of the \emph{actual nonzero jump} \(d\in\Lambda\). Put \(\alpha_i(d)=\operatorname{dist}(d_i,4\mathbb Z)/2\).

\begin{enumerate}
\item On the short list use \(Y\).
\item For \(d=\pm(s_i-s_k)\), \(i\ne k\), use \(c\) if \(j\notin\{i,k\}\). Otherwise use \(m+p\cdot s_l\), where \(l\) is the other member of the pair. This equals the weight of the short axis \(s_j+s_l\).
\item For any remaining even jump use \(e\) if all \(\alpha_i=1\), and \(f\) otherwise.
\item For \(d=\pm(2s_i+s_l)\), \(i\ne l\), use \(m-f\) for \(j=i\), \(m-e\) for \(j=l\), and \(m-c\) otherwise. The sign triple up to reversal identifies \(i\), and the coordinate of modulus three then identifies \(l\).
\item For every other long odd jump use \(m-e\).
\end{enumerate}

Every finite path of nonzero jumps summing to \(s_j\) has total weight at least \(m\). Every step costs at least \(m/4\), so it suffices to check paths of at most three steps. One step is exact.

\begin{itemize}
\item For three odd steps all short, use the absolute linear functional \(p\). Two or more long steps cost at least \(3m/8\) each. One long step costing at least \(m-e\) also suffices. In the remaining case it is \(\pm(2s_j+s_l)\). The two short steps then cost at least \(m+p\cdot s_l\) or \(3m+p\cdot s_l\), both greater than \(f\).
\item For one odd and two even steps, a long odd step suffices since \(2c>f\). For a short odd step use \(Y+e+c>m\) if either even step costs at least \(e\). Otherwise both even steps are differences perpendicular to \(s_j\). The short odd step must have dot product three with \(s_j\), so is \(s_j\).
\item For two steps with a short odd step, \(\pm s_j\) already suffices. A step \(s_k\) for \(k\ne j\) leaves the associated difference, and the two weights sum to \(m\). A step \(-s_k\) leaves the short axis \(s_j+s_k\), so the linear triangle inequality applies.
\item For two steps with a long odd step, an even weight at least \(f\) suffices. At weight \(e\) the odd step is congruent to \(-s_j\) modulo four. A special step \(\pm(2s_i+s_l)\) is congruent to \(\mp s_l\), forcing the positive sign and \(l=j\), hence the weight \(m-e\). A nonspecial step also costs \(m-e\). At weight \(c\) the even step is \(s_i-s_k\) with \(i,k\ne j\) after ordering. The other step is \(-2s_i-s_l\) with \(l\) the fourth index, of weight \(m-c\).
\end{itemize}

\subsection{Return to the cell}\label{sec:G.2}

Let \(N\) be the physical unit normal, \(d\) the jump of the tile label in \(\Lambda\), and \(dm\) the interface area counted once per unit volume. Thus \(\int dm=K(E)\). Write
\[
 \begin{aligned}
 h(N)&=\max_{p_i\ge 1/2,\ |p|\le1}\ \sum (p_i-1/2)|N_i|,\\
 F(d,N)&=\sum_j g_j(d)|As_j\cdot N|
               +\sum_i R_i\alpha_i(d)|Ae_i\cdot N| .
 \end{aligned}
\]
The segment test of \hyperref[sec:F.1]{F.1} with actual displacements \(bAs_j\) gives the four bounds \(m_j\). The subadditive \(\alpha_i\) has value one on \(2e_i\), so the displacements \(2bAe_i\) give the other three. The first four integral bounds sum to \(\sum m_j\) after multiplication by \(b\), and the other three give \(\sum R_i/2\). Taking the trace in the identity in \hyperref[sec:G.1]{G.1} gives \(b\int F\,dm\ge\operatorname{tr}B/2\). Suppose
\[
          F(d,N)+1_{\{d\ {\rm odd}\}}h(N)\le1
                  \qquad (|N|=1).                                \tag{2}
\]
Then by the skew-torus centering in \hyperref[sec:F.2]{F.2} with \(Y=A,D=I\),
\[
                  bK(E)\ge C+G(w).                               \tag{3}
\]
Here \(G(w)\) is any justified gain for the centrally complemented box, as in Part~\hyperref[sec:E]{E}. Indeed \(b\int_{\rm odd} h\,dm\) is at least the relative \(h\)-cost on the centered box, since the full torus contributes eight octants with factor \(b^3/2=1/8\). The half-sum of face areas in the box is \(\operatorname{tr}B/2\). This argument requires no affine optimality.

\subsection{A uniform choice of weights}\label{sec:G.3}

Write \(H=B-I\) in entry order \(11,22,33,12,13,23\). Let \(D=\operatorname{diag}(2,2,2,1,1,1)\), \(r=.055\), \(\tau=.30r^2\). We first check
\[
 \|H\|_D^2\le r^2,\qquad 0\le\theta=\operatorname{tr}H\le\tau.
                                                                    \tag{4}
\]
Here the norm squares the six entries with weights \(D\). Each \(w_i\in(a_0,b_0)=(.969,1.031)\), since
\((w_i-1)^2(1+2/w_i)=w_i^2+2/w_i-3\le\delta\)
by the product constraint and the expression exceeds .0027 at both endpoints, increasing away from one. For \(f_0(s)=s^2-1-2\log s\), Taylor's inequality gives \(f_0(s)\ge(1+b_0^{-2})(s-1)^2\) on that interval. The sum of the three \(f_0(w_i)\) and the squared norm of the strictly upper part of A is \(\delta\). If the latter norm is \(d\), then \(d<.052\). The off-diagonal entries of \(B\) are \(-w_3 A_{12}, A_{12}A_{23}-w_2 A_{13},-w_1 A_{23}\). Hence
\[
 \|H\|_D^2 \le \frac{2(\delta-d^2)}{a_0^2(1+b_0^{-2})}
                +(b_0+.026)^2 d^2 \le r^2 .
\]
For \(g_0(s)=1/s-1+\log s\), the ratio \(g_0'/f_0'=1/(2s(s+1))\) away from one gives \(0\le\sum g_0(w_i)=\theta\le\delta/(2a_0(a_0+1))<\tau\), integrating from one in either direction.

Choose \(t_i=t+\lambda H_{ii}\), \(J=\mu(Z_{23},Z_{13},Z_{12})^T\) and
\[
 \begin{aligned}
 e'_j&=g+\nu(m_j-3t/8),\qquad c_j=e'_j-d_0,\qquad f_j=e'_j+d_1,\\
 (t,g,\mu,\lambda)&=10^{-6}(642585,105090,859436,-21952),\\
 (\nu,d_0,d_1)&=10^{-6}(602152,17846,36201).
 \end{aligned}
\]
Let \(P\) remove the mean of the first three entries. For each required affine inequality \(\beta+l^TH>0\), check
\(\beta-r\|Pl\|_{D^{-1}}+\tau\min(0,\bar l)>0\), with \(\bar l\) the mean of the first three entries. Use the prescribed signs in the short rows. The 75 tests in \texttt{local\_exact.py} have minimum lower bound greater than .00633.

\subsection{Proof of the angular bound}\label{sec:G.4}

Use 30 rows up to jump reversal. They consist of seven short rows, six differences, one remaining even row with all three \(\alpha_i=1\), one ordinary long odd row, twelve special odd rows and three even rows with two of the three \(\alpha_i=1\) and the other zero. These last rows dominate every remaining even case because \(R_i>0\). For each row take the 64 choices of signs up to simultaneous reversal and put
\[
 V(H)=\sum_j\sigma_j g_j(d)s_j+\sum_i\epsilon_i R_i\alpha_i(d)e_i,
 \qquad U=(I+H)^{-1}V(H).
\]
For even \(d\) require \(|U|^2\le1\). For odd \(d\) require
\[
 |U+\xi|^2\le B_\star(\xi)=\sum_i(1/2+|\xi_i|)^2,\qquad
                   \xi_i\in\{-.20711,0,.20711\}.                    \tag{5}
\]
For fixed \(U\) the difference \(B_\star(\xi)-|U+\xi|^2\) is affine on each orthant in \(\xi\), so the test extends to the whole small cube. It contains the signed vectors with entries \(\pm(p_i-1/2)\) in the definition of \(h\) since \(p_i\le1/\sqrt2\). At those vectors \(B_\star(\xi)\le1\). Taking all support vectors proves (2). Abbreviate \(B_\star(\xi)\) to \(B_\star\) for an odd jump. Use \(\xi=0,B_\star=1\) in the even case.

Set \(a'=V(0)\), \(L(H)=V(H)-a'-Ha'\), \(H_0=PH\), \(o=L(I/3)\), \(\ell=L(H_0)\). \(V\) is affine. We identify triangular matrices with their six entries. In six-dimensional coordinates with unit vectors \(b_i\) set \(L_i=L(Pb_i)\), \(n^2=\sum |L_i|^2/D_{ii}\). Write \(U=a'+z\), \(e=z-\ell\). Since \(\|H\|_{\rm op}\le r\),
\[
 \begin{aligned}
 (I+H)z&=\ell+\theta o,& |z|&\le \rho=(rn+\tau|o|)/(1-r),\\
 e&=\theta o-H\ell-He,& |e|&\le E=(\tau|o|+r^2 n)/(1-r).
 \end{aligned}
\]
For \(y=a'+\xi\), \(c_i=y\cdot L_i\) and \(M_0=B_\star-|y|^2\), first use the exact constant test if \(\rho=0\). For positive \(\rho\), we test whether either of the next two strict inequalities holds.
\[
       (|y|+\rho)^2<B_\star,\qquad
       2r\|c\|_{D^{-1}}+2|y|E+\rho^2<M_0 .
\]
For the remaining terms retain \(2y\cdot\ell+|\ell|^2-2y^TH_0\ell\). In the expansion of \(|y+z|^2-|y|^2\) the omitted terms are bounded above by
\[
 T=2\tau\max(0,y\cdot o)+2\tau |y|rn/3+2r(n+|y|)E+E^2 ,
\]
using \(2y\cdot e=2\theta y\cdot o-2y^TH_0\ell-2\theta y\cdot\ell/3-2y^THe\).
Let \(M\) be the symmetric matrix of the quadratic form \(2y^TH_0\ell-|\ell|^2\) in \(H\). For a positive rational \(\gamma\) test
\[
 \begin{pmatrix} M+\gamma D&c\\ c^T&M_0-T-\gamma r^2\end{pmatrix}>0
                                                                    \tag{6}
\]
in the sense of positive definiteness. Evaluating on \((-H,1)\) and using (4) gives (5) strictly. The checker tries positive multiples of \(1/20\) and verifies the leading minors by fraction-free elimination. In detail, the linear form is evaluated on the six projected basis vectors for its coefficients. Write \(Z_i=(Pb_i)^T y\), with \(Pb_i\) interpreted as a matrix. Then \(M_{ij}=Z_i\cdot L_j+Z_j\cdot L_i-L_i\cdot L_j\). After a common positive denominator is cleared, each pivot is a leading principal minor by the Schur complement determinant formula. The integer divisions by the preceding minor are checked to be exact. All square roots used as upper bounds are rounded up at resolution \(10^{-10}\). The enumeration gives 120 constant tests, 29,876 triangle tests, 132 linear tests and 80 quadratic tests. A zero slack is allowed only on short rows.

\section{Two frames and the scalar normal moment}\label{sec:H}

\subsection{The local estimate}\label{sec:H.1}

Continue with the notation of Part~\hyperref[sec:G]{G}. In this part \(K=K(E)\) and \(A\) need not initially be triangular.

\noindent\textbf{Local estimate.} Put \(\delta=\operatorname{tr}(A^TA)-3\). For every such \(E\),
\[
                0\le\delta\le .0027
          \quad\Longrightarrow\quad bK\ge C+\delta/150.        \tag{1}
\]
In particular this is quadratic in small volume-preserving strains. If the singular values are \(s_i\), then \(\delta=\sum(s_i-1)^2+2\sum(s_i-1)\ge\sum(s_i-1)^2\) by AM--GM. The lower bound in terms of the squared deviations is the squared Frobenius distance to the orthogonal group, by polar decomposition. Equality at cost \(\kappa\) in (1) requires orthogonal \(A\) and the transformed reference cell up to translation and null sets.

\subsection{Two versions of the same estimate}\label{sec:H.2}

Use Part~\hyperref[sec:G]{G} and the gain of \hyperref[sec:E.1]{E.1}. Write \(dm\) for interface area counted once per unit volume, \(N\) for a physical unit normal, and \(d\in\Lambda\setminus\{0\}\) for a label jump. All costs below ignore reversal. The two frames are obtained by orthogonalizing the three columns of A in orders \(i,j,k\) and \(j,i,k\) with positive diagonal. In each frame label its unit vectors by their original column indices. Write \(q_l\) for the unit vectors in the first frame, \(q'_l\) for the second, and \(w_l\) for the positive QR lengths in either one. For the frame at hand put \(S=\sum_l1/w_l\) and
\[
 h_q(N)=\max_{p_l\ge1/2,\ |p|\le1}\sum_l(p_l-1/2)|q_l\cdot N|,
 \qquad G_q=\min(.0123,(S-3)/10).
\]
The length range here always has \((\max w_l)^{-1/2}\ge .90\) by \hyperref[sec:G.3]{G.3} since \(1.031\cdot.90^2<1\).

In each frame separately there is a path cost \(F_q(d,N)\) with
\[
 \begin{aligned}
 F_q+1_{\{d\ {\rm odd}\}}h_q&\le1,\\
 b\int F_q\,dm&\ge S/2,\\
 b\int_{d\ {\rm odd}} h_q\,dm&\ge C+G_q-S/2 .
 \end{aligned}\tag{2}
\]
An odd jump has all coordinates odd. These statements are the segment test, the angular estimate and the skew-torus complement estimate of Part~\hyperref[sec:G]{G}. Permuting the columns simply permutes the indices on \(\Lambda\). We also have for each original index \(l\), with \(\alpha_l(d)=\operatorname{dist}(d_l,4\mathbb Z)/2\),
\[
                 b\int \alpha_l(d)|Ae_l\cdot N|\,dm\ge1/2 .    \tag{3}
\]
Indeed \(\alpha_l\) is subadditive and has value one at the displacement index \(2e_l\).

We need more information on even jumps. Set \(\eta=11/40000\). For \(d=\pm2e_l\),
\[
       F_q(d,N)\le\max(|q_l\cdot N|,1-\eta).
\]
For every other even jump \(F_q\le1-\eta\). These are the only strengthened inputs, verified below. They hold for both frames. In particular the argument does not require that the same signed support vector maximize both path costs.

\subsection{Trading axial slack for area}\label{sec:H.3}

Set \(u_l=Ae_l/|Ae_l|\), \(t=|u_i\cdot u_j|\). Then \(q_i=u_i\), \(q'_j=u_j\), and
\[
 q_i\cdot q_i'=q_j\cdot q_j'=\sqrt{1-t^2}.
\]
Hence for \(l=i,j\),
\[
 \frac{|q_l\cdot N|+|q'_l\cdot N|}{2}
       \le \sqrt{(1+\sqrt{1-t^2})/2}\le 1-t^2/8 .
\]
The first bound maximizes over two signs. The second follows by applying the tangent bound for the square root twice.

Use bars for averages over the two frames. Suppose \(0\le r\le\min(t^2/8,\eta/2)\). On the two selected short axes, \(\bar F\le1-r\), since either both axial terms dominate or at least one term is at most \(1-\eta\). On a longer even jump there is room for \(2r\). On the third short axis \(\alpha_i=\alpha_j=0\). Thus on all even jumps
\[
                \bar F+r\sum_{l=i,j}\alpha_l |u_l\cdot N|\le1. \tag{4}
\]

On odd jumps the added cost equals \(r(|u_i\cdot N|+|u_j\cdot N|)/2\). In the first frame take
\[
 p_i=1/2+(1+t)/(2L),\quad p_j=1/2+1/(2L),\quad p_k=1/2.
\]
These entries have squared sum at most one provided
\[
                    L^2\ge 2L(2+t)+(1+t)^2+1,\quad L>0 .
\]
The first unit column equals \(q_i\) and the second has coefficients of magnitudes \(t\) and \(\sqrt{1-t^2}\) on \(q_i,q_j\). Therefore
\[
     (|u_i\cdot N|+|u_j\cdot N|)/2\le L h_q(N).
\]
Interchanging \(i\) and \(j\) proves the same bound in the other frame and hence for the average.
Take \(Lr\le1\). Combining the odd bound with (4) shows that the sum
\[
         \bar F+r\sum_{l=i,j}\alpha_l|u_l\cdot N|
                  +(1-Lr)1_{\{d\ {\rm odd}\}}\bar h
\]
never exceeds one. Integrate using (2) and (3). Since \(G_q\le(S-3)/10\) and \(S\ge3\), we have \(C+G_q-S/2\le C-3/2\). This gives
\[
 bK\ge C+\bar G+
        r\left(\frac{1}{2|Ae_i|}+\frac{1}{2|Ae_j|}
                                     -.171373 L\right).          \tag{5}
\]
The estimate uses only the two separate integral lower bounds for the retained terms. It needs no upper bound on the actual integral of \(h\).

\subsection{The uniform margin on even jumps}\label{sec:H.4}

Use the 30 rows of Part~\hyperref[sec:G]{G}. For the four sign triples \(s_j\) of product \(+1\), the first four signs of the signed support sum are \(\sigma_j\), and the axial signs are \(\epsilon_l\). On an axial jump with index \(2e_l\), take \(\sigma_j=\epsilon_l(s_j)_l\). The identity in \hyperref[sec:G.1]{G.1} gives the signed sum \(V=\epsilon_l B e_l\) before multiplication, and hence \(AV=\epsilon_l e_l\) in frame coordinates. Signs on the two unused axes have zero coefficients. The identity holds at all six affine basis directions and at the origin before multiplication by the triangular matrix.

For every remaining sign choice on the 13 even rows, \texttt{margins.py} multiplies the support data by \(1/(1-\eta)\) and repeats the norm tests of \texttt{local\_exact.py}. These bounds apply for every \(\delta\le .0027\) in any column order. There are 12 leading identities up to simultaneous reversal, 728 triangle tests, 40 linear bounds and 52 positive-definite matrix tests. The three rows having two nonzero axial weights dominate the remaining even cases by positivity of the axial coefficients. These checks yield the stated even margins.

\subsection{Converting the estimate to a trace bound}\label{sec:H.5}

Take a pair maximizing \(t\) over the three pairs. Each column length, and every positive triangular diagonal in either order, lies in \((.969,1.031)\) as in Part~\hyperref[sec:G]{G}. The squared norm \(D_q\) of the strictly upper triangular entries is at most \(\delta\) by AM--GM. Its first off-diagonal entry has absolute value \(t|Ae_j|\), so \(t^2\le .0027/.969^2<.054^2\). Use \(L=4.58,\ r=\min(t^2/8,\eta/2)\), which obey all restrictions. The parenthesis in (5) exceeds .184. If \(r=\eta/2\), its contribution alone exceeds \(.0027/150\), proving (1).

In a frame starting with the selected columns the last column projects onto their span with squared projection length at most \(1.031^2\,2t^2/(1-t)\). Indeed the Gram matrix of the two unit columns has least eigenvalue \(1-t\), and each dot product of the last unit column with them is at most \(t\) in modulus. Thus \(D_q\le 1.031^2(1+2/(1-.054))t^2\le3.34t^2\) in both orders. For \(f(w)=w^2-1-2\log w,\ g(w)=1/w-1+\log w\), the derivative ratio \(2w(w+1)\) is below 4.2 on the length interval. Integration from one in either direction gives
\[
       \delta=D_q+\sum f(w_l)\le 3.34t^2+4.2(S-3).
\]
Here \(S-3<.123\), so \(G_q=(S-3)/10\). Average the last bound and apply (5). Since \(.184/8>3.34/150\), this proves (1). Orthogonality at \(\delta=0\) follows by equality in AM--GM, and \hyperref[sec:F.4]{F.4} gives the equality assertion.

\subsection{Extension using the moment identity}\label{sec:H.6}

For any admissible pair satisfying \(\int NN^T\,dm=(K/3)I\) we have
\[
            0\le\delta\le.0035
       \quad\Longrightarrow\quad bK\ge C+\delta/30000.           \tag{7}
\]
This step uses the scalar moment. Let \(P=(A^TA)^{1/2}\) and \(\delta_s=\operatorname{tr}(P^{2s})-3\). Write \(x_l\) for the logarithms of the eigenvalues of \(P^2\). Their sum is zero. The function \(f(x)=e^x-1-x\) is nonnegative and increases away from zero on either side. At both \(\pm .10\) its value exceeds .0035 by the Taylor lower polynomial through degree three. Therefore \(|x_l|<.10\) since \(\sum f(x_l)=\delta\).

For \(0\le s\le1\), use \(f(x)=x^2\int_0^1(1-v)e^{vx}\,dv\) and \(1-h\le e^{-h}\le e^h\le(1-h)^{-1}\) for \(0\le h<1\). Comparison of the integrands gives
\[
 s^2(1-(1-s)/10)\delta\le\delta_s\le
                 \frac{s^2}{1-(1-s)/10}\delta.
\]
With \(s=.8725\), the upper bound gives \(\delta_s\le.0027\). Apply (1) to \(P^s A^{-1}E\), which tiles by \(P^s L_0\). The area transformation and the scalar moment imply
\[
     C+\delta_s/150 \le bK(P^s A^{-1}E)
                    \le bK(E)\sqrt{1+\delta_{1-s}/3}.
\]
Indeed the area integrand involves \(P^{-s}A^TN\), and the second bound is Cauchy--Schwarz, since
\[
 \int |P^{-s}A^TN|^2\,dm=\tfrac K3\operatorname{tr}(P^{-2s}A^TA)=K(1+\delta_{1-s}/3).
\] By the rational comparisons in \texttt{constants.py},
\[
   \delta_s/150-C\delta_{1-s}/6\ge\delta/22000 .
\]
Use \(\sqrt{1+y}\le1+y/2\) and \(\delta_{1-s}\le\delta\) from the bounds above at this \(s\). Subtract \(C\sqrt{1+\delta_{1-s}/3}\) and divide by \(\sqrt{1+\delta_{1-s}/3}\le30/22\), proving (7). This extension will be used only on the optimized orbit.

\section{Lattices outside the near-cubic range}\label{sec:I}

\noindent\textbf{Claim.} If the admissible pair satisfies (M) and \(K\le\kappa\), every presentation from an obtuse superbase as defined below satisfies \(Q<3.0035\). This conclusion concerns pairs with scalar normal moment. It makes no comparison of the infima on individual unoptimized lattices.

\subsection{Six nonnegative coordinates}\label{sec:I.1}

A superbase is a list \(b_1,b_2,b_3,b_4\) summing to zero in which every triple is a lattice basis. Start with any basis and the negative sum. Whenever \(b_i\cdot b_j>0\), negate \(b_i\), keep \(b_j\), and add the old \(b_i\) to each other vector. The sum remains zero and one triple is still a basis by elementary column additions and a sign. Therefore all triples are bases. The sum of the squared lengths drops by \(2b_i\cdot b_j\). A bounded ball contains only finitely many lattice points, so the process terminates with an obtuse superbase, meaning all these scalar products are nonpositive.

Let \(J\) have every entry one and put \(M=(b_1,b_2,b_3),\ M_0=b(J-2I),\ A=MM_0^{-1}\). The columns of \(J-2I\) belong to \(\Lambda\) and its determinant is four, the index of \(\Lambda\). Hence \(L=AL_0,\ |\det A|=1\) and \(M_0^{-1}=(J-I)/a\). Put \(e_4=0\), with \(e_1,e_2,e_3\) the unit vectors. Use edge order \(12,13,14,23,24,34\). Write
\[
 \begin{aligned}
 p_{ij}&=-K^2b_i\cdot b_j,\quad u_{ij}=e_i-e_j,\quad v_{ij}=(J-I)u_{ij},\\
 G(p)&=\sum_{i<j}p_{ij}u_{ij}u_{ij}^T=K^2 M^TM,\qquad
 \det G(p)=K^6 .
 \end{aligned}
\]
The diagonal identity uses \(\sum b_i=0\). Since \(|v_{ij}|^2=2\), we have
\[
   K^2 A^TA=a^{-2}\sum_{i<j}p_{ij}v_{ij}v_{ij}^T,\qquad
           Q=\frac{2\sum_{i<j}p_{ij}}{a^2K^2}.                 \tag{9}
\]
The six conorms \(p_{ij}\) are nonnegative. All universal inequalities below may also be used after every permutation of the four superbase indices. This does not change \(Q\) by (9).

\subsection{Three types of parity estimates}\label{sec:I.2}

In the \(M\) basis write the actual jump as \(d\in\mathbb Z^3\). For \(x,u\in\{0,1\}^3\) with \(u\cdot x\) odd, almost every segment of displacement \(Mx\) has at least one jump with \(u\cdot d\) odd. The integrated crossing count is \(\int 1_{\{u\cdot d\ {\rm odd}\}}|Mx\cdot N|\,dm\) by \hyperref[sec:F.1]{F.1} in this basis. We use three families of inequalities.

\begin{itemize}
\item A nonzero binary \(x\) gives \(x^TG(p)x\ge3\) by (M) and Cauchy--Schwarz, since for any binary character pairing oddly with \(x\), \(1\le\int |Mx\cdot N|\,dm\le K|Mx|/\sqrt3\). These are the L records.
\item Let \(x_1,x_2,x_3\) be independent modulo two and use their dual characters. Sum over the nonempty subsets of these characters, giving weight .487, .175, .090 according to subset size to each direction in the subset. More explicitly, for each nonempty subset use the sum modulo two of its dual characters as \(u\) and use all the corresponding \(x_j\) as displacements. Each direction has total weight .927. At a jump of Hamming weight one, two or three in this basis the coefficients of \(|Mx_j\cdot N|\) are permutations of \((.927,.265,.265)\), \((.662,.662,.350)\) and \((.577,.577,.577)\), respectively. These follow by summing the subsets of odd intersection with the jump support. Each triple has squared norm below one. At weight zero the coefficients vanish. Two applications of Cauchy--Schwarz and (M) give \(2.781\le\int(\sum_j|Mx_j\cdot N|^2)^{1/2}\,dm\) and hence \(\sum_j x_j^TG(p)x_j\ge3(2.781)^2\). These are the T records.
\item For P records take 28 nonnegative integers \(w_{u,x}\) for the ordered odd pairings in lexicographic order, with \(u\) first, and a symmetric integer matrix \(H\). For each binary jump \(d\) and sign choice define \(z=\sum_x\sigma_x x\sum_{u\cdot d\ {\rm odd}} w_{u,x}\), with missing weights zero. Check \(10^8H-zz^T\) positive definite by its leading minors. There are seven nonzero jumps and 64 signs up to simultaneous reversal. For zero use \(H>0\). The weighted integrand is a maximum of \(N^TMz\), bounded by \(\sqrt{10^8 N^TMHM^TN}\). The segment lower bounds and (M) imply
\end{itemize}
\[
               10^8\operatorname{tr}(G(p)H)\ge3(\sum w_{u,x})^2 .
\]

\subsection{Angular estimates}\label{sec:I.3}

Here labels are again in \(\Lambda\) with displacement \(bAd\). Write \(X=A^TN\). For each of the seven directions
\[
        s=(1,\pm1,\pm1),\quad 2e_1,\quad 2e_2,\quad 2e_3
\]
take an even nonnegative subadditive function \(g_s\) on \(\Lambda/4\Lambda\) vanishing at zero. The segment argument gives \(b\int g_s(d)|s\cdot X|\,dm\ge g_s(s)\).

For an automorphism \(D\) of \(\Lambda\), let \(\chi_D(d)\) be the common parity of \(D^{-1}d\), as a zero or one. Let \(Y\) be upper triangular with positive diagonal lengths of product one. Denote their reciprocal sum by \(S\) and their box gain by \(G\) as in \hyperref[sec:E.1]{E.1}, equations (7)--(8). Here \(G\) is a scalar, distinct from the Gram matrix in (9). For the same support function \(h\) as in Part~\hyperref[sec:H]{H}, we have
\[
 b\int\chi_D(d)h(Y^{-T}D^TX)\,dm
                   \ge 1.671372+G-S/2 .                          \tag{10}
\]

This is F (T) with \(C\) replaced by the strict lower bound from \hyperref[sec:C.1]{C.1}. In particular \(D\) is allowed to vary between tests.

Add the path terms and nonnegative multiples of the binary terms to obtain \(b\int F_d(X)\,dm\ge W>0\), where the lower bounds may be rounded down. Given an invertible reference matrix \(H\), a positive definite symmetric matrix \(U\) and \(\epsilon\ge0\), check for all \(d\) and all vectors \(n\)
\[
          F_d(H^T n)\le(1+\epsilon)\sqrt{n^T U n}.
\]
Put \(R=H^{-1}UH^{-T}\) and \(T=W/(1+\epsilon)\). Substitution of \(n=H^{-T}A^TN\), Cauchy--Schwarz and (M) give
\[
        T^2\le b^2 K^2\operatorname{tr}(ARA^T)/3 .
\]
Equation (9) yields the required inequality
\[
             \sum_{i<j}p_{ij}v_{ij}^TRv_{ij}\ge12T^2.            \tag{11}
\]
The factor twelve is \(3a^2/b^2\). These are the A records. The same argument applies to every reference. There is no relation assumed between the unknown lattice and the matrix at which a record was fitted.

\subsection{The outer contradiction}\label{sec:I.4}

Let \(\mathcal U=2.6531380103,\ a_-=1.259921049894873\), so \(a_-^3<2\). Suppose \(Q\ge3.0035\). Normalize \(p'=(\mathcal U/K)^2 p\). All lower inequalities in \hyperref[sec:I.2]{I.2} and \hyperref[sec:I.3]{I.3} remain valid since their coefficients are nonnegative. For each such row \(r\cdot p\ge d>0\) use the weaker integer inequality \(\sum_i\lceil10^{12}r_i/d\rceil p'_i\ge10^{12}\). In addition (9) gives
\[
             10^{10}\sum p'_{ij}\ge
       \left\lfloor 10^{10}\cdot 3.0035\,a_-^2\mathcal U^2/2\right\rfloor .
\]
We must have \(\det G(p')=\mathcal U^6\).

In the three pairs of opposite edges write the maxima in decreasing order \(h_1\ge h_2\ge h_3\) and the corresponding smaller entries as \(l_i\). By relabeling, the first two maxima are at \(12,13\) since these two edges must meet. The remaining maximum is at \(14\) or \(23\), giving chambers 0 and 1. Ties permit either consistent choice. In each chamber impose the eight inequalities \(h_1\ge h_2\ge h_3,\ 0\le l_i\le h_i\), the displayed plane, and the selected lower inequalities.

The verification in Part~\hyperref[sec:J]{J} proves at every vertex of both resulting polyhedra
\[
                      \det G(p')>(2.65313809)^6>\mathcal U^6 .    \tag{12}
\]
For completeness \(D(P)=\det(P)^{1/3}\) on positive semidefinite three by three matrices is concave and monotone, by the identity
\[
 D(P)=\inf_{T>0,\ \det T=1}\operatorname{tr}(TP)/3
\]
over symmetric \(T\). AM--GM on \(T^{1/2}PT^{1/2}\) gives one inequality, taking \(T=D(P)P^{-1}\) gives equality for positive definite \(P\), and approximation by \(P+\varepsilon I\) handles the singular case. Each recession direction has nonnegative coordinates, so adds a positive semidefinite matrix. From a nonvertex move along a nonzero direction annihilating all active rows. If both signs terminate, the point is a convex combination of two points with strictly greater active rank. Otherwise there is one finite endpoint of greater rank and a recession direction. A full line is impossible by nonnegativity. Induction to rank six proves (12) throughout the two polyhedra. This contradicts the imposed determinant and proves the outer claim.

\section{Exact arithmetic and completeness of the finite checks}\label{sec:J}

The replay uses rational arithmetic and integer square roots throughout the tests. Decimal displays of roots have no role in acceptance. The input files specify candidate inequalities, permutations and incidences. The computations below check their validity, including the completeness of the vertex enumeration. A solver and the method used to select the inequalities are unnecessary.

\subsection{Reconstructing the angular inequalities}\label{sec:J.1}

The rows in \texttt{witness.jsonl} contain 2 L, 2 T, 60 P and 823 A tests. \texttt{independent.py} checks the parity tests of \hyperref[sec:I.2]{I.2}, including the positive minors. For the A tests use the following conventions.

\begin{itemize}
\item Write \(D_0=10^8\). In the order of the four odd sign triples \(+++,\ ++-,\ +-+,\ +--\), then the doubled axes in increasing order, each row of \(g\) represents \(D_0 g_s\). Reduce a common-parity triple modulo \(4\Lambda\) by placing the first coordinate in \([0,4)\) through subtraction of the same multiple of four on all coordinates and then reducing modulo eight. This is unique since the difference between equivalent representatives is four times a common-parity vector. Equal first coordinates force all components of that vector even. Use the lexicographically smaller representative between a class and its negative. Of the 36 resulting orbits, zero has a zero row and is omitted. Check all additions using the 64 unreversed representatives. This proves the path conditions on the entire lattice by summation.
\item In a record with field M take \(H=I,\ U=\mathrm M/D_0,\ \epsilon=0\). Otherwise H is triangular with entries \(11,12,13,22,23\) from A in millionths. Its last diagonal entry completes determinant one. Use \(U=\mathrm U/D_0\) or the identity when absent and \(\epsilon=\mathrm{pad}/D_0\). Positive definiteness uses the leading minors.
\item Each binary term ends with its nonnegative multiplier in units of \(1/D_0\). A four-entry term \((j,l,k,w)\) uses automorphism \(j\) and a diagonal \(Y\) with entries \(y=k/1000\) except \(y^{-2}\) at index \(l\), starting at zero. A seven-entry term gives a permutation of the columns of the identity as its first field (a list of three indices), the five triangular entries of \(Y\) in ten-millionths, and \(w\). An eight-entry term prepends the automorphism \(j\), whose columns are then permuted in the same manner. The last diagonal entry again completes determinant one. Permutations are zero-based. The 35 supplied nonzero-orbit rows of \(g\) are in increasing lexicographic order of the representatives.
\end{itemize}

Automorphism zero is the identity. For \(1\le j\le6\) cyclically shift the three entries of an input vector by \(\lfloor(j-1)/2\rfloor\) places to the left, reversing the sign of the new second entry for even \(j\). For the resulting entries \(x\),\(y\),\(z\) the transpose map is
\[
                  (x,y,z)\longmapsto
             ((x-y+z)/2,(x-y-z)/2,x+y).
\]
The primal map has absolute determinant one and sends \((1,1,1)\) and the doubled axes into \(\Lambda\), verified directly. Thus it preserves the lattice bijectively. Applied to a jump the same signed reordering gives the parity \((x+y)/2\bmod 2\), since this is the third coordinate in the inverse image before permuting columns. All coordinates there have common parity.

For the lower side of (10), use only the estimate in \hyperref[sec:E.1]{E.1}. The program uses the exact reciprocal sum \(S\), \(v=\max Y_{ii}\), and the cap .0123. If \(v(.875)^2>1\), use the cap. Otherwise let \(k\) be the first eligible coefficient in the order \((.91,.299),(.90,.301),(.875,.310)\) with \(v y_0^2\le1\). Bound \(\sqrt v\) between \(x\) and \(x+10^{-25}=z\) by integer square root. Use the smaller of the cap and
\[
      (S-3)/10+.457(2x+1/v-3)
            -(2k-.114)(v-1/z)^2/6 .
\]
This is a lower estimate by the signs, since \(v\ge1\). The coefficient .457 is \(3(1+.114)/6-.10\). No other box correction is required. Add these binary terms and \(g_s(s)\) with the prescribed weights. The resulting \(W\) is checked positive.

\subsection{Verifying all normal directions}\label{sec:J.2}

For fixed \(d\) the integrand \(F_d(H^T n)\) is even, positively homogeneous and subadditive in \(n\). Each binary contribution uses \(Y^{-T}D^T H^T n\). Clear rational denominators exactly. For a vector with nonnegative absolute entries \(a_i\), an upper bound for \(h\) at any \(\tau>0\) is
\[
  \frac{\tau}{2}+
  \sum_i\sup_{p\ge1/2}\left((p-1/2)a_i-\tau p^2/2\right).
\]
Add \(\tau(1-|p|^2)/2\) before maximizing without the ball constraint. Each scalar maximum is attained at \(\max(1/2,a_i/\tau)\). With common denominator \(D_{\rm den}\) and \(R_0=10^{10}\), take \(a_i\) to be absolute numerators multiplied by \(R_0\). For descending values \(a,b,c\) take \(\tau\) just above the square root of the largest of \(a^2+b^2+c^2,\ 4(a^2+b^2)/3,\ 2a^2\). Any positive value would give a valid bound. Twice the displayed expression divided by \(D_{\rm den}\) and rounded upward gives an upper bound in units of \(1/(2R_0)\). The seven absolute projections are also rounded upward. Their weighted sum with the binary terms, maximized over the 36 orbits, produces an integer upper bound \(P\) in units of \(1/(2R_0D_0)\).

Cover the half-octahedron \(n_1\ge0,\ \sum|n_i|=2^{18}\) by four triangles. For each triangle with vertices \(x_i\), check every pair including equal indices by the following strict inequality.
\[
             P_iP_j<(2R_0(D_0+\mathrm{pad}))^2 x_i^T U x_j .
\]
Pad is zero when absent. If a mixed test fails split at all three edge midpoints and repeat. Rejection is mandatory for a failed self-pair or an inexact midpoint. Subadditivity bounds the scaled price on any convex combination by \(\sum\lambda_iP_i\). Squaring and applying all the pair tests with weights \(\lambda_i\lambda_j\) gives the desired angular inequality. Homogeneity and evenness give the full space. Across the 823 tests there were 3,354 binary terms, 2,783,071 accepted triangles and 1,673,677 vertex evaluations.

\subsection{Reconstructing the polyhedra and their vertices}\label{sec:J.3}

\texttt{poly.py} uses the two lists in \texttt{orders.json} of record numbers and permutations of four indices. In each of the compressed files \texttt{active0.txt.gz} and \texttt{active1.txt.gz} the first line selects a subset of these constraints with the trace plane prepended as index zero. Omitting valid rows only enlarges the relaxation. All remaining lines give proposed full sets of active row numbers, with the eight chamber inequalities first. Numbering starts at zero, both for record selection and for rows. The chamber rows are \(h_1-h_2,\ h_2-h_3\), the three \(h_i-l_i\), then the three \(l_i\), all constrained to be nonnegative. The selected rows follow in increasing index order.

\texttt{vertices.py} treats this entire data set as untrusted. For each active set it finds six independent homogeneous equations on the seven coordinates \((x_1,\ldots,x_6,s)\), solving by integer row elimination. It checks the one-dimensional kernel at a vector with \(s>0\), \(x_i\ge0\). This represents the finite point \(x/s\). The coefficient rows on the first six coordinates have rank six since the homogeneous kernel is transverse to \(s=0\). Test every inequality and require exact equality of the recomputed active set to the proposed one. Reject duplicate active sets.

The eight order tests use exact integer products. For all other rows first replace \(x_j/s\) by its lower rounding to a multiple of \(10^{-14}\). The coefficients are nonnegative on the six coordinates, so a strictly positive evaluation is a rigorous certificate of strict positivity at the unrounded point. Every other row is recomputed exactly, including all equalities.

\texttt{portable.py} implements the filter with Python integers. For a non-order row \(r\), the rounded test is \(s_r=\sum_{j=1}^6r_j\lfloor10^{14}x_j/s\rfloor+10^{14}r_7\). Use a separate base-\(2^{120}\) digit for each row, with offset \(2^{119}-1+10^{14}r_7\) in that digit. Add the six packed columns multiplied by the six rounded coordinates. The program checks \(0\le r_j\le10^{14}\) for \(j\le6,\ -10^{14}\le r_7<0\), and \(0\le\lfloor 10^{14}x_j/s\rfloor<2^{63}\). Since \(10^{28}<2^{119}\) and \(6\cdot10^{14}\cdot2^{63}<2^{119}\), these bounds place every final digit between zero and \(2^{120}-1\), with no carries between rows. The high bit is one exactly for \(s_r>0\). All other rows are checked with the original unrounded vector as above.

\subsection{Why the verified lists are exhaustive}\label{sec:J.4}

Call the polyhedron \(P=\{x:Bx\ge d\}\) in six variables. The recession cone lies in the nonnegative orthant by the order constraints. A vertex has six independent active linear rows and conversely. Indeed a direction annihilating the active rows allows small perturbations in both signs, and independent equalities force both endpoints in any splitting to coincide. There are only finitely many vertices because there are finitely many subsets of six rows.

At each listed vertex examine every five-element subset of its active set.

\begin{enumerate}
\item If the same five rows occur at another listed vertex, then either their rank is below five or their common affine line contains both vertices. A line in this case meets \(P\) in exactly the segment between the vertices, since neither vertex can be an interior point of that interval.
\item For a subset occurring just once, compute a null vector of its five linear parts. Skip rank below five. In rank five if the other active rows have both positive and negative evaluations on the vector there is no feasible sign. Otherwise a sign is feasible locally, unique by rank six. The verifier requires this sign to be a recession direction by checking all rows.
\end{enumerate}

These checks suffice without any assumption of simplicity. To see this, choose a strictly positive linear functional \(c\) giving distinct values on all vertices. At any vertex \(v\) other than the least vertex there is a direction of strict decrease satisfying \(B_i z\ge0\) for all active rows, by taking a difference to the least vertex. On this tangent cone \(l(z)=\sum_{i\ {\rm active}}B_i z\) is strictly positive away from zero by full rank. Its slice \(l=1\) is compact by a positive minimum on the unit sphere of the cone. Minimize \(c\) on this slice. A minimizing direction can be taken with five independent vanishing active rows. Indeed, if their rank is less than five, move in a nonzero common kernel direction also annihilating \(l\). Both signs are locally allowed, so \(c\) is constant there by minimality. Move to an endpoint to increase the rank and repeat. The rank cannot exceed five.

The decreasing direction so obtained reaches a different finite vertex along its line. It must terminate since \(c\) is positive on nonzero recession directions, and a newly tight row independent of the five gives rank six. Thus every vertex connects by such segments to the unique least one. The list is nonempty and the two tests above show that it contains every neighbor reached along such a segment in either direction. By connectivity it contains every vertex.

\subsection{The comparisons}\label{sec:J.5}

At every verified vertex compute \(\det G(x)/s^3\) directly and also using the 16 nonzero terms of Cauchy--Binet. Each triple of vectors \(u_{ij}\) with nonzero determinant is checked to have determinant of modulus one. Compare fractions by integer products. The smallest value in each chamber strictly exceeds \((2.65313809)^6\). The right column is rounded for display.

\begin{center}\small\begin{tabular}{@{}rrrrr@{}}\toprule
Chamber & Rows & Vertices & Shared five-row sets & Least sixth root \\
\midrule
0 & 2,027 & 106,563 & 440,851 & 2.653138096856 \\
1 & 1,699 & 78,339 & 340,707 & 2.653138712816 \\
\bottomrule\end{tabular}\end{center}

Among five-row sets occurring once, chamber 0 has 131,414 blocked, 172 dependent and 52 unbounded. Chamber 1 has 126,810 blocked, 171 dependent and 32 unbounded. This proves the finite assertion (12) of \hyperref[sec:I.4]{I.4}. These lower bounds apply to the rescaled polyhedra with the outer trace plane. They do not predict a cost above \(\kappa\) for the original unrestricted problem.

\section{The global minimum and all equality cases}\label{sec:K}

\subsection{Proof of Theorem 1}\label{sec:K.1}

Let \((L,E)\) be any admissible pair with \(K(E)\le\kappa\), and take a minimum on its determinant-one affine orbit as in \hyperref[sec:A.3]{A.3}. For the moment write \(K,L,E\) for the cost, lattice and cell of this image. It satisfies (M). Use \hyperref[sec:I.1]{I.1} to present \(L=AL_0\) by an obtuse superbase. Parts I and J give
\[
                3\le Q=\operatorname{tr}(A^TA)<3.0035 .
\]
Use H (7) for this presentation. It gives
\[
         C=b\kappa\ \ge\ bK\ \ge\ C+(Q-3)/30000 .
\]
Thus \(Q=3\) and \(K=\kappa\). Since the product of the squared singular values of \(A\) is one, equality in the arithmetic-geometric mean inequality makes \(A\) orthogonal. In this frame the fixed-lattice result \hyperref[sec:F.4]{F.4} identifies the tile up to translation and null sets.

Every original pair of cost at most \(\kappa\) therefore has cost exactly \(\kappa\), since minimizing on its orbit cannot increase area. In particular the original pair itself is an orbit minimizer. Applying the preceding argument directly to it identifies its own lattice and cell. This last step avoids inferring that an arbitrary volume-preserving preimage of an optimal cell is rigid. Conversely orthogonal images of the lattice and cell, translations of the cell and changes on null sets preserve the conditions and cost, for admissible representatives. This gives both directions of the rigidity statement in \hyperref[sec:A.1]{A.1}.

In summary, with \(L_0=b\Lambda\), \(b=2^{-2/3}\) and \(E_*\) given by the unique mixed-problem solution in \hyperref[sec:A.1]{A.1},
\[
 \boxed{\begin{gathered}
 \displaystyle\min_{L,E}\frac12\,|D1_E|(\mathbb R^3)
     =\frac{3\,2^{2/3}}4\left(1+\int_T(f(\nabla H)-H_x/2)\right),\\[2pt]
 \displaystyle (L,E)_{\min}=(O L_0,OE_*+z)\quad
                    (O\in O(3),\ z\in\mathbb R^3)
 \end{gathered}}
\]
Here \(O\) is any orthogonal transformation, \(z\) translates the cell, and equality of sets is in measure. In the integral \(T=\{(x,t):x>0,\ x+|t|<1\}\), \(f(p)=\sqrt{2+p_1^2+2p_2^2}\), and \(H\) has side trace \(1+x\) and satisfies the mixed equation of \hyperref[sec:A.1]{A.1}. In particular the integral, independently of its decimal enclosure, specifies the exact value. The minimum ranges over all bounded measurable finite-perimeter fundamental tiles of full-rank lattices of covolume one. The comparison does not require a convexity, contact-list or smoothness assumption on the input tile.

\subsection{Sources and verification of the finite inequalities}\label{sec:K.2}

The original problem is AIM 084~\cite{AIM}. The comparison concerns a single orbit of translates. Allowing several inequivalent cells would change the hypotheses of \hyperref[sec:F.1]{F.1} and \hyperref[sec:F.2]{F.2}.

\begin{itemize}
\item For BV notation and the reduced-boundary structure theorem see Maggi~\cite[Part II, p.~120 and Chapter 15]{Maggi}. For the trace theorem see W. Górny, \emph{Functions of bounded variation and their applications}~\cite{Gorny}, Theorem 1.28.
\item For the regularity and contact law used only at open walls see G. De Philippis and F. Maggi~\cite{DM}, Definitions 1.1--1.2, the condition following (1.3) and Theorem 1.5. The mixed edges here are treated separately in \hyperref[sec:B.4]{B.4} and \hyperref[sec:D.4]{D.4}.
\item For the linear conormal estimate in \hyperref[sec:D.3]{D.3} see H. Dong, S. Jeon and S. Vita~\cite{DJV}, Theorem 1.4, with Lebesgue measure. Only continuity of the gradient of the tangential derivative is required here.
\item Standard background used in the proof includes the area and coarea formulas, classical interior and flat-boundary elliptic estimates, the maximum principle and boundary point lemma, the Riemann mapping theorem with the Jordan-domain extension and Schwarz reflection. The special contact geometry, normal-map count, width identities and transitions between test inequalities are derived above.
\end{itemize}

The proof uses the exact data supplied with it. In the directory containing \texttt{main.tex} run \texttt{sh inputs/verify.sh} with ordinary Python 3.10 or newer. Part~\hyperref[sec:C]{C} uses the triangular grid. Parts E and F use rational scalar and short-jump checks. Parts G and H use uniform angular and scalar tests. Part~\hyperref[sec:J]{J} checks the two polyhedra. The programs verify the finite inequalities. Parts C, E--J give their derivation from the variational problem.

\subsubsection*{The verification files}

The subdirectory \texttt{inputs} contains the proof inputs and the deterministic checks. The triangular mesh in \texttt{triangle\_64.json} is used only to enclose the value after the continuum minimizer has been identified. The four local checks in \texttt{box.py}, \texttt{fixed.py}, \texttt{local\_exact.py} and \texttt{margins.py} certify inequalities over the specified classes. The remaining scalar comparisons of H are in \texttt{constants.py}.

For the outer region, \texttt{independent.py} rebuilds the inequalities from \texttt{witness.jsonl}. The chamber constraints and the two order lists are handled by \texttt{poly.py} and \texttt{orders.json}. The proposed incidences in \texttt{active0.txt.gz} and \texttt{active1.txt.gz} are checked by \texttt{vertices.py} with the filter in \texttt{portable.py}. All sign tests, ranks and comparisons with the threshold in I (12) use integers or rational numbers.

\section{Lattice reduction and opposite strains}\label{sec:L}

\subsection{Bounded costs and degeneration}\label{sec:L.1}

Here and below \(K=K(E)\) when used as a scalar. For a nonzero \(q\in L\),
\[
 2=|E\triangle(E+q)|\le |q|P(E)=2K|q|.
\]
The translation inequality follows by integrating the derivative on segments for smooth approximations and passing to the BV limit. Take an obtuse superbase \(v_1,\ldots,v_4\) of \(L\), as in \hyperref[sec:I.1]{I.1}. Thus \(\sum_i v_i=0\), any triple is a basis and \(p_{ij}=-v_i\cdot v_j\ge0\) for \(i\ne j\). Here we omit the factor \(K^2\) of \hyperref[sec:I.1]{I.1}. Every cut of the four vertices into two nonempty sets has
\[
 \sum_{i\in I,\,j\notin I}p_{ij}
      =\left|\sum_{i\in I} v_i\right|^2\ge K^{-2}.
\]
There are at most four edges across a cut, so the edges of weight at least \(1/(4K^2)\) connect all vertices. Put \(M=(v_1,v_2,v_3)\). For \(x\in\mathbb R^3\), put \(x_4=0\). Along a spanning tree of those edges each vertex has a path to 4 of length at most three. Cauchy--Schwarz along each of the three paths gives
\[
 |Mx|^2=\sum_{i<j}p_{ij}(x_i-x_j)^2\ge |x|^2/(36K^2).
\]
With \(J\) the all-ones matrix, \(M_0=b(J-2I)\) is a basis of \(L_0\) and \(\|M_0\|_{\rm op}=2b\). Consequently \(A=MM_0^{-1}\) has \(\|A^{-1}\|_{\rm op}\le 12bK\) and absolute determinant one. The logarithms of its singular values sum to zero and are at least \(-m\), where \(m=\log(12bK)\ge0\). Their squared sum is at most \(6m^2\), by maximizing the convex sum of squares on the triangle with vertices the permutations of \((2m,-m,-m)\). Recall the polar decomposition \(A=R e^S\) and \(s=\|S\|_F\). The fraction of displaced volume in \hyperref[eq:S1]{(S1)} is at most one. Thus \(\mathcal D\le\sqrt{s^2+1}\le s+1\). With \(\Psi(u)=\exp(u/\sqrt6)-1-u/\sqrt6\) from \hyperref[eq:S2]{(S2)} we obtain
\[
 s\le\sqrt6\log(12bK),\qquad
 \Psi(\mathcal D)\le \exp((s+1)/\sqrt6)\le 12b e^{1/\sqrt6} K.              \tag{S4}\label{eq:S4}
\]
In particular these \(A\)'s and their inverses stay bounded at bounded cost. For any fixed \(\varepsilon>0\), \hyperref[eq:S4]{(S4)} proves \hyperref[eq:S2]{(S2)} whenever \(\Delta\ge\varepsilon\), since then \(K\le(1+\kappa/\varepsilon)\Delta\).

\subsection{Compactness at the minimum}\label{sec:L.2}

Suppose \(L_j=A_jL_0\) and \(K(E_j)\to\kappa\). Choose the matrices just obtained, passing to a subsequence with \(A_j\to A_\infty\) invertible of absolute determinant one. Write \(L=A_\infty L_0\), \(D_j=A_\infty A_j^{-1}E_j\). These are tiles of \(L\) still tending to cost \(\kappa\) by the uniform convergence of the area factors to one (\hyperref[sec:A.3]{A.3}). For a sequence on a single fixed lattice we can take the transport to be the identity.

We need to know that a limit assembled from pieces, possibly unbounded, cannot lower the cost and must be bounded modulo null sets at equality. The first fact also follows from the direct approximation in Section \hyperref[sec:R.2]{R.2}, which uses only the definition of a tile. For the second fact we use the \emph{all-lattice} problem (1) in Cesaroni and Novaga~\cite[Theorem 3.3 and Corollary 3.4]{CN}. Take \(n=3\), \(m=1\) and \(\phi(x)=|x|\), so \(\phi^2\) is smooth and uniformly convex. Their Definition 2.7 admits measurable fundamental domains without a boundedness condition. Their perimeter is \(2K\). They give existence of a minimizer over lattices and fundamental domains, and boundedness up to null sets of minimizing domains in the isotropic case. Thus the enlarged minimum is also \(\kappa\) in our units by \hyperref[sec:K.1]{K.1}, and any fundamental domain of cost \(\kappa\) attains this enlarged minimum. We only use boundedness for such a \emph{global} minimizer.

Write \(Q\) for an open basis parallelepiped of \(L\). Null sets on box boundaries will be immaterial.

Order the boxes \(Q+q_{ji}\), \(q_{ji}\in L\), by decreasing masses \(a_{ji}=|D_j\cap(Q+q_{ji})|\), listing all positive masses and filling unused indices with distinct empty boxes if necessary. Relative isoperimetry in the boxes gives
\(\sum_i a_{ji}^{2/3}\le C\), since at most one mass exceeds \(1/2\) and the interior perimeters sum to at most the total perimeter. The mass after rank \(k\) is at most \(C^{3/2}/\sqrt{k}\), by \(a_{j,k+1}^{1/3}\le\sqrt{C/(k+1)}\). Take a diagonal subsequence so each mass converges and every pair of box shifts has difference eventually fixed or tending to infinity in norm. Group indices with eventually fixed differences. For one representative of each group use BV compactness on compact sets to obtain local volume limits \(U_i\) of the corresponding translated sets \(D_j-q_{ji}\), reindexing the representatives.

For any two distinct profiles and any fixed relative lattice shift, the approximating translates are eventually different tiles in the same tiling. Hence the profiles are disjoint modulo all lattice translates, and each profile is disjoint from its own nonzero translates, up to null sets. The volumes sum to one. Indeed every fixed rank contributes its limiting mass to a distinct box in its group's limit and the tails tend uniformly to zero. The reverse bound follows from disjointness on the base torus. Lower semicontinuity on disjoint balls around any finite number of separated representatives, followed by exhaustion, gives
\[
 2\kappa\le P\left(\bigcup_i U_i\right)\le\sum_i P(U_i)\le 2\kappa.
\]
The first inequality uses that disjointness modulo translations and unit total mass give a fundamental domain. The union therefore attains the minimum over all lattices and fundamental domains of volume one, so the boundedness theorem applies to it.

In fact there is only one positive profile. Otherwise split the profiles into two nonempty unions \(U,V\) of positive volume. For every \(q\in L\) the union of \(U\) with \(V+q\) is a fundamental domain. The preceding equalities force its perimeter to be \(P(U)+P(V)\). For disjoint sets their normals on common reduced boundary are opposite almost everywhere, so their perimeter measures must be mutually singular for equality. This holds for every relative shift. The \(L\)-periodizations of \(U,V\) have distributional derivatives given by the sums of the translated derivatives, absolutely summable in variation on compact sets by bounded overlap of the translated test region and finite total perimeter. Those two sums are mutually singular by the countable family of pairwise singularities across the two groups. They are also negatives of each other, as the periodizations are complementary. They therefore vanish. A periodic indicator with zero derivative is a.e. constant, contradicting the strictly intermediate volume fraction of \(U\).

After a lattice translation depending on the index, the extracted sequence consequently converges in \(L^1(\mathbb R^3)\) to a bounded minimizing tile \(D_*\). Indeed local volume convergence and equality of total volumes to the limiting mass give global convergence. This compactness statement applies to near-minimizers even with no prior common diameter bound.

This gives a minimizer for the limiting lattice, so \hyperref[sec:K.1]{K.1} implies \(L=R_0 L_0\) for some orthogonal \(R_0\). The new presentations \(A_jA_\infty^{-1}R_0\) of the original lattices approach \(R_0\). For the fixed BCC lattice, recall that \(d\) in \hyperref[eq:S3]{(S3)} is the displaced fraction minimized over translations alone. We also obtain \(d(D_j)\to0\) along the subsequence by \hyperref[sec:F.4]{F.4}. These implications hold in the sequential sense needed below since the extraction works for every subsequence. In particular on a fixed BCC lattice the full sequence of distances tends to zero.

\subsection{The same presentation controls the cell}\label{sec:L.3}

For some \(\varepsilon>0\), whenever \(0\le\Delta<\varepsilon\), there exists a presentation \(A=R e^S\) with
\(\delta=\operatorname{tr}(A^TA)-3\le .0027\).
Otherwise the preceding extraction would contradict failure along a sequence with deficit tending to zero. Apply \hyperref[sec:H.1]{H.1} directly to this presentation. It gives
\[
 0\le\delta\le150b\Delta,\qquad s^2\le 4\delta .
\]
Indeed \(\delta\ge\sum(\sigma_i(A)-1)^2\) by AM--GM, so the singular values are greater than \(1/2\) and \(|\log\sigma_i|\le 2|\sigma_i-1|\).

Set \(E'=R^T E\), \(G=e^{-S}E'\). For every unit vector \(n\),
\[
 \left(\frac{|e^S n|+|e^{-S} n|}{2}\right)^2
 \le n^T\cosh(2S)n\le \cosh(2s).
\]
The transformation formula of \hyperref[sec:A.3]{A.3}, applied twice to \(E'\), gives
\[
 K(G)+K(e^S E')\le 2K\sqrt{\cosh(2s)}.
\]
The second set tiles for \(e^{2S}L_0\), so its cost is at least \(\kappa\). Thus for an absolute constant \(C\),
\[
 0\le K(G)-\kappa
 \le 2\Delta +2K\big(\sqrt{\cosh(2s)}-1\big)\le C\Delta .               \tag{S5}\label{eq:S5}
\]
Here \(K\) stays bounded and the parenthesis is \(O(s^2)\) on this bounded interval by Taylor's formula. Estimate \hyperref[eq:S3]{(S3)} gives \(\mathcal D^2\le s^2+d(G)^2\le C'\Delta\) for this same alignment. Since \(\Psi(u)/u^2\) extends continuously at zero and the distance here is bounded, this proves the near part of \hyperref[eq:S2]{(S2)} subject to \hyperref[eq:S3]{(S3)}. The use of \emph{both} images of \(E'\) removes any first-order cost of pulling back a rough tile.

\section{The reference interfaces}\label{sec:M}

\subsection{Coordinates and graphs}\label{sec:M.1}

From now through Part~\hyperref[sec:Q]{Q} the lattice is fixed. Use \(y\) coordinates, so the physical point is \(by\), and put \(C_*=b^{-1}E_*\). Our reference partition has labels \(\lambda\in\Lambda\) on \(C_*+\lambda\). Denote its interface by \(\Sigma\). Count sheets, arcs and vertices once each modulo \(\Lambda\), writing \(dA,d\ell\) for unscaled area and length. Physical half-perimeter is \(b^2\) times the interface area per period.

On \(T=\{(x,t):x>0,\ x+|t|<1\}\) use the unique Lipschitz function \(H\) from \hyperref[sec:A.1]{A.1}, with trace \(1+x\) on the sloping sides and
\[
 \int_T\left(\frac{(H_x,2H_t)}{f}-(1/2,0)\right)\cdot\nabla\psi=0,
 \qquad f=\sqrt{2+H_x^2+2H_t^2},
\]
for all \(H^1\) tests with zero trace on those sides. In the positive unit cube the minimal sheet \(\mathcal H\) between \(0\) and \(\mathbf1\) consists of
\[
 Y=(1-x/2,(H-t)/4,(H+t)/4),\qquad
 n=(H_x,1+H_t,1-H_t)/f,                                             \tag{S6}\label{eq:S6}
\]
the two cyclic copies, and the images of the three patches under inversion about \(\mathbf1/2\). Orient it towards \(\mathbf1\). The normal is unchanged by central inversion at the paired points. Sections \hyperref[sec:B.3]{B.3}--\hyperref[sec:B.9]{B.9} give a disk smooth through the internal seams and up to open boundary arcs, with continuous normal on the closure, \(1/2\le n_i\le1/\sqrt2\) and \(n_i=1/2\) on the two arcs in coordinate walls of axis \(i\).

The other face type is the planar wall. On the first wall \(y_1=1\) between \(0\) and \(2e_1\), the arc in the positive quadrant is \hyperref[eq:S6]{(S6)} at \(x=0\). The region on the wall is filled from the origin of the transverse plane to this rim in all reflected quadrants, as follows also from the trace of the label in \hyperref[sec:B.9]{B.9}. Its other copies follow by signed permutations and translations. Per period there are three walls and four hexagons \(D_\sigma\mathcal H\), \(D_\sigma=\operatorname{diag}(\sigma_i)\), \(\sigma_i=\pm1\), with opposite signs identified by translation. There are twelve arcs, four on each of the three walls.

In \hyperref[eq:S6]{(S6)}, \(H_x=2n_1/(n_2+n_3)\) and \(H_t=(n_2-n_3)/(n_2+n_3)\). Hence
\[
 1/\sqrt2\le H_x\le\sqrt2,\qquad |H_t|\le c_* =3-2\sqrt2,\qquad
 |H-1-x|\le c_*(1-x-|t|).
\]
The last bound uses the side traces. The derivatives extend continuously to each corner. For later use each face and its orthogonal projection along the flat face normal are bi-Lipschitz images of a convex polygon, also on the boundary. To see this replace \(H\) by \(1+x\) in \hyperref[eq:S6]{(S6)} for the flat hexagon. For the flat wall use the diamond with vertices \(\pm e_j/2,\pm e_k/2\) in its transverse plane. In a quadrant use \((\eta,t)\) with transverse coordinates \(((\eta-t)/4,(\eta+t)/4)\).

\begin{itemize}
\item The hexagon map keeps \((x,t)\) in \hyperref[eq:S6]{(S6)}. The reference metric is \((3dx^2+dt^2)/8\). The operator norm of the derivative of the displacement from the flat sector is bounded by \(\sqrt{(H_x-1)^2/3+H_t^2}<1/2\) in that metric.
\item In a square quadrant with coordinates \((\eta,t)\) and \(|t|\le\eta\le1\), the map replaces \(\eta\) by \(\eta H(0,t/\eta)\), fixing \(t\), with continuous value at zero. The common metric factor is \(1/8\) on both coordinates. The row of derivatives of the displacement in \(\eta\) is \((H-1-q H_t,H_t)\) evaluated at \((0,q)\), \(q=t/\eta\), so its norm is at most \(\sqrt5(3-2\sqrt2)<1/2\). The map fills the square quadrant since the image height is strictly increasing with \(\eta\), with the correct two endpoint values at fixed \(t\).
\end{itemize}

The maps agree on common arcs, and on artificial seams they agree with the identity. The bound on the derivative of the displacement therefore gives a Lipschitz bound \(<1/2\) on each whole flat polygon by integrating along segments. This holds after projecting onto its plane as well. In particular all projected interiors admit paths with lengths bounded by a constant times chord length. The graphs over these projections have continuous derivatives to their closed sectors by normal continuity and transversality. These domains are Lipschitz, since the boundary consists of finitely many regular arcs with nondegenerate corners, as described next.

\subsection{Triple arcs and vertices}\label{sec:M.2}

On a wall with positive normal \(e=e_i\) let \(m\) be its outward unit conormal, \(\tau\) an arclength tangent of its rim, \(r=\sqrt3/2\). With normals oriented towards their common third label, the two adjacent hexagons have normals and outward conormals
\[
 n_\pm=\pm e/2+r m,\qquad \nu_\pm=\pm r e-m/2 .
\]
Indeed the tangential projection of \(n_+\) onto the wall points out of the wall patch and has length \(r\). Reflection gives the other sheet, and the signs of the conormals follow from which side of the wall each sheet lies on. Thus \(m+\nu_++\nu_-=0\). With \(D_\tau m=k\tau\), one has \(k>0\) on each open arc. On the positive quadrant of wall 1 the parameter \(t\) increases from \(-1\) to 1, with transverse coordinate 2 decreasing and 3 increasing. By \hyperref[sec:B.5]{B.5} the normal traverses the corresponding open circle side without critical points from the endpoint with larger component 2 to that with larger component 3. Thus \(m\) turns in the stated positive sense. For the shape operator \(A=D_F n\) of a hexagon this gives \(A\tau=rk\tau\), \(A\nu=-rk\nu\) by minimality. The wall has \(A=0\).

Write \(p,q\) for the other two signed axes. In the \(p,q\) quadrant the third label is \(e+p+q\). At \(e+p/2\) the labels are \(0,2e,e+p+q,e+p-q\). The two outgoing tangents on the first wall are \(-p/\sqrt3\pm\sqrt{2/3}\,q\), from the corner normal components, and those on the other wall are \(p/\sqrt3\pm\sqrt{2/3}\,e\). They have pairwise product \(-1/3\). The two wall sectors and four hexagon sectors connect all six pairs of rays. All six use the smaller opening. Each planar wall contains the direction toward its own center between the two outgoing tangents. For the hexagon in the cube with axes \(e,p,q\), the two tangents are
\[
       t_1=-p/\sqrt3+\sqrt{2/3}\,q,\qquad t_2=p/\sqrt3-\sqrt{2/3}\,e .
\]
The common seam of the two graph patches at this corner points toward the cube center, along \(q-e\), a positive multiple of \(t_1+t_2\). Each half of the sector is the nonsingular linear image at the tangent level of a convex triangle corner in \hyperref[eq:S6]{(S6)} or its symmetric copy. Thus the two halves fill the smaller sector between \(t_1,t_2\). The other three hexagons follow by reflection in the walls through this point. These are precisely the sectors of a tetrahedral cone. The open arcs have the balanced three-half-plane tangent. The cube construction accounts for all incidences since distinct adjacent cube labels meet on the indicated walls or the internal disk, and the only arc endpoints are those just listed and their images.

\subsection{Corner estimates from the Gauss map}\label{sec:M.3}

Here we record the integrability needed in Parts N and O. Use the conformal coordinate \(s\) of the spherical normal triangle in \hyperref[sec:B.5]{B.5}--\hyperref[sec:B.8]{B.8}. The only branch value is 0 and the surface is parametrized conformally by a disk with coordinate \(z\), \(s=z^2\), with central inversion \(z\mapsto-z\). Indeed on the punctured disk the connected two-sheeted covering is the square covering by the classification of coverings of an annulus, and the local degree two at the center fills it conformally. Open boundary arcs lift by reflection. At the three prevertices of the normal triangle, the two ends over each point are separated by the two different surface corners, with continuous extension by the boundary correspondence in \hyperref[sec:B.5]{B.5}. More explicitly, the cluster set of the inverse surface parametrization at either end is connected by nested connected disk neighborhoods and compactness of the surface closure. It is contained in the two-point fiber of the corner normal, so it is a singleton. The two limits are interchanged by central inversion.

Put \(\beta=\arccos(1/3)/\pi\), so \(1/3<\beta<1/2\). The spherical angle equals \(\pi\beta\), since the inward unit conormals of the two active constraints \(n_i,n_j\ge1/2\) have dot product \(-1/3\). Near a prevertex \(v\), write \(t=|s-v|\). Sending both intersections of the two bounding circles to zero and infinity by a Möbius transformation and taking the power \(1/\beta\) straightens the corner. Reflection then gives a regular analytic parameter. Its derivative at the vertex cannot vanish, since order \(m\ge2\) would map the half disk through an angle \(m\pi\) inside a half-plane. Hence \(|dn/ds|\asymp t^{\beta-1}\), where derivative magnitudes denote conformal scales. The quartic differential in \hyperref[sec:B.6]{B.6} has a double pole there. Its square root and \hyperref[sec:B.6]{B.6} (4), applied in a principal direction, give
\[
 |dY/ds|\asymp t^{-\beta},\qquad |A|\le C t^{2\beta-1}.
\]
Conformality makes the scales independent of the chosen direction. In particular \(\int |A|^4\,dA\) and \(\int k^2\,d\ell\) are finite, bounded near the corner by multiples of the integrals of \(t^{6\beta-3}\) and \(t^{3\beta-2}\), respectively. On an excision arc \(t=\epsilon\), length is \(O(\epsilon^{1-\beta})\) and the integral of \(|A|\) is \(O(\epsilon^\beta)\). On each boundary arc arclength \(\rho\) from the endpoint is comparable to \(t^{1-\beta}\), so
\[
 |D_\tau n|\le C\rho^{\sigma-1},\qquad
 \sigma=\beta/(1-\beta)>1/2 .                                         \tag{S7}\label{eq:S7}
\]
In particular the normal is \(C^{0,\sigma}\) on each closed arc. On each face, bounded functions with gradient in \(L^4\) are \(H^1\) multipliers by the planar \(H^1\) embedding into \(L^4\) and the product rule. This applies to normal components and to reciprocals of positive linear combinations bounded away from zero.

\section{Second variation on the fixed lattice}\label{sec:N}

\subsection{Motion of a periodic interface}\label{sec:N.1}

For a smooth periodic field \(V\) in \(y\) coordinates move each sheet by \(y\mapsto y+tV(y)\). Write \(Q(V)\) for the second derivative at zero of the total \emph{unscaled} area per period. On one face \(F\) write \(V=u n+Y\) with \(Y\) tangential. The first derivative is the integral of \(\operatorname{div}_F Y\) since the faces are minimal. It vanishes on summing by conormal balance. We claim
\[
 Q(V)=\sum_F\int_F (|\nabla_F u|^2-|A|^2 u^2)\,dA
       +\sum_{\text{arcs}}\int k\big(u_0^2-(u_+^2+u_-^2)/2\big)\,d\ell .       \tag{S8}\label{eq:S8}
\]
Here \(u_0,u_\pm\) denote the components along \(e,n_\pm\) of Part~\hyperref[sec:M]{M}. In particular \(u_+-u_-=u_0\).

To verify \hyperref[eq:S8]{(S8)}, use the induced covariant derivative on the face. The tangential and normal parts of \(D_FV\) are \(B=\nabla Y+u A\) and \(\nabla u-AY\). Differentiating the length of the exterior product of the two perturbed tangent vectors twice gives
\[
 (\operatorname{tr}B)^2-\operatorname{tr}(B^2)+|\nabla u-AY|^2
 =|\nabla u|^2-|A|^2u^2+
  \operatorname{div}\big(Y\operatorname{div}Y-\nabla_Y Y-2uAY\big).
\]
Indeed the divergence of the first two terms in parentheses is
\((\operatorname{div}Y)^2-\operatorname{tr}((\nabla Y)^2)-\operatorname{Ric}(Y,Y)\)
by commuting covariant derivatives. The Gauss equation gives \(\operatorname{Ric}(Y,Y)=-|AY|^2\), and Codazzi gives \(\operatorname{div}A=0\). Let \(v=V\cdot\nu\), \(w=V\cdot\tau\), \(h_\nu=\nu\cdot A\nu\). Since \(A\tau=-h_\nu\tau\), the conormal flux becomes
\[
 v\,\tau\cdot D_\tau V-w\,\nu\cdot D_\tau V-h_\nu u v .
\]
The first two terms sum to zero at each arc because the ambient trace and its derivative along the arc are shared, and the conormals sum to zero. The remaining sum is
\[
 rk(u_+ v_++u_- v_-)
  =r^2k\big((V\cdot e)^2-(V\cdot m)^2\big)
  =k\big(u_0^2-(u_+^2+u_-^2)/2\big).
\]
Excision at the tips contributes zero in the limit by Part~\hyperref[sec:M]{M}, since the flux is bounded by \(C_V(1+|A|)\). On the flat walls all derivatives of the ambient field are bounded and small corner cuts suffice. There is no endpoint integration by parts.

For traces define
\[
 \|u\|_1^2=\sum_F\|u_F\|_{H^1(F)}^2,\qquad m(u)=\sum_F\int_F n_F u_F\,dA .
\]
Use the same norm componentwise for vector fields. These are separate \(H^1\) norms on faces with traces taken along their actual rims. The right side of \hyperref[eq:S8]{(S8)} is continuous in this norm. Indeed \(A\in L^4\), \(k\in L^2\), and the \(H^1\) norm on a bounded Lipschitz face controls the \(L^4\) norm on both the face and the boundary by planar Sobolev embedding and the one-dimensional \(H^{1/2}\) trace embedding. Our goal is
\[
                 Q(V)\ \ge\ c_1\|u\|_1^2\qquad\text{if }m(u)=0 .              \tag{S9}\label{eq:S9}
\]

\subsection{Reflection classes and the boundary sign}\label{sec:N.2}

Use the closed subspace of periodic \(H^1\) normal components satisfying the trace relation in \hyperref[eq:S8]{(S8)} at each arc, with orientations changed as needed there. Represent a normal component geometrically by \(u n\) to remove sign choices. Reflect vector fields by \(Z(y)\mapsto D_\sigma Z(D_\sigma y)\). These actions preserve the trace relation, since that relation says exactly that the three components are projections of one vector. They preserve the quadratic form \hyperref[eq:S8]{(S8)}, the norm and the zero moment condition. The eight characters \(\chi_J(\sigma)=\prod_{j\in J}\sigma_j\), \(J\subset\{1,2,3\}\), give projections by averaging the reflected fields against \(\chi_J\). They sum to the identity and distinct classes are orthogonal for each invariant quadratic form, by reflecting with a sign where the characters differ.

In a single class the reflection in wall \(i\) acts by \(-1\) for \(i\in J\) and by 1 otherwise. This reflection differs from coordinate reflection by a period. Thus on an \(i\)-arc
\[
 \begin{array}{ll}
 i\in J:& u_-=-u_+,\quad u_0=2u_+,\\
 i\notin J:&u_-=u_+,\quad u_0=0 .
 \end{array}
\]
In the second line the normal component vanishes on the entire wall. Inversion about a face center is central inversion followed by a period. In an orientation with identical normals at opposite points, the scalar component changes by \((-1)^{|J|+1}\).

On walls put \(h=1\). On hexagons put
\[
 h=\begin{cases}
  \sum_{j\in J}|n_j|,&J\ne\varnothing,\\
  \sum_{j=1}^3 |n_j|/\sqrt3,&J=\varnothing .
 \end{cases}
\]
Everywhere \(1/2\le h\le\sqrt3\). For the empty class
\(h\ge h_*=(1+1/\sqrt2)/\sqrt3\),
by minimizing the concave sum of square roots on \(\sum n_i^2=1,\ n_i^2\ge1/4\). Each \(h\) is a constant vector dotted with the normal on its face. Thus \(\Delta_F h+|A|^2h=0\), since the tangential component of \(\Delta_F n\) equals \(\operatorname{div}A=0\) and the normal component follows by differentiating \(|n|^2=1\). For \(w=u/h\) integrate the divergence of \(w^2h\nabla h\) to get
\[
 \int_F (|\nabla u|^2-|A|^2u^2)\,dA
 =\int_F h^2|\nabla w|^2\,dA+\int_{\partial F}u^2\partial_\nu\log h\,d\ell .
\]
This holds first for smooth data on the projected domain by the corner bounds, then by density and the multiplier and trace estimates. With \(\gamma_i=1_{i\in J}\) for nonempty \(J\) and \(1/\sqrt3\) otherwise, the hexagon boundary derivative is \(k(1/2-\gamma_i/h)\), because \(D_\nu n=-rk\nu\) and \(-r\nu_\pm=n_\pm/2\mp e\). Both hexagons have the same value of \(h\) there. Consequently
\[
 Q=\sum_F\int_F h^2|\nabla w|^2\,dA+
    \sum_{\text{arcs}}\int k\left(u_0^2-\frac{\gamma_i}{h}
                    (u_+^2+u_-^2)\right)d\ell .                           \tag{S10}\label{eq:S10}
\]

\subsection{The odd trace on a hexagon}\label{sec:N.3}

For \(J=\varnothing\), \(w\) is odd under inversion about the center. On any one hexagon \(F\) we prove
\[
       \int_{\partial F} k w^2\,d\ell\ \le\ 1.05\int_F|\nabla w|^2\,dA .       \tag{S11}\label{eq:S11}
\]
It suffices by density to start with continuous \(H^1\) data smooth in the projection, preserving oddness by antisymmetrization. For the positive hexagon let \(e_*=\mathbf1/\sqrt3\). Write the normal in stereographic coordinates as
\[
 n=((1-|g|^2)e_*+2g)/(1+|g|^2),\qquad g\in e_*^\perp\simeq\mathbb C .
\]
Orient this plane for holomorphicity. In the disk coordinate of Part~\hyperref[sec:M]{M}, \(g(z)=F_0(z^2)\) for a conformal map \(F_0\) onto the circular triangle, \(F_0(0)=0\). The condition \(n_i\ge1/2\) describes a disk of radius \((\sqrt3/2)/(1/2+1/\sqrt3)\) centered at the projection of \(e_i\) divided by \(1/2+1/\sqrt3\). Thus the image is convex. The three supporting lines at the points closest to zero on these circles enclose a regular triangle of inradius
\[
 d_0=\frac{\sqrt3/2-\sqrt{2/3}}{1/2+1/\sqrt3}<.046 .
\]
Area and the power series give \(\pi |F_0'(0)|^2\le\int_{\mathbb D}|F_0'|^2\le3\sqrt3 d_0^2\), hence \(|F_0'(0)|<.06\). Write \(\zeta\) for the argument of \(F_0\), so that \(\zeta=z^2\) in the coordinate of the hexagon. In this computation \(0<r<1\) denotes a disk radius.

Write \(p(\zeta)=1+\zeta F_0''(\zeta)/F_0'(\zeta)\). Its real part is nonnegative by convexity. For clarity, the holomorphic self-map
\[
 \zeta\longmapsto F_0^{-1}\left((F_0(\zeta e^{ih})+F_0(\zeta e^{-ih}))/2\right)
 = \zeta\left(1-\tfrac{h^2}2p(\zeta)\right)+o(h^2)
\]
vanishes at zero. Schwarz's lemma at fixed \(\zeta\ne0\) and \(h\to0\) proves the assertion. The threefold symmetry gives \(F_0(\omega \zeta)=\omega F_0(\zeta)\) for cube roots of unity by conjugating rotation through \(F_0\) and taking its derivative at zero.

For \(0<r<1\) the probability measure \(d\mu_r(\phi)=\operatorname{Re}p(re^{i\phi})\,d\phi/(2\pi)\) is threefold invariant. Expanding \(p\) in its power series and using \(p(0)=1\) gives, for \(|\zeta|<1\),
\[
 \log|F_0'(r\zeta)/F_0'(0)|=-2\int\log|1-\zeta e^{-i\phi}|\,d\mu_r(\phi)
 =-\tfrac23\int\log|1-\zeta^3e^{-3i\phi}|\,d\mu_r(\phi).
\]
The identity extends to the unit circle by integrability of the logarithm against the smooth density. Jensen's inequality with \(\zeta=e^{2i\theta}\) gives
\[
 2|F_0'(re^{2i\theta})|\le
 \frac{2|F_0'(0)|}{2^{2/3}}\int W(\theta-\phi/2)\,d\mu_r(\phi),
 \qquad W(t)=|\sin 3t|^{-2/3}.
\]
On each open edge \(g\) reflects across its image circle, so the left side tends to the boundary speed \(|\partial_\theta g|\). Moreover the normal component in the plane of this edge is \(\sqrt3/2\) times its planar unit normal. Stereographic lengths therefore give
\[
 k\,d\ell=\frac{2}{\sqrt3}|dn|
 =\frac{4}{\sqrt3}\frac{|\partial_\theta g|}{1+|g|^2}\,d\theta .
\]
After integration against a nonnegative trace square and Fatou, it suffices to bound all translates of the weight \(W\).

For any odd trace \(f(\theta+\pi)=-f(\theta)\) with Fourier coefficients \(a_k\), harmonic extension has Dirichlet energy \(2\pi\sum_{k\ {\rm odd}}|k|\,|a_k|^2\). This is bounded above by the energy of every extension, by orthogonality to zero-trace perturbations. We claim
\[
 \int W|f|^2\,d\theta\le6\cdot 2\pi\sum_{k\ {\rm odd}}|k|\,|a_k|^2 .
\]
Translations of \(W\) give the same inequality by rotation.

Use normalized angular measure \(d\sigma=d\theta/(2\pi)\). The operator from \(\ell^2\) on odd integers into \(L^2(W\,d\sigma)\) sending coefficients \(b_k\) to \(\sum b_k r^{|k|/2}e^{ik\theta}/\sqrt{|k|}\) has product with its adjoint given by the kernel
\[
 K_r(t)=\log\left|\frac{1+r e^{it}}{1-r e^{it}}\right|,\qquad
 |K_r(t)|\le |\log|\cot(t/2)||.
\]

The product here is the operator followed on the right by its adjoint. The kernel follows by summing the two series over positive and negative odd frequencies with coefficients \(r^{|k|}/|k|\). We use \(a_k=\int f(\theta)e^{-ik\theta}\,d\sigma\). The bound follows by monotonicity of \(2r/(1+r^2)\). The symmetric Schur test bounds the product norm by the supremum of the convolution of \(W\) with this absolute majorant. Average the majorant over shifts by \(j\pi/3\), \(0\le j<6\), since \(W\) has that period. With \(\ell(t)=-\log|\sin 3t|\) this gives at most
\[
       \log(5/3)+\tfrac13\log4+\tfrac13\ell(t)\le 1+\tfrac13\ell(t).
\]
Indeed the majorant equals \(\log(1+|\cos t|)-\log|\sin t|\). The six absolute cosines sum to at most four (reduce to \(|t|\le\pi/6\), where the sum is \(4\cos t\)), and the product of the six absolute sines is \(\sin^2(3t)/16\). Apply concavity to the first logarithm. The convolution of \(W\) with \(\ell\) is largest at zero, since on the circle of length \(\pi/3\) both have centered nested superlevel arcs, and layer cake reduces this to intersections of arcs. With normalized angular measure, \(\int W\le3,\ \int W\ell\le9\), by symmetry and the substitution reducing the sine argument to \(\pi u/2\), \(0<u<1\), with uniform measure. Use \(\sin(\pi u/2)\ge u\) and integrate \(u^{-2/3}\) and \(u^{-2/3}(-\log u)\). Thus the product norm is at most 6. Taking \(b_k=\sqrt{|k|}a_k\), passing to a subsequence converging almost everywhere by unweighted \(L^2\) convergence as \(r\uparrow1\), and applying Fatou proves the weighted bound.

The conformal pullback has the same Dirichlet energy, by exhaustion from the interior. For the continuous data used above it is bounded and continuous to the circle, so it belongs to disk \(H^1\) with the indicated trace. Opposite points on the circle correspond to inversion on the face. Combining the bounds and then passing to general odd data proves \hyperref[eq:S11]{(S11)}, since
\[
              \frac{8}{\sqrt3}\frac{.06}{2^{2/3}}\,6 < 1.05 .
\]

\subsection{The kernel and the uniform bound}\label{sec:N.4}

For the empty class the negative term in \hyperref[eq:S10]{(S10)} per hexagon is at most \(\int_{\partial F}k w^2/\sqrt3\), since \(u=hw,\ h\le1\). This is absorbed by \hyperref[eq:S11]{(S11)} because \(h_*^2>1.05/\sqrt3\). The walls have zero component. In this face sum each incident hexagon contributes its own trace once at an arc. For every nonempty class the arc term vanishes when \(i\notin J\) and otherwise is
\[
                    k(1-1/(2h))u_0^2\ge0 .
\]
Thus in every class \(Q\) controls \(\sum_F\|\nabla w\|_2^2\) with a positive factor.

If \(Q=0\), each \(w\) is constant per face. Oddness kills these constants in the empty class. For \(|J|\ge2\) and \(i\in J\), \(h\ge1\) on the incident hexagons, so \(k>0\) forces the wall trace and both neighboring traces to vanish. Every hexagon meets such a wall. The other walls already vanish or are killed by the same argument. For \(J=\{i\}\) the \(i\)-wall has a single constant \(c\) modulo periods. On every incident hexagon orient its normal with positive \(i\)-component. Its trace at that wall is then \(c/2\) and \(h=1/2\). Each hexagon is incident to an \(i\)-wall, so its constant is \(c\). This gives exactly the projections of the translation \(ce_i\). Such a projection has zero moment only if it is zero, since \(\sum_F\int_F nn^T\,dA\) is positive definite by the three walls.

Finally, if \hyperref[eq:S9]{(S9)} failed in a class, normalize \(\|u\|_1=1\), \(m(u)=0\), with \(Q\to0\). The functions \(w\) are bounded in the same norm and have gradient tending to zero. By Poincaré on each connected face and convergence of a subsequence of the finitely many means they converge strongly in this norm to constants per face. Multiplication back by \(h\) preserves strong convergence. The trace constraints, class and moment pass to the limit, as does the form \hyperref[eq:S8]{(S8)}. This gives a unit element in the zero-moment kernel just excluded. The eight estimates add by orthogonality, proving \hyperref[eq:S9]{(S9)}.

\section{Reparametrization and nonlinear stability}\label{sec:O}

\subsection{Small embeddings}\label{sec:O.1}

Suppose a periodic continuous displacement \(v\) maps the reference sheets homeomorphically to an embedded complex with the same incidences, and \(\max_F(\|v\|_\infty+\operatorname{Lip}_F v)\) is small. Write \(\mathcal A(v)\) for \(b^2\) times its area per period. The obstacle to applying \hyperref[eq:S9]{(S9)} directly is that tangential derivatives occur in the Taylor remainder, whereas \hyperref[eq:S9]{(S9)} measures only normal components. We construct a new correspondence after a common translation to control the full remainder. All smallness statements below are uniform as this initial size tends to zero.

We first extend the area variation formulas to any continuous facewise Lipschitz periodic field \(D\). Compute derivatives of the integrated tangential area density. The first derivative is linear and the second quadratic, with bounded coefficients in the tangential derivatives of \(D\), so they are continuous under convergence in the sum of the face \(H^1\) norms.

For the approximation observe that sufficiently close points on \(\Sigma\) can be connected on it at cost at most a fixed multiple of the chord. Each closed face in a lift is bi-Lipschitz to a convex polygon. At a common edge take arclength and inward transverse parameters on both sectors with the same edge parameter. The distance between their images is bounded below locally by a positive multiple of the sum of the two transverse distances and the absolute difference of edge parameters. Indeed the tangent and two transverse vectors are independent and the derivatives continuous. At an endpoint use the same estimate with the two outgoing arc parameters as coordinates, straightening the transverse boundary curves in each projected plane. For instance take the sum of the two projected arc parametrizations minus the common endpoint. On a small quadrant it is a \(C^1\) coordinate map by the invertible differential, after extending the curves slightly at zero. Use the shared arc as first coordinate in both faces. Comparing the common arc at the two first coordinates and integrating the two transverse derivatives gives the three independent leading vectors with errors small relative to the sum of the three parameter distances. At a vertex, sectors meeting only there have separated tangent sectors on the unit sphere, so the path through the vertex works. The bounds are uniform by periodicity and compactness. Thus \(D\) is Lipschitz on the quotient skeleton for ambient torus distance with norm controlled by its facewise size.

Extend the components to the ambient torus by the infimum of cones of that slope and clip to their ranges. Mollifications are uniformly Lipschitz and converge uniformly on the skeleton. Their restrictions have bounded broken \(H^1\) norm and converge weakly there, since any weak limit agrees with the uniform limit. Finite convex combinations of tails converge strongly in this Hilbert space by separation of closed convex sets. For \hyperref[eq:S9]{(S9)} the limiting field satisfies \(m(n\cdot D)=0\). Subtract a constant vector from each approximant to make its moment zero. The corrections tend to zero by convergence of the moments and positive definiteness of \(\sum_F\int n_F n_F^T\) from the three walls. Multiplication by \(n_F\) is continuous as above. Passing to the limit proves stationarity, \hyperref[eq:S8]{(S8)} and \hyperref[eq:S9]{(S9)} for these fields.

\subsection{Changing the arc correspondence}\label{sec:O.2}

Suppose the same abstract complex is embedded by a displacement of sufficiently small supremum and Lipschitz norm, with incidences maintained. On every arc use the original arclength parametrization as the initial pairing. There is a new pairing of the arcs, still taking common vertices to the prescribed vertices, with a displacement \(W\) that tends to zero in supremum and Lipschitz norm as the original norm tends to zero. For any face functions \(u_F\in H^1(F)\) whose traces on the incident arcs are \(n_F\cdot W\), we have
\[
 \sum_F\|W\|_{H^{1/2}(\partial F)}^2\le C\sum_F\|u_F\|_{H^1(F)}^2 .       \tag{S12}\label{eq:S12}
\]
The edge pairing can be chosen continuously in the uniform topology for uniformly small input Lipschitz norms. The construction is local at vertices, with no selection by the point value of a Sobolev function.

\subsection{Four coupled parameters at each vertex}\label{sec:O.3}

Write \(t_1,\ldots,t_4\) for the outgoing unit tangents. They have pairwise scalar product \(-1/3\). Indeed the outgoing tangents at \(e+p/2\) in one wall are \(-p/\sqrt3\pm\sqrt{2/3}\,q\). The other wall, centered on the \(q\) axis up to period translation, supplies \(p/\sqrt3\pm\sqrt{2/3}\,e\). Each pair of arcs bounds one of the six incident face germs. Write \(n_{ij}\) for its normal at the vertex in a fixed orientation, so it is perpendicular to both \(t_i,t_j\).

For four vectors \(X_i\) with average \(\bar X\), set
\[
 [L_\chi X]_i=t_i\cdot(X_i-\chi\bar X),\qquad 0\le\chi\le1 .
\]
On \(X_i=\lambda_i t_i\), this operator has matrix \(I-(\chi/4)(t_i\cdot t_j)_{ij}\), with eigenvalues \(1\) and \(1-\chi/3\). In particular it is uniformly invertible on this four-dimensional subspace.

The kernel of the six forms \(n_{ij}\cdot(X_i-X_j)\) consists exactly of \(X_i=B+\lambda_i t_i\). To check this use \(t_1,t_2,t_3\) as a basis. For any two indices among the first three, the remaining coordinate of their two vectors agrees. Thus \(X_i=B+\lambda_i t_i\) for the first three by setting each common coordinate of \(B\) equal to that agreed value. The equations involving 4 put \(X_4-B\) in the intersection of the three planes spanned by \(t_i,t_4\) for \(i=1,2,3\). This intersection is the line of \(t_4\), since any three rays are independent. At \(\chi=1\) the additional condition \(L_1 X=0\) kills all four \(\lambda_i\) while leaving every \(B\). Finite-dimensional norm equivalence now gives
\[
 \sum_i |X_i-\bar X|^2\le C\sum_{i<j}|n_{ij}\cdot(X_i-X_j)|^2
 \quad\text{if }L_1X=0 .                                                   \tag{S13}\label{eq:S13}
\]

Take small disjoint endpoint collars with a common arclength coordinate \(s\ge0\) on the four outgoing arcs \(x_i(s)\) of a vertex. Choose a smooth cutoff \(\chi(s)\) equal to one near the vertex and zero near the other end. Write \(y_i=x_i+v_i\) for the initial deformed arcs. Seek a pairing with
\[
 W_i(s)=y_i(s+\lambda_i(s))-x_i(s),\qquad L_{\chi(s)}W(s)=0 .               \tag{S14}\label{eq:S14}
\]
Choose the collars so the tangent directions of \(x_i\) on doubled collars are uniformly close to \(t_i\). Extend the arcs a little to negative \(s\) by the straight tangent and the displacements constantly by their vertex values. The expression \(y_i(s+\lambda)-x_i(s)-\lambda t_i\) is Lipschitz in \(\lambda\) with constant at most the tangent deviation plus the initial Lipschitz norm. Solving \hyperref[eq:S14]{(S14)} by inverting the constant-in-\(\lambda\) matrix just computed therefore gives a contraction, say with factor below \(1/2\), uniformly in \(s\). The ball of radius \(C\|v\|_\infty\) is invariant for sufficiently large fixed \(C\) since the residual at zero has size \(O(\|v\|_\infty)\). At \(s=0\) all displacements coincide and the unique solution has zero shift. At fixed \(\lambda\) in this ball the residual of \hyperref[eq:S14]{(S14)} has Lipschitz constant in \(s\) bounded by
\[
 C(\|v\|_\infty+\operatorname{Lip}v+\omega(C\|v\|_\infty)),
\]
where \(\omega\) is a common continuity modulus for the reference tangents. Indeed the derivative contribution of \(x_i(s+\lambda)-x_i(s)\) is a tangent difference, and the cutoff derivative multiplies \(O(\|v\|_\infty)\). Uniform inverse Lipschitz control in \(\lambda\) gives the same bound for the Lipschitz constant of the shift. Hence \(s+\lambda_i(s)\) is increasing, and the negative extension is never used in the solution. The displacement \(W_i\) has small Lipschitz norm by the same tangent difference estimate and the bound on the shifts.

On the rest of an edge use \(T(s)\cdot W(s)=0\), where \(T(s)\) is a fixed smooth unit vector close to its oriented reference tangent and constant equal to the frozen oriented tangent on overlaps with the collars where \(\chi=0\). One can obtain such a vector by smooth interpolation and normalization of a fine piecewise linear approximation. The one-variable version of the same argument applies since \(T\cdot x'\) stays away from zero. The overlap solutions agree by uniqueness, reversing oriented arclength at the other endpoint. Strict increase and fixed endpoints give a homeomorphism of each arc. The contractions also give the stated uniform continuous dependence, including for arbitrary small constant translations of the embedded complex.

\subsection{Estimates for individual arcs and corners}\label{sec:O.4}

On an endpoint collar, augment \(L_{\chi(s)}\) by two independent normal components at each of the four arcs, chosen from its three adjacent faces. The resulting square matrix is uniformly invertible. At the endpoint normals with any \(0\le\chi\le1\), the kernel of the eight normal rows has precisely the form \((\lambda_i t_i)\), on which \(L_\chi\) is invertible. Uniform invertibility persists on a sufficiently short collar by continuity. The data of this system are the eight traces of \(u_F\) and four zeros. On the middle of an arc the analogous three rows are its two normals and \(T\). These inverses are \(C^{0,\sigma}\) on their closed intervals for some \(\sigma>1/2\), since the open-edge normal derivatives are bounded by \(Cs^{\sigma-1}\) at endpoints by the power bound \hyperref[eq:S7]{(S7)}. A \(C^{0,\sigma}\) multiplier preserves \(H^{1/2}\) of an interval. In the double-integral seminorm with kernel \(|s-t|^{-2}\) the extra term is bounded by a constant times \(\|g\|_2^2\int_0^\ell h^{2\sigma-2}dh\). Consequently the separate \(H^{1/2}\) norms of all \(W_i\) are bounded by the corresponding trace norms. Overlapping intervals suffice since pairs at separated arguments have a bounded kernel.

For the cross terms at a vertex apply \hyperref[eq:S13]{(S13)} at every \(s\) with \(\chi=1\). Replace each \(n_{ij}\) by the two normals of the same face along its respective arcs. The incurred errors are at most \(Cs^\sigma(|W_i|+|W_j|)\). Therefore, on a common short interval \((0,\delta)\),
\[
 \int_0^\delta\sum_i |W_i(s)-\bar W(s)|^2\,\frac{ds}{s}
 \le C\sum_{i<j}\int_0^\delta|u_{ij,i}(s)-u_{ij,j}(s)|^2\frac{ds}{s}
       +C\sum_i\|W_i\|_2^2,                                               \tag{S15}\label{eq:S15}
\]
using \(2\sigma-1>0\). Here the two \(u\)'s on the right are the two traces of the same oriented face. Each integral is bounded by its full boundary \(H^{1/2}\) norm squared. To see this, insert \(u_{ij,j}(t)\) and average over \(s/2<t<s\). The cross difference then has kernel bounded by \(C/(s+t)^2\), and the within-edge difference by \(C/(s-t)^2\). Conversely the cross-boundary double integral for \(W_i(s),W_j(t)\) with kernel \((s+t)^{-2}\) is bounded by \hyperref[eq:S15]{(S15)} and the individual seminorm of \(W_j\), by inserting \(W_j(s)\) and using \(\int_0^\delta(s+t)^{-2}dt\le1/s\). Other cross terms outside these sectors have bounded kernels after subdivision away from the shared endpoint. This proves \hyperref[eq:S12]{(S12)} by the face trace estimate below. In using \hyperref[eq:S15]{(S15)}, the squared difference of any two \(W_i\) at the same parameter is bounded by twice the sum of their squared differences from \(\bar W\). In particular no pointwise bound on a vertex value by a two-dimensional \(H^1\) norm is asserted.

\subsection{Trace and extension estimates with the same boundary data}\label{sec:O.5}

For a face use its bi-Lipschitz reference polygon of Part~\hyperref[sec:M]{M}. Boundary parametrization by reference arclength is bi-Lipschitz for the circular distance, also at the finite corners. Rescale to \(0\le\theta<2\pi\), write \(z(\theta)\) for the boundary in the plane with center zero, and parametrize the collar by \((1-r)z(\theta)\), \(0\le r\le1/2\). This is bi-Lipschitz on the cylinder, using the positive inradius and bounded slopes of the sides. In particular the cross-boundary seminorm used above is equivalent to the one in the variable \(\theta\), with denominator \(|e^{i\theta}-e^{i\phi}|^2\). For complex Fourier coefficients \(g_j=(2\pi)^{-1}\int g(\theta)e^{-ij\theta}\,d\theta\), this double integral equals \(4\pi^2\sum_j|j||g_j|^2\). Indeed apply Parseval at each difference angle and use \(\int |(1-e^{ijh})/(1-e^{ih})|^2dh=2\pi|j|\) by the finite geometric series. Nonnegative integrands justify summation under the integral.

If \(g\) is the trace of a continuous \(H^1\) function on the closed face, let \(a_j(r)\) be its Fourier coefficients on collar circles. They have square-integrable weak derivatives by Fubini and the weak derivative identity, and take value \(g_j\) at zero by continuity. For \(N=1+|j|\) average
\[
 |a_j(0)|^2\le2|a_j(r)|^2+2r\int_0^r|a_j'(t)|^2dt
\]
over \(0<r<1/(2N)\). Multiplication by \(N\) yields a bound by \(4N^2\int |a_j|^2+\int|a_j'|^2\). Sum over \(j\) and use Parseval to prove the needed trace bound. The same argument gives the \(H^1\) trace by taking the \(L^2\) limit of the slices at zero, which exists by Cauchy--Schwarz in \(r\).

For a Lipschitz boundary function \(g\), use a smooth fixed \(\varphi\) of integral one supported in \((-1,1)\) and a smooth cutoff \(\zeta\) equal to one near \(r=0\) and zero on \(r\ge1/3\). Set
\[
 Eg(\theta,r)= \zeta(r)\int\varphi(t)g(\theta+rt)\,dt
\]
on the collar and zero inside. This is a linear extension, continuous for uniform convergence, with Lipschitz norm including the supremum bounded by \(C\|g\|_{C^{0,1}}\), directly by differences. Its Fourier coefficients are \(\zeta(r)\widehat\varphi(-jr)g_j\), with \(\widehat\varphi(\zeta)=\int e^{-i\zeta t}\varphi(t)\,dt\). For \(j\ne0\), integrating the squares of these coefficients, their derivatives in \(r\), and their products by \(j\) costs at most \(C(1+|j|)|g_j|^2\). This follows by the change of variable \(\rho=|j|r\), since \(\widehat\varphi\) and \(\widehat\varphi'\) decay at least quadratically by two integrations by parts. The zero mode has cost \(C|g_0|^2\). This proves \(\|Eg\|_{H^1}\le C\|g\|_{H^{1/2}}\) after returning to the reference face. All estimates hold componentwise for vector data.

\subsection{A face pairing}\label{sec:O.6}

Let \(v\) be the original displacement on the whole complex, and let \(B=EW\) on each face for the new boundary displacement \hyperref[eq:S14]{(S14)}. Then \(B\) is small Lipschitz and \(\|B\|_\infty\le C\|v\|_\infty\) by construction. Fix the constant direction \(d\) perpendicular to the original flat polygon in the same orientation as the face. For a hexagon \(d\) is the signed diagonal unit vector. For a wall it is the constant normal. In either case \(n\cdot d\) is uniformly positive. Let \(\Pi\) denote orthogonal projection to \(d^\perp\). Pair \(y\) with the point of the original deformed face that projects to \(\Pi(y+B(y))\).

Identify the projected reference face with the closed planar domain \(D\) of Part~\hyperref[sec:M]{M}, writing \(Y(x)\) for the graph. Both \(p(x)=x+\Pi B(Y(x))\) and \(q(x)=x+\Pi v(Y(x))\) differ from the identity by functions with Lipschitz constant \(o(1)\). Extending these differences componentwise by cones and clipping gives global bi-Lipschitz homeomorphisms after adding the identity, by contraction for the inverse. Their images of the boundary agree, since \hyperref[eq:S14]{(S14)} just reparametrizes the arcs. The bounded components enclosed by those images also agree by the Jordan curve theorem. Thus \(p(D)=q(D)\), and \(l=q^{-1}\circ p\) gives a pairing, including the prescribed edge maps.

Write \(Z\) for its displacement. Then \(Z|_{\partial F}=W\), \(\Pi Z=\Pi B\). The identity \(l(x)-x=\Pi(B(Y(x))-v(Y(l(x))))\) gives \(\|l-\mathrm{id}\|_\infty=O(\|v\|_\infty)\) and \(\operatorname{Lip}(l-\mathrm{id})=o(1)\) by uniform boundedness of \(\operatorname{Lip}l\). Therefore \(\|Z\|_\infty\le C\|v\|_\infty\) and \(\operatorname{Lip}_F Z=o(1)\). Indeed,
\[
 Z(Y(x))=Y(l(x))-Y(x)+v(Y(l(x))).
\]
The derivative of the first difference is small by uniform continuity of \(DY\) and the estimate for \(l-\mathrm{id}\). Equivalently differentiate along interior curves, and then use the bi-Lipschitz map from the convex polygon to \(D\) to bound the intrinsic-to-extrinsic distance ratio. Approximation from interior points gives the boundary estimate. The graph heights have continuous derivatives up to the boundary by the sector charts and uniform transversality, with agreement of derivatives across artificial rays. This argument uses no second derivatives of the deformed graph. All pairings depend continuously in supremum norm on \(v\), by the uniform inverse bounds and the contraction estimates on the arcs.

With \(u=n\cdot Z\) on this face,
\[
 Z=B+d\,\frac{u-n\cdot B}{n\cdot d}.
\]

The multipliers \(n,(n\cdot d)^{-1}\) are bounded on \(H^1\) by Part~\hyperref[sec:M]{M}. Hence \hyperref[eq:S12]{(S12)} and the extension bound give
\[
 \sum_F\|Z\|_{H^1(F)}^2\le C\sum_F\|n_F\cdot Z\|_{H^1(F)}^2 .           \tag{S16}\label{eq:S16}
\]
This calculation controls the actual pairing of the deformed complex. It does not differentiate that pairing with respect to the deformation parameter.

\subsection{Removing the translation}\label{sec:O.7}

One can enforce \(\sum_F\int_F n_F(n_F\cdot Z)=0\) by a preliminary translation applied to \(v\). Replace \(v\) by \(v-\xi\), and call the resulting displacement \(Z_\xi\). The reparametrized point \(Y(l(x))\) on the reference face is at distance \(O(\|v\|_\infty+|\xi|)\) from \(Y(x)\). The normal component of the chord between these two reference points is \(o(\|v\|_\infty+|\xi|)\), uniformly, by continuity of the normal and by connecting the points along a path of comparable length. Also the difference of the two values of \(v\) is \(o(\|v\|_\infty+|\xi|)\) by its small Lipschitz norm. Thus, writing \(M=\sum_F\int_F nn^T\) for the positive definite moment matrix, the continuous function
\[
 \xi\longmapsto \xi+M^{-1}\sum_F\int_F n(n\cdot Z_\xi)
\]

equals \(M^{-1}\sum_F\int_F nn^Tv +o(\|v\|_\infty+|\xi|)\) uniformly for small data. It takes a closed ball \(|\xi|\le C\|v\|_\infty\) into itself for a sufficiently large fixed \(C\) and small enough data. A fixed point exists by Brouwer's theorem. It gives \(m(n\cdot Z_\xi)=0\) with the notation of Part~\hyperref[sec:N]{N}. When \(v=0\) choose \(\xi=0\). All pairing estimates including \hyperref[eq:S16]{(S16)} apply to the resulting translated displacement.

\subsection{Area and transported labels}\label{sec:O.8}

Keep the notation \(Z\) for this last displacement. Its image sheets have physical area \(\mathcal A(v)\) per period. For an orthonormal tangent frame \(e_1,e_2\), the new area density in unscaled coordinates is
\[
              |(e_1+\partial_1 Z)\times(e_2+\partial_2 Z)|.
\]
Its third derivatives in the two increments are uniformly bounded near zero by compactness of the frames and nonvanishing of the cross product. The area formula and Taylor's theorem give
\[
 \left|\mathcal A(v)-\kappa-\tfrac12 b^2 Q(Z)\right|
 \le C\max_F\operatorname{Lip}_F Z\ \|Z\|_1^2 .
\]
By \hyperref[eq:S9]{(S9)} and \hyperref[eq:S16]{(S16)} the quadratic form controls \(\|Z\|_1^2\). Absorbing the remainder for uniformly small input yields \(\mathcal A(v)\ge\kappa+c_2\|Z\|_1^2\) with \(c_2>0\).

The periodic extension \(\widetilde Z\) by components can be taken with Lipschitz constant below one and small supremum norm. The maps \(y\mapsto y+t\widetilde Z(y)\), \(0\le t\le1\), are homeomorphisms by contraction and commute with period translations. They transport the reference labels. For a labelled realization it suffices to check agreement at one anchor inside each connected component of the reference complement, since both labellings are constant off the transported sheets. This argument also works on tori \(\mathbb R^3/M\Lambda\), \(M\) a sufficiently large integer, with labels reduced modulo \(M\Lambda\).

A point whose label changes must have crossed a sheet, by continuity of the inverse maps. The volume swept out per period by \((y,t)\mapsto y+tZ(y)\) on the sheets is at most \(C'\sum_F\int_F|Z|\). Indeed the two spatial derivatives are bounded and the time derivative equals \(Z\). Apply the area formula on each parametrized sheet times the interval, counting multiplicity, and reduce modulo the torus.

In particular if the actual labels agree with the transported ones after the common translation, the minimum fraction \(d_M\) of mismatch with a translated reference on such a torus satisfies \(d_M\le C\|Z\|_1\). The estimate is uniform as the cover grows since both numerator and volume scale by \(M^3\). Thus
\[
                    \mathcal A(v)\ge \kappa+c_3 d_M^2 .                  \tag{S17}\label{eq:S17}
\]
The label agreement will be checked in Part~\hyperref[sec:Q]{Q}, including after the small translation used to set the moment to zero.

\section{Selection among finite-perimeter partitions}\label{sec:P}

\subsection{A cover chosen after the competitor}\label{sec:P.1}

Suppose \hyperref[eq:S3]{(S3)} is false. There are admissible tiles \(G_j\) on \(L_0\) with \(d_j=d(G_j)>0\) and \(0\le K(G_j)-\kappa=o(d_j^2)\). Since \(d_j\le1\), Part~\hyperref[sec:L]{L} gives \(d_j\to0\). We will compare with a sequence of selected partitions. No uniform bound on the diameters is required.

For an integer \(M\ge2\), set \(T_M=\mathbb R^3/M\Lambda\), \(G_M^{\rm lab}=\Lambda/M\Lambda\), \(N=M^3\). Consider measurable finite-perimeter partitions with label function \(\ell:T_M\to G_M^{\rm lab}\) satisfying \(\ell(y+q)=\ell(y)+q\) a.e. for all \(q\in\Lambda\). Let \(\ell_*\) be the reference labelling reduced modulo \(M\Lambda\). Define
\[
 \mathcal P_M(\ell)=\frac{b^2}{2N}\sum_{i\in G_M^{\rm lab}} P(\{\ell=i\},T_M),
 \qquad
 d_M(\ell)=\min_{u\in T_M}\frac{|\{y:\ell(y)\ne\ell_*(y-u)\}|}{4N}.
\]
Use \(d_M\) here with a labelling argument to distinguish it from the scalar \(d_j\) for an input tile. Equivariance gives all phases volume 4 and the same perimeter, so \(\mathcal P_M\) is half the physical perimeter of the zero phase. It also counts each interface once per original period, as in \hyperref[sec:A.3]{A.3}. For each translation the fraction of mismatches equals one eighth the volume of the symmetric difference of the two zero phases, by summing all phase differences. The minimum exists by translation continuity on the compact torus. Changing labels on volume \(v\) changes \(d_M\) by at most \(v/(4N)\).

Choose \(M=M_j\) after \(G_j\), large enough that the shortest nonzero vector of \(M_j\Lambda\) exceeds twice the sum of the diameters of \(b^{-1}G_j,C_*\) plus 100. Require also \(M_j^{-1}=o(d_j^2)\). Projection of the labelled input tiling then gives \(\mathcal P_{M_j}=K(G_j)\) and \(d_{M_j}=d_j\). Indeed each individual cell embeds with a buffer, and for every translation at most one lift of the translated reference zero phase can meet \(b^{-1}G_j\). Two intersections would bound a nonzero period by the sum of the diameters. Thus the maximum overlap agrees exactly with that in the whole space. A fixed cover would lose this property for a fragment moved by a distant cover period.

Conversely, for \emph{every} such labelled partition,
\[
                       \mathcal P_M\ge\kappa-C/M .                          \tag{S18}\label{eq:S18}
\]
In physical coordinates cut the zero phase out of a generic translate of \(M B[0,1]^3\), \(B\) a basis matrix of \(L_0\). The resulting bounded set tiles for \(L_0\), since the \(ML_0\)-translates give the lifted zero phase once, and the other cosets give each other phase once. For almost every cut the interior perimeter is the full original torus perimeter of the physical zero phase. The new half-perimeter is increased by half the sum of its traces on the six facets by BV gluing. The facets have areas \(M^2|B^{-T}e_i|\) in opposite pairs. Under uniform translation of the cutting box their covered fractions average \(1/N\) by Fubini and almost-everywhere slicing. Thus the mean extra cost is \(M^{-1}\sum_i |B^{-T}e_i|\). The lower bound for the cut tile from \hyperref[sec:K.1]{K.1} proves \hyperref[eq:S18]{(S18)}.

\subsection{Linear penalty and the comparison in balls}\label{sec:P.2}

For each \(j\) minimize
\[
                      \mathcal P_{M_j}(\ell)+|d_{M_j}(\ell)-d_j| .
\]
Existence follows by BV compactness phase by phase on this fixed finite torus, lower semicontinuity, closure of equivariance in measure and the mismatch continuity above. Write \(\ell_j\) for a minimizer translated so that the mismatch with the unshifted reference realizes \(d'_j=d_{M_j}(\ell_j)\). By comparison with the input and \hyperref[eq:S18]{(S18)},
\[
 \mathcal P_{M_j}(\ell_j)\le\kappa+o(d_j^2),\qquad
 |d'_j-d_j|\le K(G_j)-\kappa+C/M_j=o(d_j^2).                              \tag{S19}\label{eq:S19}
\]

Lift to Euclidean space. Write \(\mu_j\) for unscaled interface area counted once. Any local BV replacement supported compactly in a ball \(\mathcal B\) of radius less than one quarter the shortest original period can be repeated on its disjoint \(\Lambda\)-translates, shifting labels accordingly. On the torus this makes \(N_j=M_j^3\) copies. All phase volumes remain correct by equivariance. The perimeter difference is \(b^2\) times the single-ball area difference, and if the volume changed in the ball is \(v\), the penalty changes by at most \(v/4\). Hence
\[
 \mu_j(\mathcal B)\le\mu_{\rm new}(\mathcal B)+v/(4b^2).                    \tag{S20}\label{eq:S20}
\]
Use a slightly larger ball to include any new trace on a sphere. Magnification by \(1/\rho\) changes the coefficient of \(v\) to \(\rho/(4b^2)\).

\subsection{Uniform elimination of extra labels}\label{sec:P.3}

On any fixed bounded region the aligned partitions in \(y\) have mismatch tending to zero, since the mismatch indicator is periodic under the original \(\Lambda\) and has integral \(4d'_j\) per period. When comparing locally always reduce the fixed reference labels modulo \(M_j\). On a fixed neighborhood of one reference cell and its incident cells distinct nearby labels stay distinct by the threshold on \(M_j\). Translate the neighborhood with the appropriate group action when needed.

We give details preventing any constant from growing with \(N_j\). In a ball let \(I\) be a fixed nonempty list of at most four retained labels. Let \(D\) be the union of all other phases and \(v(r)=|D\cap B(x,r)|\). For almost every radius in this ball recolor \(D\cap B(x,r)\) with the member of \(I\) sharing the most interface with \(D\) inside the ball. This saves all interfaces between removed labels and at least \(P(D,B(x,r))/|I|\) of the remaining area, while a trace on the sphere costs at most \(v'(r)\). These trace statements hold for almost every slice by coarea and the BV gluing formula. By \hyperref[eq:S20]{(S20)} and isoperimetry applied to \(D\cap B(x,r)\),
\[
 v(r)^{2/3}\le C_2(v'(r)+v(r)).
\]
For uniformly small radii absorb the last term into the left side by writing \(v=v^{2/3}v^{1/3}\), using \(v(r)\le4\pi r^3/3\). If \(x\) is in the support of \(D\), then \(v(r)>0\) for every positive radius. Integration of the differential inequality for \(v^{1/3}\) gives \(v(r)\ge c_{\rm vol} r^3\), with \(c_{\rm vol}>0\) independent of the labels and the cover.

Cover a fixed fundamental region and its needed neighbors by finitely many smaller balls whose doubled balls involve at most four reference labels. Such neighborhoods exist by the reference geometry. Take exactly the reference labels in each doubled ball for \(I\). Vanishing mismatch excludes every discarded label from the smaller balls by the preceding estimate, uniformly for large \(j\). Inside the smaller balls apply the same argument to any one remaining label with the other local labels retained. If there is no other label the volume bound holds directly. By a finite covering and periodicity we have a uniform positive lower volume fraction for every label at each of its support points on all sufficiently small balls.

Let \(M'_j\) be the union of pairwise intersections of the closed supports of the phase measures. Off this closed set exactly one label occurs locally. At a point of \(M'_j\) two labels have the preceding density bound, so relative isoperimetry gives \(\mu_j(B(x,r))\ge c_4 r^2\). The disjoint-ball covering lemma with fivefold enlargements now gives local finiteness of \(\mathcal H^2\) on \(M'_j\) and \(\mathcal H^2\llcorner M'_j\ll\mu_j\). Indeed cover points in a given open set with arbitrarily small such balls contained in it, and sum the squared enlarged diameters using the lower estimate, then take outer regular approximations. Conversely the perimeter is concentrated on this set and equals \(\mathcal H^2\) on its reduced interfaces by the partition structure theorem. Thus
\[
 \mu_j=\mathcal H^2\llcorner M'_j.
\]
There are no additional sheets of positive area. In particular the complement phases are open representatives up to null sets. The uniform lower fraction excludes support points at a fixed distance outside the respective reference support. Positive reference volume in every ball at a support point gives the reverse inclusion in the limit. This proves local convergence of the individual supports. Interfaces converge locally in Hausdorff distance as well, by joining points of two different open phases close to each limiting interface point.

\subsection{Deformations and almost minimal sets}\label{sec:P.4}

Here we verify the precise hypothesis of David~\cite[Definition 1.10]{David}. Work in the whole lifted Euclidean space. Write \(M'=M'_j\). Let \(f\) be a Lipschitz endpoint of a permitted deformation for which the union of moving points and images has diameter less than \(r\). Enclose the closure in a ball of radius \(2r\), with \(r\) sufficiently small. Then \(f\) is the identity off a compact subset of the ball and maps the ball into itself. The image \(f(M')\) is closed and locally has finite \(\mathcal H^2\) by properness and Lipschitz continuity.

There is a replacement agreeing with the old partition near and outside the boundary of the ball and with interface contained in \(f(M')\). To construct it, intersect each open phase with the ball. The boundaries of these open sets are contained in the old interface and the bounding sphere. At a point of the ball off \(f(M')\) take the Brouwer degrees of \(f\) on these bounded open sets. There are finitely many labels, no preimage on their boundaries, and the sum of degrees is one by additivity and homotopy to the identity relative to the sphere. Choose the first label of nonzero degree in a fixed order. Degrees are locally constant off \(f(M')\). In a collar of the sphere all preimages are unchanged single points, so the rule agrees there with the old labels away from the interface. Ignore the null image set itself.

These open phases have locally finite perimeter. For a direct verification, cover the portion of their topological boundary in a compact test region by finitely many balls of radii below \(\epsilon\) and sum of squared radii bounded by a constant times one plus its finite \(\mathcal H^2\) measure. Use cutoffs equal to zero on these balls and one outside their doubles, taking a product. Their gradient integrals are bounded by the same constant and the removed volume tends to zero. Test the divergence against the cutoff vector field on the open phase, where this integral vanishes because the test field vanishes near the boundary. Letting \(\epsilon\downarrow0\) bounds the variation. The reduced interfaces are thus counted once on a subset of \(f(M')\) by the structure theorem.

By \hyperref[eq:S20]{(S20)} the original area in the ball is bounded by the area of \(f(M')\) there plus \(C_5 r^3\). Subtract the common part to obtain
\[
 \mathcal H^2(M'\setminus f(M'))\le
 \mathcal H^2(f(M')\setminus M')+C_5 r^3.
\]
This verifies reduced almost minimality in dimension two in \(\mathbb R^3\) with a common power gauge \(h(r)=C_5r\) at small scales. Set \(h=+\infty\) at larger scales as allowed in the definition. Reduction follows from the lower area estimate of the preceding elimination argument. These arguments apply after any further translation and magnification, with the rescaled constant of \hyperref[eq:S20]{(S20)}.

\section{From volume convergence to matching faces}\label{sec:Q}

We now show that the lifted interfaces \(\Sigma_j=M'_j\) are images of \(\Sigma\) under periodic displacements tending to zero in the supremum and Lipschitz norms on the closed faces. We work in \(y\) coordinates throughout. All phase labels on a fixed region are identified with the nearby reference labels, reduced on the cover.

\subsection{Regularity input and the limiting configuration}\label{sec:Q.1}

We use David~\cite[Theorems 1.15 and 12.8]{David}, with the dimension-three cone description preceding Theorem 1.15 and the full length observation after (12.6). We use the following consequences.

\begin{itemize}
\item A reduced two-dimensional almost minimal set in \(\mathbb R^3\) with small-scale power gauge has at each point a unique tangent cone of type plane, \(Y\), or \(T\), and a local \(C^{1,\beta}\) diffeomorphic description by that cone. In particular each incident closed sector has a well-defined tangent plane there. The \(Y\) cone consists of three balanced half-planes and \(T\) is the cone over the spherical edges of a regular tetrahedron.
\item Write \(\theta_x(r)=r^{-2}\mathcal H^2(\Sigma'\cap B(x,r))\) and \(\theta_x(0)\) for the density at the center. Write \(d_{x,r}\) for bilateral Hausdorff distance normalized by \(r\), testing points of either set in the ball against the other full set. Let \(X\) be a minimal cone centered at zero with unit-ball area at most \(\theta_x(0)\). For gauge bounded by \(H r^{1/4}\) up to \(220r_0\), the hypotheses we use are
\end{itemize}
\[
 d_{x,100r_0}(\Sigma',x+X)\le\epsilon/500,\qquad
 |\theta_x(110r_0)-\theta_x(0)|+H r_0^{1/4}\le\epsilon^3.                    \tag{S21}\label{eq:S21}
\]
Here \(\Sigma'\) is a reduced almost minimal set in the whole lifted space. All three cone types have uniform full length data. Fix the auxiliary exponent in (12.7) and the positive tolerance of Theorem 12.8 once and for all. For every sufficiently small \(\epsilon>0\), that theorem gives, with constants independent of \(\epsilon\), a tangent cone \(Y_x\) with \(d_{0,1}(Y_x,X)\le C\epsilon\) and
\[
 \sup_{0<r\le r_0/2} d_{x,r}(\Sigma',x+Y_x)\le C\epsilon .              \tag{S22}\label{eq:S22}
\]

These consequences use David's (12.11) and the uniform bound in the proof, (12.23)--(12.24). Only the estimate by \(C\epsilon\) is needed. We can choose \(H\) with slack, since \(C_5r\le H r^{1/4}\) at small radii, also on magnifications. The absolute value in \hyperref[eq:S21]{(S21)} is a stronger hypothesis than the one-sided density condition there. Part~\hyperref[sec:P]{P} has verified the required deformations, local finiteness and reduction. We do not assume any common lower bound on the radii of the individual \(C^1\) charts.

The local components of the complement in such a chart are constant in label. Every pair of local components shares a regular sector separating the two. Their labels must differ, since otherwise interior points of that sector could not be in the common supports of distinct labels. All incident labels occur in these components since the sheets have zero volume. Hence the number \(k=2,3,4\) of labels at a point determines its type, respectively a sheet, a triple line or a vertex. The density equals the area of its tangent cone in the unit ball by the local \(C^1\) description. The tangent chamber assigned to each label is well-defined by the derivative of the chart, and the incident faces and arcs are individually identified by their label subsets.

For the reference the sectors and incidences were established in Part~\hyperref[sec:M]{M}. Thus at every reference point the rescaled interfaces, their labelled complementary chambers and their areas converge to the corresponding tangent partition and area. Indeed the \(C^1\) sector graphs give the area limit and each direction away from the tangent sheets persists in its chamber on short segments. The same properties hold at every point of the labelled plane, \(Y\) and \(T\) cones.

\subsection{Two consequences of volume convergence}\label{sec:Q.2}

We use the following also on sequences of smaller scales. Suppose the labelled configurations converge in local volume to the reference or to one of the above cones, with the uniform volume fraction and area comparison of the selection argument. On bounded regions assume that only the fixed local list of labels occurs, or use the elimination argument there to remove all others. Individual supports and interfaces then converge locally, as in the elimination argument of Part~\hyperref[sec:P]{P}.

First, within the comparison range the areas of balls whose limiting spheres have zero interface area converge to the limiting areas, also for centers tending to the limiting center. Lower semicontinuity gives the lower bound on open balls. For the upper bound take concentric radii \(R,R+\zeta\) in the allowed comparison range, and replace the partition by the limit partition inside a radius between them. By coarea choose a regular radius where the area of mismatch on the sphere is at most twice the annular mismatch volume divided by \(\zeta\), or zero for zero mismatch. Such radii have the usual one-sided traces equal to the spherical restrictions almost everywhere, and neither interface charges the sphere. The cost of gluing is at most that mismatch area. In \hyperref[eq:S20]{(S20)} the volume changed tends to zero and the constant stays bounded. Subtraction outside the chosen sphere bounds the upper limit on the smaller ball by the limiting area on \(B(x,R+\zeta)\). Send \(\zeta\) to zero. Moving centers follow by inclusion. On magnifications tending to infinity any fixed ball eventually fits in the comparison range.

Second, if a point \(x\) of the limit has \(k\) labels, then points of the approximants with that same list converge to \(x\). All labels outside the list are absent in a sufficiently small fixed neighborhood for large \(j\). In the \((k-1)\)-dimensional space normal to the common spine of the tangent cone at \(x\) (the whole space when \(k=4\)), take a small closed disk centered at \(x\). Identify that space isometrically with \(\{\sum_{a=1}^k w_a=0\}\) so the tangent chambers are the regions of maximal coordinate \(w_a\), using the standard regular simplex. At a unit vector \(w\), every minimizing coordinate is separated from the maximum by a uniform positive gap. At sufficiently small fixed disk radius, on its boundary each minimizing label is therefore absent in a uniform relative neighborhood. This follows by tangent convergence for the limit and compactness, then by support convergence for the approximants.

Here is a degree argument recording the labels. Let \(\delta_a(y)\) denote distance to the closed support of label \(a\) in the approximant, and consider the continuous map of the disk into the zero-sum space
\[
                         F_a(y)=-\delta_a(y)+k^{-1}\sum_b\delta_b(y) .
\]
At least one distance vanishes at every point. On the boundary in direction \(w\), \(F(y)\ne-cw\) for any \(c\ge0\). Otherwise every index minimizing \(w\) maximizes \(F\), so its distance is zero, contradicting its absence. Thus the boundary map is homotopic to the identity direction map through nonzero maps by linear interpolation. Degree gives a zero in the disk, also for \(k=2\) by the intermediate value theorem. All \(k\) distances vanish there. Taking arbitrarily small disks and then large \(j\) proves the assertion. Conversely any limit of points carrying a given list carries at least those labels by support convergence.

\subsection{Matched centers and magnification}\label{sec:Q.3}

Suppose \(x_j\) on the approximating interfaces tend to \(x\) in a limiting configuration as in Section \hyperref[sec:Q.2]{Q.2} and that \(x_j,x\) have the same type. Then the labelled tangent cones at \(x_j\) converge to the labelled tangent \(X\) at \(x\). Moreover, for \emph{any} sequence \(\rho_j\downarrow0\), the configurations about \(x_j\) magnified by \(1/\rho_j\) converge on bounded sets to this same labelled cone, in volume, supports, interface and area as above.

Indeed, fix arbitrarily small \(\epsilon\) in \hyperref[eq:S21]{(S21)}. Choose \(r_0\) small such that the limit satisfies the two bounds with strict slack at \(x\), using convergence to its tangent and density there. Choose a sphere at radius \(110r_0\) of zero limiting interface area. Take \(220r_0\) below the common small-scale threshold. The density at \(x_j\) equals that at \(x\) because the types match. Section \hyperref[sec:Q.2]{Q.2} and local interface convergence imply \hyperref[eq:S21]{(S21)} at \(x_j\) for large \(j\). For the distance comparison one can first impose the limit estimate on a slightly larger ball. Equations \hyperref[eq:S21]{(S21)}--\hyperref[eq:S22]{(S22)} now give convergence of tangent cones and convergence of the magnified interfaces on all fixed balls, by sending \(\epsilon\) to zero. More explicitly, closeness to the tangent at \(x_j\) at radius \(2r\) and the unit-scale bound for that cone give closeness to \(x_j+X\) at radius \(r\) for \(0<r\le r_0/4\), with a constant multiple of \(\epsilon\).

For labels choose one unit interior direction \(v_a\) in each chamber of \(X\) at a positive angular distance from its boundary. The entire segment \(x_j+t v_a\), \(0<t\le r_0/8\), misses the approximating interface for sufficiently small \(\epsilon\), by the preceding all-scale estimate at radius \(2t\). The outer point has label \(a\) by volume and support convergence at fixed scale and the tangent partition at \(x\), after reducing \(r_0\) if needed. This fixes the labels down to the tangent of each approximant. In any magnified fixed ball, an interior point of a limiting cone chamber can be joined to its anchor direction by a compact path in that chamber. That path avoids the magnified interfaces for large \(j\). This proves label convergence off a null set, hence convergence in volume by dominated convergence. The uniform fractions and \hyperref[eq:S20]{(S20)} persist on magnification, so Section \hyperref[sec:Q.2]{Q.2} applies. To see why labelled tangent sectors converge individually, observe that the plane, \(Y\), and \(T\) cones of any fixed type are rotations or reflections of one model, and in a convergent subsequence of orthogonal maps the anchor directions fix the chamber correspondence.

\subsection{Points moving into a higher junction}\label{sec:Q.4}

For every sequence \(x_j\to x\) of interface points, suppose a given pair of labels is present at \(x_j\). The tangent plane of the corresponding closed face at \(x_j\) converges to the tangent plane of that face at \(x\). For a given triple of labels the same holds for the tangent line of the closed triple arc. Here we use a line without an orientation. Take subsequences to fix the list at \(x_j\) and all possible limiting planes or lines. The type \(k'\) at \(x_j\) is at most the type \(k\) at \(x\). Equality has just been handled.

If \(k'<k\), choose \(z_j\) nearest to \(x_j\) in the intersection of the \(k\) corresponding supports in a fixed small closed neighborhood of \(x\). Section \hyperref[sec:Q.2]{Q.2} gives \(\rho_j=|x_j-z_j|\to0\). It is positive by the different types. There are no other labels nearby, and \(z_j\) is an interior point of this neighborhood for large \(j\). Magnify about \(z_j\) by \(1/\rho_j\). Part \hyperref[sec:Q.3]{Q.3} applies at the matched centers \(z_j,x\). The images of \(x_j\) tend along a subsequence to a unit point \(w\) of the tangent cone at \(x\), carrying at least the \(k'\) labels. Its type is strictly below \(k\). Otherwise Section \hyperref[sec:Q.2]{Q.2} on the magnified sequence supplies points with all \(k\) labels at distance \(o(\rho_j)\) from \(x_j\) in the original coordinates, contradicting nearest choice. This also treats the possibility that \(w\) lies on a \(Y\) spine.

Apply the assertion inductively at \(w\) with this smaller limiting type. The induction starts at 2 and has at most two strict descents, and Part \hyperref[sec:Q.3]{Q.3} supplies all the hypotheses for the next use of Sections \hyperref[sec:Q.2]{Q.2}--\hyperref[sec:Q.3]{Q.3}. Translations and positive dilations leave lines and planes unchanged as directions. In the limiting cone each pair gives a single planar sector and each triple a single straight line or ray. Their directional spans at \(w\) are exactly the required tangent spaces at \(x\). This proves the assertion for every subsequence, including sequences on the boundary of a sector.

There is precisely one approximating tetrahedral point near each reference tetrahedral point for all large \(j\). Existence follows from Section \hyperref[sec:Q.2]{Q.2}. If two converged to the same vertex, magnify at one by the inverse distance to the other using Part \hyperref[sec:Q.3]{Q.3}. Support convergence would give four labels at a point of the limiting \(T\) on the unit sphere. The only four-label point of that cone is the origin. No extra tetrahedral points are possible away from these neighborhoods by support convergence.

\subsection{Matching the arcs}\label{sec:Q.5}

For clarity we work with lifts, reducing labels on the large torus. Each incident pair, triple or quadruple of reference labels determines a unique face, arc or vertex, respectively. Indeed in the lift every adjacent pair meets on a single disk, either the wall of \(0,2e\) or the signed hexagon of \(0,e+p+q\), after translation. Here \(e,p,q\) are distinct signed coordinate axes. A triple has a unique wall pair since its other two differences are signed diagonals. On the wall of \(0,2e\), the third label \(e+p+q\) fixes a single quadrant and the corresponding arc. At the endpoint \(e+p/2\) the four labels are \(0,2e,e+p+q,e+p-q\), so the endpoint is uniquely determined as well. These descriptions follow from the construction in Part~\hyperref[sec:M]{M}. Nonincident reference labels do not meet even at a corner, since each pair at a corner has a sector between it. The same uniqueness modulo \(M_j\Lambda\) holds by the cover size. For instance, fixing a lift of one label fixes the lifts of all its possible incident neighbors by the bounded list of differences.

More explicitly, for any specified pair, triple or quadruple in the cover, every point carrying it must lie arbitrarily close to the corresponding closed reference face, arc or vertex, and the subset is realized only if there is such a reference incidence. Otherwise translate counterexamples into a fixed fundamental region. There are only finitely many local possibilities after this shift, by the elimination of other labels, and taking limits would contradict support convergence. Thus each such approximating subset can be lifted into a fixed embedded neighborhood of its reference counterpart. All convergence assertions are uniform over the finitely many cases modulo the original lattice. In lifting a whole reference face with a fixed pair, first fix the lift of one of the labels. All points of its approximating support lie near that lifted cell or one of its \(M_j\Lambda\)-translates. These neighborhoods project injectively one at a time, so the whole pair can be studied in a single neighborhood without winding.

For a given triple take the intersection of its three closed supports. By the local charts it is a compact \(C^1\) one-manifold with boundary precisely the four-label endpoints containing that triple. There is one incident branch for that triple at each such endpoint. There are exactly two endpoints by Section \hyperref[sec:Q.4]{Q.4}. The reference arc has a strictly monotone linear coordinate with its tangential derivative in absolute value bounded away from zero. On the quadrant just described this is \(2(q-p)\cdot y\), which is \(t\) on the edge \((1,(H(0,t)-t)/4,(H(0,t)+t)/4)\) in signed coordinates. Its speed as a function of \(t\) is bounded above and below by the slope bounds. Part \hyperref[sec:Q.4]{Q.4} gives the same transversality uniformly for every approximating arc of this triple. A circle component would have an extremum of that coordinate. Thus the intersection is one interval with its two prescribed endpoints. Match by mapping the linear coordinate interval affinely, with the endpoints paired. The resulting arcs converge uniformly by uniqueness at each coordinate and compactness. Their derivatives in this parameter converge uniformly by the convergence of tangent lines and the nonzero projected speed. Hence the matched displacement tends to zero in Lipschitz norm, including at the endpoints. This pairing is shared by all incident faces.

\subsection{Matching the disks and labels}\label{sec:Q.6}

For a fixed pair the intersection of its closed supports is a compact surface with boundary and corners by the local charts. At each triple the pair has one incident half-sheet and at each tetrahedral point one incident sector. Its boundary is precisely the cycle of triple arcs of the corresponding reference face, since all triples containing the pair have just been matched, with the same endpoints.

Let \(d\) be the constant unit wall normal or signed diagonal direction of the reference face, and \(\Pi\) projection to \(d^\perp\). The reference face is a graph over a closed planar disk \(D\), by the derivative bound relative to the flat polygon in the reference construction. The projected displacement of the matched boundary has supremum and Lipschitz norm \(o(1)\) on \(\partial D\). Indeed the reference boundary has arclength distance bounded by a fixed multiple of chord distance by the polygon comparison, and the displacements agree at the corners. Extend that planar displacement componentwise to the plane by cones and clipping. Added to the identity it gives a bi-Lipschitz homeomorphism \(p_j\) since the Lipschitz constant of the displacement tends to zero. In particular the projected target boundary is simple and bounds \(p_j(D)\).

The tangent planes from Part \hyperref[sec:Q.4]{Q.4} are uniformly transverse to the direction \(d\) for the entire matched pair, including its boundary. Thus the orthogonal projection on the target surface is a local diffeomorphism in the interior and locally injective up to every boundary sector. The latter follows also by restricting the local ambient \(C^1\) chart of a cone to a plane containing the sector and using the inverse function theorem. Away from the projected boundary, the number of preimages is finite and locally constant by compactness and local invertibility. It is zero in the unbounded component. At a point of the projected boundary there cannot be an additional interior preimage, since a neighborhood would then include exterior points of the image. The boundary preimage is unique by its construction. At a noncorner boundary point the local half-sheet covers the inner side near that point once, with no other preimages by compactness. The count is therefore one throughout the bounded component. This proves the global graph assertion, including exclusion of any additional components.

Write \(Y:D\to\mathbb R^3\) and \(Y_j:p_j(D)\to\mathbb R^3\) for the two graphs, so \(\Pi Y(x)=x\) and similarly for \(Y_j\). Pair \(Y(x)\) with \(Y_j(p_j(x))\). This extends the chosen arc matching. Uniform convergence to \(Y\) follows from support convergence and the single-valued reference graph. The matrices \(DY_j(p_j(x))\) converge uniformly to \(DY(x)\) by Section \hyperref[sec:Q.4]{Q.4} and transversality, since the derivative is the inverse of the projection on the tangent plane. To estimate the Lipschitz constant of \(Y_j\circ p_j-Y\), take a Lipschitz path \(\gamma\) in the interior and write \(u_j=p_j-\mathrm{id}\). Almost everywhere \(|(u_j\circ\gamma)'|\le\operatorname{Lip}(u_j)|\gamma'|\), so the derivative of the difference along the path is bounded in norm by
\[
 \left(\sup_D\|DY_j\circ p_j-DY\|+\sup_{p_j(D)}\|DY_j\|\operatorname{Lip}(u_j)\right)|\gamma'|.
\]
Connect interior points by paths of length at most a fixed multiple of their chord via the polygon map, then pass to boundary points. This proves the desired smallness of each displacement.

Make the choices once per lattice orbit and translate them. Lifts of each compact incident cell neighborhood are unambiguous as above. The resulting displacement is periodic with all common boundary values matched. Apply Part~\hyperref[sec:O]{O}, including the small common translation and the new pairing. Its ambient extension is a homeomorphism taking the reference sheets onto the translated selected sheets. To verify labels, a compact period closure has a finite cover by reference neighborhoods with only finitely many complementary pieces in each, by the sector descriptions. Hence there are only finitely many complementary components up to periods. Choose one interior anchor in each such component modulo periods. Labelled support convergence gives the correct single label on a fixed ball around every chosen anchor for large \(j\), still true after the translation tending to zero. The homeomorphism moves each anchor into this ball. Labels are constant off the sheets on each component, so they agree everywhere off the sheets by connectedness and equivariance. This proves the hypotheses needed for \hyperref[eq:S17]{(S17)}.

\section{Global estimates and sharpness}\label{sec:R}

\subsection{Proof of Theorem 2 for bounded cells}\label{sec:R.1}

In Part~\hyperref[sec:Q]{Q} the selected interface was matched on every closed face, with labels, by displacements tending to zero in the norms of Part~\hyperref[sec:O]{O}. Since its area counted once per period in physical units is \(\mathcal P_{M_j}(\ell_j)\), \hyperref[eq:S17]{(S17)} and \hyperref[eq:S19]{(S19)} give
\[
            \kappa+c_3(d'_j)^2\le \mathcal P_{M_j}(\ell_j)
                  \le K(G_j)=\kappa+o(d_j^2),
            \qquad d'_j/d_j\longrightarrow1 .
\]
This contradicts \(c_3>0\). It proves \hyperref[eq:S3]{(S3)} over all the bounded finite-perimeter tiles of \(L_0\). Substitution in \hyperref[eq:S5]{(S5)}, together with \hyperref[eq:S4]{(S4)}, proves the global theorem. The elementary inequality \(e^x-1-x\ge x^2/2\) for \(x\ge0\) gives the quadratic form of the result. This reasoning uses a common positive constant, without an effective neighborhood threshold in Part~\hyperref[sec:L]{L} or Part~\hyperref[sec:Q]{Q}.

One can instead compare \emph{in physical space}, replacing the mismatch in \hyperref[eq:S1]{(S1)} by \(\tfrac12|E\triangle(RE_*+z)|\), minimizing over the same presentations and translations. Call the resulting distance \(\mathcal D_{\rm phys}\). For a fixed presentation the two optimized mismatches differ by at most \(\tfrac12|e^S E_*\triangle E_*|\), by the triangle inequality and volume preservation. For \(s\le1\) this is \(O(s)\), since the boundary of the bounded reference cell sweeps out volume \(O(s)\) under \(y\mapsto e^{tS}y\), \(0\le t\le1\). The tangential derivatives are bounded, the time derivative is \(O(s)\) and all sheets have finite area. For all \(s\) the difference is at most one. Consequently the distances are comparable by common factors and differ by at most one. The latter bound matters for large distances. For \(\mathcal D\le1\), the local quadratic comparison controls \(\Psi(\mathcal D_{\rm phys})\) by a constant times \(\Psi(\mathcal D)\). For \(\mathcal D\ge1\) use the bounded ratio \(\Psi(u+1)/\Psi(u)\) on \(u\ge1\). Thus \hyperref[eq:S2]{(S2)} holds with this distance as well, with a possibly different constant and the same exponential rate.

\subsection{Unbounded representatives}\label{sec:R.2}

There is a useful extension to all measurable, possibly unbounded unit-volume fundamental domains \(E\) of finite perimeter on a fixed but arbitrary \(L=B\mathbb Z^3\), \(|\det B|=1\). We first give an approximation independent of any stability result. For an integer \(M\) let \(U_M=\bigcup_{q\in ML}(E+q)\). Intersect \(U_M\) with a translate \(Q\) of \(MB[-1/2,1/2]^3\). The result \(E_M\) is a bounded fundamental domain for \(L\), by the cosets of \(ML\) in \(L\). The pieces of \(U_M\) are disjoint a.e. Its variation inside \(Q\) is at most \(P(E)\), by summing translated variations over the disjoint box interiors, using local \(L^1\) convergence of the partial unions. On the torus \(U_M\) has volume one by unfolding. For almost all translations the gluing cost in half-perimeter is half the sum of the face traces, with mean \(M^{-1}\sum_i |B^{-T}e_i|\) as in the elementary cut argument of \hyperref[eq:S18]{(S18)}. Equivalently, each pair of facets contributes its common area \(M^2|B^{-T}e_i|\) times the mean covered fraction \(1/M^3\).

Choose the translation in \(B[-M/4,M/4]^3\), which has one eighth the measure of a full period. A regular choice exists with cost at most eight times the preceding mean. Every such box contains \(B[-M/4,M/4]^3\). Inside it no point of \(E\) is lost. Since both sets have volume one, we obtain
\[
 |E_M\triangle E|\le 2\big|E\setminus B\big([-M/4,M/4]^3\big)\big|\to0,\qquad
 K(E_M)\le K(E)+\frac8M\sum_i |B^{-T}e_i|.
\]
This proves the claimed approximation.

For each alignment the two mismatch fractions for \(E_M,E\) differ by at most \(|E_M\triangle E|/2\). The same bound holds for the optimized distances by the Euclidean norm inequality and infimization. Overlap is continuous and vanishes at infinity even here by truncating \(E\) in volume, so a minimum still exists. Consequently \hyperref[eq:S2]{(S2)}, its physical variant, and \hyperref[eq:S3]{(S3)} on \(L_0\) all pass to unbounded representatives with the same constants. The approximation itself also gives the qualitative lower bound for those representatives directly from \hyperref[sec:K.1]{K.1}.

\subsection{Pure lattice change}\label{sec:R.3}

For any fixed symmetric trace-free \(S_0\) with \(\|S_0\|_F=1\), use the pair
\(L_t=e^{tS_0}L_0,\ E_t=e^{tS_0}E_*\). Then \(\mathcal D(L_t,E_t)\le |t|\). Conversely in any minimizing presentation \(A=Re^S\),
\(e^{-tS_0}A\) is a lattice automorphism of \(L_0\). For \(t\to0\) these automorphisms stay bounded, hence in a finite set. Every accumulation point is orthogonal since \(\|S\|_F\le |t|\). Thus all such automorphisms are orthogonal for sufficiently small \(|t|\), and the singular values of \(A\) force \(s=|t|\). The distance is exactly \(|t|\).

Let \(dm\) be physical interface area per period counted once. The normal second moment is \((\kappa/3)I\) by signed permutation symmetry. Taylor expansion of \(|e^{-tS_0}n|\), uniform in \(n\), gives
\[
 \Delta(E_t)=\frac{t^2}{2}\int
 \left(2|S_0 n|^2-(n\cdot S_0 n)^2\right)dm+O(|t|^3).
\]
The linear term is zero by the moment identity. The integral is between \(\kappa/3\) and \(2\kappa/3\). This rules out any exponent less than two at zero with a positive coefficient even along pure lattice changes.

\subsection{Pure cell change}\label{sec:R.4}

Choose two disjoint closed disks strictly inside the wall between \(0,2e_1\), in the unscaled coordinates of Part~\hyperref[sec:M]{M}. On the first disk of radius \(r_0\) use a radial function \(\phi\) equal to 1 out to radius \(r_0/2\), falling linearly to zero at \(r_0\), and zero outside. Move the wall by \(t\phi e_1\), repeating at its translates and keeping all other sheets fixed. The Lipschitz extension of Part~\hyperref[sec:O]{O} gives an admissible deformation for small \(|t|\) with lattice unchanged. Write \(F_t\) for the resulting unscaled cell and \(G_t=b F_t\). Only the annulus contributes, once per period, and
\[
 \Delta(G_t)=\frac{3\pi r_0^2 b^2}{4}
              \big(\sqrt{1+4t^2/r_0^2}-1\big)
              =\tfrac32\pi b^2t^2+O(t^4).
\]
Swept volume gives \(d(G_t)=O(|t|)\). Any optimizing translation \(u_t\) in unscaled coordinates tends to zero. Indeed \(|C_*\triangle(C_*+u_t)|\to0\), translations giving nonzero overlap are bounded, and the only period of a bounded set of positive volume is zero. In two fixed small cylinders with bases inside the plateau and the second disk, the translated reference boundary is displaced by \(u_t\cdot e_1\). The new boundaries have planar displacements \(t,0\) with the same occupied sides. Hence the unscaled symmetric difference is at least the smaller base area times
\[
                    |t-u_t\cdot e_1|+|u_t\cdot e_1|\ \ge\ |t|.
\]
In the minimum \hyperref[eq:S1]{(S1)} for \(L_0\), all sufficiently small distances require orthogonal automorphisms, by the finite-set argument above. Such automorphisms are signed permutations since the length-\(2b\) shell consists exactly of the six axial vectors. They preserve \(E_*\). Thus \(\mathcal D(L_0,G_t)=d(G_t)\asymp |t|\), proving sharpness also at fixed lattice with all incidences preserved.

\subsection{Degeneration at infinity}\label{sec:R.5}

Finally take \(T_t=\operatorname{diag}(t^2,t^{-1},t^{-1})\), \(t\ge1\), and use \(T_tL_0,T_t E_*\). The natural presentation gives distance at most \(\sqrt6\log t\). Recall from \hyperref[sec:L.1]{L.1} that the basis \(M_0=b(J-2I)\) has columns of length \(b\sqrt3\). In every presentation \(A L_0=T_tL_0\) some image of a column of \(M_0\) has nonzero first coordinate. Its absolute value is at least \(bt^2\), so \(\|A\|_{\rm op}\ge t^2/\sqrt3\). The logarithms of the other two singular values sum to the negative of the largest one. Therefore
\[
 s\ge\sqrt{3/2}\log\|A\|_{\rm op}
   \ge\sqrt6\log t-\sqrt{3/2}\log\sqrt3 .
\]
Meanwhile \(|T_t^{-T}n|\le t\), so \(K(T_t E_*)\le t\kappa\). An exponential rate strictly larger than \(1/\sqrt6\) in \hyperref[eq:S2]{(S2)} would grow faster than \(t\) on this family. This proves optimality at infinity for both distances. The conclusions concern one translation orbit of cells, without any implication for foams with several independent cells per period.

\medskip
\noindent\small\textit{Use of artificial intelligence.}
OpenAI Codex developed the mathematical arguments, wrote and ran the verification programs, drafted the manuscript and reviewed the proofs under the author's direction.
\end{document}